\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathmorphing}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\Frob}{\operatorname{Frob}}

\setlist{itemsep=3pt,topsep=5pt}
\newcommand{\step}[2]{\medskip\noindent\textit{Step #1: #2.}\ }
\theoremstyle{plain}
\newtheorem{extinput}{Input}
\crefname{extinput}{Input}{Inputs}

\makeatletter
\newcommand{\extlabel}[2]{\expandafter\gdef\csname ext@#1\endcsname{#2}}
\newcommand{\xref}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\textup{#1.\csname ext@#1:#2\endcsname}}}

\newcommand{\xnum}[2]{\@ifundefined{ext@#1:#2}%
 {\textbf{??}\@latex@warning{External reference #1:#2 undefined}}%
 {\csname ext@#1:#2\endcsname}}
\makeatother
\newcommand{\seriestitle}{Automorphic realization of Langlands parameters for split groups over global function fields}

\hypersetup{
 pdftitle={\seriestitle, III: Classical groups},
 pdfauthor={Boyang Hu}
}
\title{\seriestitle\\[6pt]\Large III. Classical groups}
\author{Boyang Hu\\[3pt]
{\normalsize Tsinghua University}}
\date{12 November 2026}
\begin{document}
\extlabel{I:fl:sec:introduction}{1}
\extlabel{I:fl:def:intro-parameter}{1.1}
\extlabel{I:fl:eq:main-full-label}{1.1}
\extlabel{I:fl:thm:semisimple-elliptic}{A}
\extlabel{I:rw:cor:intro-hecke}{1.2}
\extlabel{I:rw:rem:characteristic-restriction}{1.3}
\extlabel{I:rw:sec:coverage}{1.2}
\extlabel{I:rw:thm:intro-geometric}{1.4}
\extlabel{I:rw:thm:intro-classical}{1.5}
\extlabel{I:rw:sec:general-parameters}{1.3}
\extlabel{I:fl:thm:main}{B}
\extlabel{I:fl:thm:central-period-realization}{C}
\extlabel{I:rw:sec:earlier-work}{1.5}
\extlabel{I:rw:sec:inputs}{2}
\extlabel{I:rw:in:llafforgue}{1}
\extlabel{I:rw:in:vlafforgue}{2}
\extlabel{I:rw:in:xue}{3}
\extlabel{I:rw:in:function-field-forms}{4}
\extlabel{I:fl:sec:parameters-parameters}{3}
\extlabel{I:fl:app:conventions}{3}
\extlabel{I:rw:sec:satake-convention}{3.2}
\extlabel{I:rw:eq:source-bound}{3.1}
\extlabel{I:rw:eq:satake-loop}{3.2}
\extlabel{I:rw:lem:satake-label}{3.1}
\extlabel{I:fl:def:central-period-lattice}{3.2}
\extlabel{I:fl:def:full-excursion-summand}{3.3}
\extlabel{I:rw:sec:chevalley-involution}{3.5}
\extlabel{I:fl:sec:common-arithmetic}{4}
\extlabel{I:fl:sec:arithmetic-purity}{4}
\extlabel{I:fl:lem:arithmetic-finite-coefficients}{4.1}
\extlabel{I:fl:lem:torus-geometric-image}{4.2}
\extlabel{I:fl:lem:finite-centralizer-algebra}{4.3}
\extlabel{I:fl:lem:arithmetic-monodromy-quotient}{4.4}
\extlabel{I:fl:prop:arithmetic-finite-determinants}{4.5}
\extlabel{I:rw:rem:centre-after-extension}{4.6}
\extlabel{I:fl:def:strong-purity}{4.7}
\extlabel{I:fl:thm:arithmetic-strong-purity}{4.8}
\extlabel{I:fl:sec:common-central-normalization}{4.4}
\extlabel{I:fl:eq:two-central-maps}{4.1}
\extlabel{I:fl:def:constant-field-central-homomorphism}{4.10}
\extlabel{I:fl:lem:finite-coefficients}{4.11}
\extlabel{I:fl:sec:compact-foundations}{5}
\extlabel{I:fl:sec:canonical-compact}{5}
\extlabel{I:rw:rem:nonempty-level}{5.1}
\extlabel{I:fl:lem:central-hecke-units}{5.2}
\extlabel{I:fl:lem:central-degree-stacks}{5.3}
\extlabel{I:fl:eq:exact-degree-central-quotient}{5.1}
\extlabel{I:fl:lem:graded-central-period}{5.4}
\extlabel{I:fl:eq:degree-recentering}{5.2}
\extlabel{I:fl:prop:classical-one-place-finiteness}{5.5}
\extlabel{I:fl:rem:deep-periods}{5.6}
\extlabel{I:fl:def:weil-excursion-datum}{5.7}
\extlabel{I:fl:eq:star-label}{5.3}
\extlabel{I:fl:lem:unperiodized-specialization}{5.8}
\extlabel{I:rw:rem:xue-drinfeld}{5.9}
\extlabel{I:fl:prop:canonical-compact}{5.10}
\extlabel{I:fl:prop:compact-excursion-transpose}{5.11}
\extlabel{I:fl:eq:full-transpose}{5.4}
\extlabel{I:fl:def:function-excursion-action}{5.12}
\extlabel{I:fl:eq:function-action}{5.5}
\extlabel{I:fl:eq:chevalley-functional}{5.6}
\extlabel{I:fl:prop:compact-central-twists}{5.13}
\extlabel{I:fl:eq:canonical-finite-twist}{5.7}
\extlabel{I:rw:sec:function-spaces-section}{6}
\extlabel{I:fl:def:finite-hecke-model}{6.1}
\extlabel{I:fl:eq:finite-hecke-quotient}{6.1}
\extlabel{I:fl:lem:finite-module-weil-extension}{6.2}
\extlabel{I:fl:thm:finite-integral-excursion}{6.3}
\extlabel{I:fl:eq:finite-model-unramified-action}{6.2}
\extlabel{I:fl:prop:finite-model-duality}{6.5}
\extlabel{I:fl:eq:periodic-annihilator-dual}{6.3}
\extlabel{I:fl:sec:function-spaces}{6.2}
\extlabel{I:fl:def:finite-integral-orbit}{6.6}
\extlabel{I:fl:lem:all-place-stable-lattice}{6.7}
\extlabel{I:fl:lem:parameter-satake-integrality}{6.8}
\extlabel{I:fl:def:parameter-independent-spaces}{6.9}
\extlabel{I:fl:eq:periodic-function-space}{6.4}
\extlabel{I:fl:eq:continuous-centre-space}{6.5}
\extlabel{I:fl:thm:function-space}{6.10}
\extlabel{I:fl:eq:transported-full-action}{6.6}
\extlabel{I:fl:prop:one-place-automorphicity}{6.11}
\extlabel{I:fl:cor:excursion-space-automorphicity}{6.12}
\extlabel{I:rw:rem:not-all-duals}{6.13}
\extlabel{I:fl:eq:generalized-block}{6.7}
\extlabel{I:fl:cor:weil-to-galois-nonzero}{6.14}
\extlabel{I:rw:sec:example-gm}{6.3}
\extlabel{I:fl:sec:constant-terms-cuspidality}{7}
\extlabel{I:fl:sec:constant-term}{7}
\extlabel{I:fl:thm:normalized-ct}{7.1}
\extlabel{I:fl:eq:normalized-ct-excursion}{7.1}
\extlabel{I:fl:lem:constant-term-haar-measure}{7.2}
\extlabel{I:fl:eq:geometric-test-haar}{7.2}
\extlabel{I:fl:lem:constant-term-arithmetic-restriction}{7.3}
\extlabel{I:fl:eq:geometric-test-satake}{7.3}
\extlabel{I:rw:sec:ct-partial-frobenius}{7.2}
\extlabel{I:fl:lem:constant-term-frobenius-normalization}{7.4}
\extlabel{I:rw:sec:ct-completion}{7.3}
\extlabel{I:fl:lem:finite-row-testing}{7.5}
\extlabel{I:fl:cor:finite-model-ct}{7.6}
\extlabel{I:rw:lem:ct-spherical}{7.7}
\extlabel{I:fl:sec:arithmetic-cuspidality}{8}
\extlabel{I:fl:def:unit-satake-support}{8.1}
\extlabel{I:fl:lem:faithful-satake-model}{8.2}
\extlabel{I:fl:lem:minimal-cuspidal-support}{8.3}
\extlabel{I:fl:def:locally-generalized-weil-label}{8.4}
\extlabel{I:rw:lem:noncuspidal-levi-parameter}{8.5}
\extlabel{I:rw:eq:levi-hecke-equations}{8.1}
\extlabel{I:rw:eq:twisted-satake-values}{8.2}
\extlabel{I:fl:prop:full-label-cuspidality}{8.6}
\extlabel{I:fl:sec:hecke-moment-extraction}{8.3}
\extlabel{I:fl:lem:hecke-moment-extraction}{8.8}
\extlabel{I:fl:sec:arithmetic-excursion}{8.4}
\extlabel{I:fl:prop:cuspidal-excursion-character}{8.10}
\extlabel{I:fl:eq:functional-excursion}{8.3}
\extlabel{I:rw:lem:chevalley-dual-summand}{8.11}
\extlabel{I:fl:sec:unitary-extraction}{9}
\extlabel{I:fl:lem:unitary-admissible-semisimplicity}{9.1}
\extlabel{I:fl:prop:restricted-tensor-unitary-image}{9.3}
\extlabel{I:fl:sec:arithmetic-central}{10}
\extlabel{I:fl:eq:central-twist-operator}{10.1}
\extlabel{I:fl:lem:arithmetic-central-pullback}{10.1}
\extlabel{I:fl:prop:cuspidal-products}{10.2}
\extlabel{I:fl:lem:central-envelope-invariants}{10.3}
\extlabel{I:fl:lem:cuspidal-central-quotient}{10.4}
\extlabel{I:fl:prop:connected-central-character}{10.5}
\extlabel{I:fl:eq:extended-centre-label}{10.2}
\extlabel{I:fl:lem:cuspidal-zero-extension}{10.6}
\extlabel{I:fl:lem:derived-extension}{10.7}
\extlabel{I:fl:cor:generic-derived-extension}{10.8}
\extlabel{I:fl:thm:arithmetic-central-bridge}{10.9}
\extlabel{I:fl:eq:central-envelope}{10.3}
\extlabel{I:fl:eq:dual-central-envelope}{10.4}
\extlabel{I:fl:cor:simple-group-reduction}{10.11}
\extlabel{I:fl:sec:minimal-levi}{11}
\extlabel{I:fl:prop:reductive-centralizer}{11.1}
\extlabel{I:fl:eq:minimal-centralizer}{11.1}
\extlabel{I:fl:eq:minimal-ellipticity}{11.2}
\extlabel{I:fl:cor:elliptic-minimal-levi-parameter}{11.2}
\extlabel{I:fl:eq:minimal-factorization}{11.3}
\extlabel{I:fl:ex:minimal-levi-gl}{11.3}
\extlabel{I:fl:eq:root-bound-values}{11.4}
\extlabel{I:fl:eq:proper-levi-bound}{11.5}
\extlabel{I:fl:prop:levi-root-bound}{11.4}
\extlabel{I:fl:eq:levi-bound-monotonicity}{11.6}
\extlabel{I:fl:eq:product-proper-bound}{11.7}
\extlabel{I:fl:rem:proper-bound-scope}{11.5}
\extlabel{I:fl:sec:eisenstein}{12}
\extlabel{I:fl:thm:eisenstein-full-label}{12.1}
\extlabel{I:fl:eq:eisenstein-full-label}{12.1}
\extlabel{I:fl:lem:eisenstein-relation-specialization}{12.2}
\extlabel{I:rw:lem:compact-cusp-tests}{12.4}
\extlabel{I:rw:lem:eisenstein-relation-mod-cusp}{12.5}
\extlabel{I:fl:lem:faithful-finite-character-fibre}{12.6}
\extlabel{I:fl:sec:semisimple-proof}{13}
\extlabel{I:fl:sec:reductive-proof}{13}
\extlabel{I:rw:sec:proof-semisimple}{13.1}
\extlabel{I:rw:app:partial-frobenius}{A}
\extlabel{I:fl:lem:constant-term-rotation-square}{A.1}
\extlabel{I:fl:eq:ct-framed-rotation-square}{A.1}
\extlabel{I:fl:lem:constant-term-rotation-trace}{A.2}
\extlabel{I:fl:eq:ct-finite-flat-coefficient-trace}{A.2}
\extlabel{I:rw:eq:ct-local-frobenius}{A.3}
\extlabel{I:rw:eq:ct-local-iso}{A.4}
\extlabel{I:rw:eq:ct-coefficient-map}{A.5}
\extlabel{I:fl:eq:ct-coefficient-rotation-identity}{A.6}
\extlabel{I:rw:rem:signed-satake}{A.4}
\extlabel{I:rw:rem:ct-normalization-check}{A.5}
\extlabel{I:rw:sec:notation}{A.2}

\extlabel{II:rw:sec:II-introduction}{1}
\extlabel{II:fl:def:intro-parameter}{1.1}
\extlabel{II:fl:eq:main-full-label}{1.1}
\extlabel{II:rw:thm:II-main}{1.2}
\extlabel{II:rw:sec:earlier-work}{1.2}
\extlabel{II:fl:sec:strategy}{2}
\extlabel{II:rw:fig:geometry-dependencies}{1}
\extlabel{II:rw:sec:dependencies}{2.7}
\extlabel{II:rw:sec:inputs}{3}
\extlabel{II:rw:in:gr}{1}
\extlabel{II:rw:in:hs}{2}
\extlabel{II:rw:in:saito}{3}
\extlabel{II:rw:in:microstalk}{4}
\extlabel{II:rw:sec:from-I}{3.2}
\extlabel{II:fl:sec:parameters-parameters}{4}
\extlabel{II:fl:app:conventions}{4}
\extlabel{II:fl:def:full-excursion-summand}{4.1}
\extlabel{II:rw:sec:geometric-route}{5}
\extlabel{II:rw:eq:curve-pushout-guide}{5.1}
\extlabel{II:rw:eq:valuation-flag-guide}{5.2}
\extlabel{II:rw:eq:hecke-correspondence-guide}{5.3}
\extlabel{II:rw:def:hecke-family}{5.1}
\extlabel{II:fl:sec:punctured-spectral-fibre}{6}
\extlabel{II:rw:setup:auxiliary-curve}{6.1}
\extlabel{II:fl:lem:geometric-centralizer-torus}{6.2}
\extlabel{II:rw:lem:betti-comparison}{6.3}
\extlabel{II:fl:lem:puncture-fibre-model}{6.4}
\extlabel{II:fl:eq:puncture-fibre}{6.1}
\extlabel{II:fl:lem:puncture-compactness}{6.5}
\extlabel{II:fl:eq:puncture-vacuum}{6.2}
\extlabel{II:fl:eq:projected-vacuum-coefficient}{6.3}
\extlabel{II:rw:eq:arithmetic-coefficient-pullback}{6.4}
\extlabel{II:fl:lem:coarse-covariance}{6.6}
\extlabel{II:fl:eq:puncture-family-hecke}{6.5}
\extlabel{II:rw:eq:family-by-spectral-action}{6.6}
\extlabel{II:fl:lem:scalar-coefficient-covariance}{6.7}
\extlabel{II:rw:rem:homotopy-naturality}{6.8}
\extlabel{II:fl:prop:puncture-exact-trace}{6.10}
\extlabel{II:fl:eq:puncture-exact-trace}{6.7}
\extlabel{II:fl:sec:low-rank-example}{6.4}
\extlabel{II:fl:eq:rank-one-centralizer}{6.8}
\extlabel{II:fl:eq:rank-one-nonzero-trace}{6.9}
\extlabel{II:fl:sec:geometrization}{7}
\extlabel{II:fl:sec:marked-parameter-lifting}{7.1}
\extlabel{II:fl:thm:marked-lifting}{7.1}
\extlabel{II:fl:lem:compact-finite-coefficients}{7.2}
\extlabel{II:fl:lem:local-cocycle-approximation}{7.3}
\extlabel{II:fl:lem:finite-local-lift}{7.4}
\extlabel{II:fl:cor:boundary-return-relations}{7.5}
\extlabel{II:fl:lem:weillocal-reversal}{7.6}
\extlabel{II:fl:prop:geometrization-theta}{7.7}
\extlabel{II:fl:eq:integral-composite}{7.1}
\extlabel{II:fl:eq:composite-theta}{7.2}
\extlabel{II:fl:eq:theta-sign}{7.3}
\extlabel{II:rw:eq:t-normalized}{7.4}
\extlabel{II:fl:eq:explicit-smoothing}{7.5}
\extlabel{II:rw:sec:extending-parameter}{7.4}
\extlabel{II:rw:eq:branch-coordinates}{7.6}
\extlabel{II:fl:lem:balanced-parameter-tower}{7.9}
\extlabel{II:rw:eq:node-chart}{7.7}
\extlabel{II:fl:prop:geometrized-parameter}{7.10}
\extlabel{II:rw:sec:example-curve}{7.5}
\extlabel{II:fl:eq:rank-one-section}{7.8}
\extlabel{II:fl:eq:rank-one-smoothing}{7.9}
\extlabel{II:fl:sec:hecke-extension}{8}
\extlabel{II:fl:sec:valued-nodal-family}{8.1}
\extlabel{II:fl:lem:puiseux-algebraic-closure}{8.1}
\extlabel{II:fl:lem:composed-parameter-gluing}{8.2}
\extlabel{II:fl:lem:closed-return-puncture}{8.3}
\extlabel{II:rw:eq:ula-restriction}{8.1}
\extlabel{II:fl:lem:ula-stack-descent}{8.4}
\extlabel{II:fl:lem:relative-satake-kernels}{8.5}
\extlabel{II:fl:lem:hecke-legwise-ula}{8.6}
\extlabel{II:fl:prop:hecke-equivariant-extension}{8.7}
\extlabel{II:fl:thm:compact-automorphic-family}{8.8}
\extlabel{II:fl:sec:noncharacteristic}{9}
\extlabel{II:rw:setup:rank-one}{9.1}
\extlabel{II:fl:thm:noncharacteristic-hecke-comparison}{9.2}
\extlabel{II:fl:eq:total-hecke-input}{9.1}
\extlabel{II:rw:rem:transverse-naturality}{9.3}
\extlabel{II:rw:sec:detectors}{9.2}
\extlabel{II:fl:lem:fixed-maximal-detectors}{9.4}
\extlabel{II:fl:eq:central-detector}{9.2}
\extlabel{II:rw:sec:hecke-geometry}{9.3}
\extlabel{II:rw:def:hecke-chart}{9.5}
\extlabel{II:rw:lem:hecke-cotangent-projections}{9.6}
\extlabel{II:fl:eq:leg-derivative}{9.3}
\extlabel{II:fl:eq:root-hessian}{9.4}
\extlabel{II:rw:lem:hecke-chart-parameters}{9.7}
\extlabel{II:rw:sec:isolation}{9.4}
\extlabel{II:rw:eq:dF-at-base-point}{9.5}
\extlabel{II:rw:lem:isolated-hecke-contribution}{9.8}
\extlabel{II:rw:eq:fibre-cohomology-vanishes}{9.6}
\extlabel{II:rw:sec:stabilization}{9.5}
\extlabel{II:rw:lem:exact-hyperbolic-coordinates}{9.9}
\extlabel{II:fl:eq:exact-quadratic}{9.7}
\extlabel{II:fl:lem:quadric-detection}{9.10}
\extlabel{II:fl:cor:phase-universal-local-acyclicity}{9.11}
\extlabel{II:fl:sec:boundary-whittaker-geometry-section}{9.6}
\extlabel{II:fl:prop:regular-nilpotent-branch}{9.12}
\extlabel{II:fl:sec:graded-morse-chart}{9.7}
\extlabel{II:rw:lem:equivariant-chart-section}{9.13}
\extlabel{II:fl:lem:graded-morse-chart}{9.14}
\extlabel{II:fl:eq:homogeneous-morse-graph}{9.8}
\extlabel{II:rw:rem:grading-obstruction}{9.15}
\extlabel{II:rw:sec:generic-microstalk}{9.8}
\extlabel{II:fl:lem:vacuum-microstalk-comparison}{9.16}
\extlabel{II:fl:eq:generic-microstalk}{9.9}
\extlabel{II:rw:lem:microstalk-classical-reduction}{9.17}
\extlabel{II:rw:lem:positive-weight-contraction}{9.18}
\extlabel{II:rw:lem:weight-two-vanishing-cycles}{9.19}
\extlabel{II:rw:eq:kirillov-kernel}{9.10}
\extlabel{II:rw:lem:twisted-unipotent-chart}{9.20}
\extlabel{II:rw:lem:homogeneous-vanishing-cycles}{9.21}
\extlabel{II:rw:lem:poincare-kernel}{9.22}
\extlabel{II:rw:eq:kernel-comparison}{9.11}
\extlabel{II:fl:sec:conservation}{10}
\extlabel{II:rw:setup:scaling}{10.1}
\extlabel{II:rw:lem:simultaneous-ula-lattice}{10.2}
\extlabel{II:rw:lem:valuation-successive-cycles}{10.3}
\extlabel{II:fl:eq:sign-comparison-triangle}{10.1}
\extlabel{II:fl:thm:scaling-character-conservation}{10.4}
\extlabel{II:fl:lem:sign-square}{10.5}
\extlabel{II:fl:sec:trace-detector}{10.3}
\extlabel{II:rw:lem:inertia-hyperbolic-exchange}{10.6}
\extlabel{II:rw:eq:inertia-trace-factor}{10.2}
\extlabel{II:fl:thm:homogeneous-detector}{10.7}
\extlabel{II:fl:eq:braden-recollement}{10.3}
\extlabel{II:fl:eq:detector-finite-trace}{10.4}
\extlabel{II:fl:sec:morse-geometry}{10.4}
\extlabel{II:fl:prop:composite-trace-nonzero}{10.9}
\extlabel{II:fl:eq:puncture-special-microfunctor}{10.5}
\extlabel{II:fl:sec:arithmetic-trace}{11}
\extlabel{II:rw:setup:trace}{11.1}
\extlabel{II:rw:eq:theta-alpha}{11.1}
\extlabel{II:fl:thm:arithmetic-family-trace}{11.2}
\extlabel{II:fl:eq:trace-empty-map}{11.2}
\extlabel{II:rw:rem:trace-conventions}{11.3}
\extlabel{II:rw:def:coefficient-functions}{11.4}
\extlabel{II:fl:lem:twisted-representation-trace}{11.5}
\extlabel{II:fl:lem:regular-component-selector}{11.6}
\extlabel{II:fl:eq:component-twisted-character}{11.3}
\extlabel{II:fl:eq:family-excursion-selector}{11.4}
\extlabel{II:rw:def:correspondence-kernel}{11.8}
\extlabel{II:fl:eq:trace-relative-Hom}{11.5}
\extlabel{II:fl:eq:trace-six-functor}{11.6}
\extlabel{II:fl:lem:closed-relative-trace}{11.9}
\extlabel{II:fl:lem:closed-weil-transport}{11.10}
\extlabel{II:fl:eq:trace-Weil-edge-square}{11.7}
\extlabel{II:rw:eq:pairing-coefficient}{11.8}
\extlabel{II:rw:fig:two-orders}{2}
\extlabel{II:rw:rem:lafforgue-conditional}{11.11}
\extlabel{II:fl:lem:excursion-selector-contraction}{11.12}
\extlabel{II:fl:cor:arithmetic-family-eigenfunction}{11.13}
\extlabel{II:fl:sec:exceptional-assembly}{12}
\extlabel{II:fl:prop:passive-bundle-restriction}{12.1}
\extlabel{II:rw:eq:fixed-auxiliary-fibre}{12.1}
\extlabel{II:fl:thm:weyl-prime-realization}{12.2}
\extlabel{II:rw:prop:restricted-family}{12.3}
\extlabel{II:rw:rem:convention-robust}{12.4}
\extlabel{II:rw:app:computer}{A}
\extlabel{II:rw:sec:notation}{A}

\maketitle
\begin{abstract}
Let \(G\) be a split semisimple group whose simple factors are of
classical type, over a global function field \(F\) of arbitrary
positive characteristic. We prove that every semisimple elliptic
Langlands parameter
\(\Gamma_F\to\widehat G(\overline{\mathbb Q}_\ell)\) is the
parameter of a cusp form on \(G\), in the sense of V.~Lafforgue's
excursion operators; we call such a form an automorphic realization
of the parameter. Neither \(F\) nor its field of constants is
extended.

We start from L.~Lafforgue's theorem for general linear groups and
use automorphic descent and the theta correspondence. The work is
to prove that the descent does not vanish over \(F\), to carry out
the computations with root subgroups in small characteristic, in
particular in characteristic two, and to identify the parameter
itself and not only its unramified Hecke eigenvalues.

This is the third of three papers. Together with the first, which
contains the arithmetic foundations, and the second, which treats
the exceptional types by a geometric method, it gives automorphic
realizations of semisimple parameters on all split reductive groups,
with a restriction on the characteristic for the exceptional types
only.
\end{abstract}

{\small\noindent\textbf{2020 Mathematics Subject Classification.} 11F70, 11R39 (primary); 22E50, 22E55, 11F27 (secondary).

\par}

\tableofcontents
\bigskip

\section{Introduction}
\label{rw:sec:III-introduction}

Let \(F\) be the function field of a curve over a finite field and
let \(G\) be a split reductive group over \(F\). Vincent Lafforgue
decomposed the space of cusp forms on \(G\) according to semisimple
Langlands parameters
\(\Gamma_F\to\widehat G(\overline{\mathbb Q}_\ell)\). His theorem
attaches a parameter to each summand of the decomposition. It does
not say which parameters occur.

For general linear groups every irreducible parameter whose
determinant has finite order occurs, by the theorem of Laurent
Lafforgue. We prove that every semisimple
elliptic parameter occurs when the simple factors of \(G\) are of
classical type, in every positive characteristic. The proof
transports cusp forms from general linear groups to \(G\) by
automorphic descent and by the theta correspondence. This is the
third paper of a series of three. The first \cite{HuI} contains
the arithmetic foundations and deduces from the present theorem,
and from its counterpart for the exceptional types \cite{HuII},
the existence of automorphic realizations of semisimple parameters on
all split reductive groups, under the conditions on the
characteristic stated there, which concern only the exceptional
factors.

\subsection{The theorem}

Let \(X/\mathbb F_q\) be a smooth projective geometrically connected
curve, let \(F=\mathbb F_q(X)\), and put \(p=\operatorname{char}F\).
Fix a prime \(\ell\ne p\), put \(k=\overline{\mathbb Q}_\ell\), and
write \(\Gamma_F=\operatorname{Gal}(F^{\mathrm{sep}}/F)\). For a
split connected reductive group \(G/F\), the dual group
\(\widehat G\) is taken over \(k\).

\begin{definition}\label{fl:def:intro-parameter}
A \emph{parameter} is a continuous homomorphism
\(\sigma:\Gamma_F\to\widehat G(k)\) unramified at all but finitely
many places. It is \emph{semisimple} if the identity component of
the Zariski closure of its image is reductive. It is \emph{elliptic}
if
\[
 C_{\widehat G}(\operatorname{im}\sigma)/Z(\widehat G)
 \quad\text{is finite}.
\]
\end{definition}

The link between cusp forms and parameters is given by excursion
operators. An excursion datum consists of a finite set \(I\), a
function
\(f\in k[\widehat G\backslash\widehat G^I/\widehat G]\), invariant
under simultaneous left and right multiplication, and a tuple
\(\boldsymbol\gamma\in\Gamma_F^I\). Lafforgue's operator
\(S_{I,f,\boldsymbol\gamma}\) acts on cusp forms: it creates an
invariant vector in the cohomology of shtukas with legs indexed by
\(I\), transports it by \(\boldsymbol\gamma\), and contracts with an
invariant covector representing \(f\)
\cite[\S\S0.3--0.5]{VLa18}. These operators commute, and a cusp
form \(\varphi\) has parameter \(\sigma\) when
\begin{equation}\label{fl:eq:main-full-label}
 S^{\mathrm{fun}}_{I,f,\boldsymbol\gamma}\varphi
 =f\bigl((\sigma(\gamma_i))_{i\in I}\bigr)\varphi
 \qquad\text{for every excursion datum }(I,f,\boldsymbol\gamma).
\end{equation}
We write \(\nu_\sigma(I,f,\boldsymbol\gamma)\) for the scalar on the
right. A nonzero cusp form \(\varphi\) which satisfies
\eqref{fl:eq:main-full-label} is called an \emph{automorphic
realization} of \(\sigma\), and we say that it \emph{realizes}
\(\sigma\). The superscript in \(S^{\mathrm{fun}}\) records that we need
these operators on functions that are not yet known to be cuspidal;
on cusp forms \(S^{\mathrm{fun}}\) is Lafforgue's operator, and the
extension is constructed in
\cite[Section~\xnum{I}{fl:sec:compact-foundations}]{HuI}.

\begin{theorem}\label{rw:thm:III-main}
Let \(G/F\) be split semisimple with simple factors of types
\(A\), \(B\), \(C\), \(D\), in any positive characteristic. Let
\(\sigma:\Gamma_F\to\widehat G(k)\) be a semisimple elliptic
parameter. Then there are an open compact subgroup
\(K\subset G(\mathbb A_F)\) and a nonzero cusp form
\(\varphi_\sigma\) on \(G(F)\backslash G(\mathbb A_F)/K\) satisfying
\eqref{fl:eq:main-full-label}.
\end{theorem}

This is Theorem~\ref{fl:thm:classical-realization}. The cusp form
lives over \(F\) itself: neither the field nor its field of
constants is extended. The theorem covers every group in an
isogeny class, not only the simply connected and adjoint ones, and
every characteristic, including \(p=2\). The parameter is recovered
through every excursion operator. This is more than the equality
of Hecke eigenvalues at the unramified places which the descent
method gives directly, and for the even orthogonal groups, where
the standard representation determines a parameter only up to an
outer automorphism, the difference matters.

The function \(\varphi_\sigma\) is a nonzero element of the
excursion summand of \(\sigma\), and it is not unique. We do not
determine multiplicities, the structure of packets, or
compatibility with the local correspondence at the ramified
places.

\subsection{Relation to earlier work}
\label{rw:sec:earlier-work}

\emph{General linear groups and excursion operators.}
Laurent Lafforgue proved the correspondence for irreducible
\(\mathrm{GL}_n\)-parameters with finite-order determinant
\cite[Introduction, Theorem \textup{(i)}$_n$--\textup{(ii)}$_n$]{LLa02}.
For a split reductive group, Vincent Lafforgue constructed the
decomposition of cusp forms by parameters \cite[Theorem~0.1]{VLa18}.
That theorem identifies the parameters of the summands that occur;
that the summand of a prescribed parameter is nonzero is a separate
assertion, and it is the subject of this series of papers. For a split
semisimple group and a parameter which is everywhere unramified
and has Zariski dense image, \cite[Theorem~1.1]{BHKT2019} gives,
after a finite Galois extension of the function field, a cuspidal
representation whose unramified components have the Satake
parameters prescribed by the parameter. Our
conclusion keeps the field fixed.

\emph{Descent and theta correspondence.}
The construction starts from automorphy for general linear
groups and uses automorphic descent \cite{GRS1999,GRS2011}, the
theta correspondence \cite{Rallis1984}, and the theory of
automorphic $L$-functions over function fields
\cite{Lomeli2009,Lomeli19}.
The work here is to prove nonvanishing over \(F\), to carry out the
necessary coordinate calculations in small characteristic, in
particular in characteristic two, and to identify the parameter
itself and not only its unramified Hecke eigenvalues.

In characteristic two the orthogonal groups are defined by
quadratic forms, and one step of the even orthogonal descent, which
in odd characteristic divides a quadratic exponent by two, is
replaced by an argument with the Cartier operator
(Section~\ref{fl:sec:char2-d}).

\subsection{Organization}

Section~\ref{rw:sec:descent-route} explains the construction
without proofs, Section~\ref{rw:sec:inputs} lists the results we
import, including those of \cite{HuI}, and
Section~\ref{fl:sec:parameters-parameters} fixes conventions.
Section~\ref{fl:sec:classical-descent} contains what is common to
all cases: how the parameter is recovered from its standard
representation, and the tools for comparing Fourier coefficients.
Section~\ref{fl:sec:common-descent} constructs the Eisenstein
residue. Sections~\ref{fl:sec:orthogonal-descent},
\ref{fl:sec:odd-symplectic} and~\ref{fl:sec:char2-d} treat the
orthogonal descents, and
Section~\ref{rw:sec:orthogonal-realization} deduces the theorem for
orthogonal and spin groups. Sections~\ref{fl:sec:odd-theta}
and~\ref{fl:sec:classical-double-line} treat the symplectic groups
by the theta correspondence, and Section~\ref{fl:sec:CLA-proof}
assembles the cases. A list of notation is at the end, and
Appendix~\ref{rw:app:computer} lists the identities which were
also checked by computer.

\section{Overview of the construction}
\label{rw:sec:descent-route}

This section describes the proof of Theorem~\ref{rw:thm:III-main}
without giving it. The construction starts
from cusp forms on general linear groups, which exist by the
theorem of L.~Lafforgue, and transports them to \(G\) by integral
operators. Functions are present from the beginning, and the
difficulty is to show that the operators do not annihilate them.

In type \(A\) the parameter is lifted to a general linear group,
and the correspondence of L.~Lafforgue applies
(Theorem~\ref{fl:thm:type-a-realization}). The rest of this
outline is about the symplectic and orthogonal cases.

\emph{From the parameter to general linear groups.} Let
\(\varrho=\operatorname{Std}\sigma\) be the
composite of \(\sigma\) with the standard representation of
\(\widehat G\). Since \(\sigma\) is elliptic, \(\varrho\) is a sum
of pairwise nonisomorphic irreducible representations
\(\varrho_i\), each of which preserves a form of the same type,
symmetric or alternating
(Proposition~\ref{fl:prop:prelim-block}). Each \(\varrho_i\) is
the parameter of a cuspidal representation \(\Pi_i\) of a general
linear group. The problem is to make a function on \(G\) out of
the \(\Pi_i\).

\emph{Orthogonal descent.} As in the work of Ginzburg, Rallis and
Soudry, we regard
the product of these general linear groups as a Levi subgroup of a
classical group \(S\) about twice as large as \(G\), and form the
Eisenstein series on \(S\) induced from the \(\Pi_i\). That
\(\varrho_i\) preserves a form of the given type is reflected in a
pole of an \(L\)-function of \(\Pi_i\), and this pole produces a
pole of the Eisenstein series. Its residue is a space of functions
on \(S(F)\backslash S(\mathbb A)\) which are square integrable
modulo the centre
(Section~\ref{fl:sec:common-descent}). The group \(S\) contains a
unipotent subgroup \(U_{\rm desc}\) with a character
\(\psi_{\rm desc}\) whose stabilizer contains \(G\). The
\emph{descent} of a function \(E\) in the residue is the function
\[
 g\longmapsto\int_{U_{\rm desc}(F)\backslash U_{\rm desc}(\mathbb A)}
     E(ug)\,\psi_{\rm desc}(u)^{-1}\,du,
 \qquad g\in G(\mathbb A).
\]
In words: one integrates \(E\) over the directions of \(S\) which
do not belong to \(G\), against a character, and what remains is a
function on \(G(F)\backslash G(\mathbb A)\).

\emph{Two separate questions.} At an unramified place the local
component of the residue is a subquotient of an explicit induced
representation, and the corresponding local operation, the Jacquet
module twisted by \(\psi_{\rm desc}\), is exact. The twisted
Jacquet module of the induced representation can be computed, and
its unramified constituents have the Satake parameter of
\(\sigma\) (Section~\ref{fl:sec:orthogonal-descent}). In the
smallest case, the descent from \(\operatorname{SO}_5\) to a torus
of dimension one, it is the sum of two characters, inverse to each
other, if the torus is split, and it is zero otherwise
(Section~\ref{rw:sec:smallest-case}). This gives
the Hecke eigenvalues of the descent, provided the descent is not
zero; it says nothing if it is zero. That the descent is not zero
is a global statement. The residue has a nonzero Fourier
coefficient of another kind, which comes from the Whittaker
coefficients of the \(\Pi_i\)
(Proposition~\ref{fl:lem:residual-analytic}). We show that the Whittaker
coefficient of the descent is not zero by transforming one
coefficient into the other. The tool is elementary
(Lemma~\ref{fl:lem:odd-exchange}): when two unipotent subgroups
\(X\) and \(Y\) are put in duality by the commutator and a
character, an integral over \(Y(F)\backslash Y(\mathbb A)\) may be
exchanged for an integral over
\(X(F)\backslash X(\mathbb A)\) without affecting vanishing. A
proof of nonvanishing is a sequence of such exchanges, sometimes a
long one, and its whole difficulty is to keep track of the root
subgroups involved
(Sections~\ref{fl:sec:orthogonal-descent}
and~\ref{fl:sec:odd-symplectic}).
Figures~\ref{rw:fig:interleave}--\ref{rw:fig:char2-cross} show
these subgroups in small cases.

\emph{Small characteristic.} The exchanges rest on the commutator
relations between root subgroups, with their structure constants,
and on Fourier analysis on \(F\backslash\mathbb A\). For an odd
orthogonal target the argument is the same in all
characteristics, once the orthogonal group is defined by a
quadratic form and not by a bilinear form. For an even orthogonal
target one step moves a Fourier coefficient from the trivial
character of a root subgroup to a nontrivial one, and in odd
characteristic it does so by a computation in which a quadratic
exponent is divided by two. In characteristic two we replace it by
the following observation: the function
\(a\mapsto\psi(sa^2)\) is then an additive character of \(a\), so
it is of the form \(\psi(C_\psi(s)a)\), and the map \(C_\psi\),
which is computed by the Cartier operator, is surjective
(Section~\ref{fl:sec:char2-d}).

\emph{Symplectic groups.} For a symplectic group we do not use a
descent but the theta lift from an even orthogonal group, which on
parameters adds a trivial line to the standard representation.
Nonvanishing and the Hecke eigenvalues both follow from one
computation, that of a Jacquet module of the Weil representation
(Sections~\ref{fl:sec:odd-theta}
and~\ref{fl:sec:classical-double-line}).

\emph{From Hecke eigenvalues to the parameter.} In these cases the
outcome is a nonzero function on \(G\) which has the Hecke
eigenvalues of \(\sigma\) at almost all places and a nonzero
Whittaker coefficient. This is less than what the theorem asserts,
which concerns all excursion operators. The gap is closed by the
arithmetic results of \cite{HuI}: such a function is cuspidal because \(\sigma\) is
elliptic, the cusp forms with these Hecke eigenvalues have
parameters whose standard representations are isomorphic to
\(\varrho\), and for the groups in question this determines the
parameter up to conjugacy, or up to the outer automorphism in the
even orthogonal case, which is then dealt with separately
(Proposition~\ref{fl:prop:prelim-full-parameter}).

\section{Results used}
\label{rw:sec:inputs}

We collect the theorems on which the construction rests, in the
form in which they are used. Precise references to the individual
statements are repeated at each point of use.

\subsection{From the literature}

\begin{extinput}[General linear groups]\label{rw:in:llafforgue}
Let \(\varrho\) be a continuous irreducible \(n\)-dimensional
\(\overline{\mathbb Q}_\ell\)-representation of \(\Gamma_F\),
unramified at almost all places, whose determinant has finite order.
\begin{enumerate}
\item There is a cuspidal automorphic representation \(\pi\) of
\(\mathrm{GL}_n(\mathbb A_F)\) whose Satake parameters at the
unramified places are the eigenvalues of geometric Frobenius
elements in \(\varrho\)
\cite[Introduction, Theorem \textup{(i)}$_n$--\textup{(ii)}$_n$]{LLa02}.
\item The Frobenius eigenvalues of \(\varrho\) at the unramified
places are algebraic numbers all of whose complex absolute values
are one \cite[Theorem~VII.6]{LLa02}.
\item The representation \(\pi\) is tempered at every place
\cite[Theorem~VI.10(i)]{LLa02}.
\end{enumerate}
\end{extinput}

In part (1) the Hecke operators act by right translation, as in
Section~\ref{fl:sec:parameters-parameters}. The statement does not
depend on the conventions of \cite{LLa02} for Hecke operators and
for Frobenius elements: a change of either convention replaces
$\varrho$ by its dual and $\pi$ by its contragredient, and the
theorem applies to all irreducible representations.

Parts (1) and (3) are the starting point of the construction; part
(2) is the source of the purity theorem of
\cite[Section~\xnum{I}{fl:sec:arithmetic-purity}]{HuI}.

\begin{extinput}[Eisenstein series, Whittaker functionals and the
Weil representation]\label{rw:in:descent}
We follow the descent method of
Ginzburg, Rallis and Soudry \cite{GRS1999,GRS2011}: one forms the
residue of an Eisenstein series on a larger classical group, induced
from self-dual cuspidal representations of general linear groups,
and takes a Fourier coefficient of it. No theorem is quoted from
those works. The statements we do quote are the following.
\begin{enumerate}
\item Cusp forms of fixed level on a group over a function field
have compact support modulo the centre
\cite[Chapter~I, \S5.3 and Proposition~5.3]{Morris1982}.
\item A function of finite level agrees with its constant terms
far in the cusps \cite[Chapter~I, \S5.9]{Morris1982}; consequently
an automorphic form on which the centre acts through a unitary
character, and whose constant terms have exponents in the negative
chamber, is square integrable modulo the centre (the estimate is
written out
in the proof of
Lemma~\ref{fl:lem:residual-image-square-integrable}). For a maximal
parabolic subgroup and unitary cuspidal data, at a fixed level, the
intertwining operator and the Eisenstein series are rational
functions on the complex torus of unramified characters by which
the data are twisted. Along the real points of this torus, with
parameter $s\in\mathbb R$ and $s=0$ the trivial character, they are
holomorphic at $s=0$ and have at most simple poles for $s>0$
\cite[Chapter~III, Lemmas~3.2 and~3.5, Theorem~5.2]{Morris1982}.
\item Over a nonarchimedean local field of any characteristic,
the intertwining operators for tempered inducing data are given
by convergent integrals in the open positive chamber
\cite[Proposition~IV.2.1]{Waldspurger2003}, and on the spherical
vector of an unramified principal series they are given by the
formula of Gindikin and Karpelevich
\cite[Theorem~3.1]{Casselman80}.
\item The Whittaker functional on a principal series
representation is given by an integral over the open cell
\cite[Theorems~1.4 and~1.6, Corollary~1.7]{CS80}, with the
unramified value of \cite[Theorem~5.4]{CS80}.
\item Eisenstein series over function fields continue
meromorphically, with the constant-term formulas of
\cite[Theorem~2.3, (6.2), (6.4), (6.17)]{G2BernsteinLapid24}; pseudo-Eisenstein
series span the functions of compact support
\cite[\S9.2, (9.3)]{G2BernsteinLapid24}. In the same
work automorphic forms are characterized by finite systems of
difference equations satisfied by the cuspidal projections of
their constant terms
\cite[\S9.1]{G2BernsteinLapid24}.
\item The theta distribution of the Weil representation is
invariant under rational points
\cite[\S\S29--30 and 40--41]{Weil64}. The metaplectic
cocycle in odd characteristic is described in \cite{Rao1993}.
\end{enumerate}
What is proved here, and not taken from the literature, is the
nonvanishing of the descent over $F$, the identification of its
excursion parameter, and every argument in characteristic two.
\end{extinput}

\subsection{From the first paper}
\label{rw:sec:from-I}

The arithmetic part of the argument is contained in \cite{HuI}. It
is applied in Section~\ref{fl:sec:classical-descent}, up to
Proposition~\ref{fl:prop:prelim-full-parameter}, and in the
sections where the realization theorems are proved. We use the
following definitions and statements; a reader who accepts them
does not need the rest of that paper.
\begin{enumerate}
\item \emph{Excursion operators on functions.} For a level $N$ the
excursion operators act on the functions with compact support on
$Y_N=G(F)\backslash G(\mathbb A_F)/K_N$, through the cohomology of
stacks of shtukas, and $S_e^{\mathrm{fun}}$ is defined on all
functions on $Y_N$ by transposition
(Definition~\xref{I}{fl:def:function-excursion-action}). On cusp
forms it is the operator of V.~Lafforgue. The cohomology in
question is finitely generated over the spherical Hecke algebra at
one place
(Proposition~\xref{I}{fl:prop:classical-one-place-finiteness}).
\item \emph{Purity and fields of coefficients.} A semisimple
elliptic parameter with values in a semisimple group is strongly
pure
(Theorem~\xref{I}{fl:thm:arithmetic-strong-purity}). We also use
Lemma~\xref{I}{fl:lem:arithmetic-finite-coefficients} on compact
subgroups of $\mathrm{GL}_n(k)$ and the decomposition of a parameter
into a twist by the constant field and a parameter
$\sigma^{\mathrm{fin}}$
(Lemma~\xref{I}{fl:lem:finite-coefficients}).
\item \emph{From Hecke eigenvalues to the parameter.}
Proposition~\xref{I}{fl:prop:full-label-cuspidality}, which shows
that a function with the Hecke eigenvalues of an elliptic parameter
at almost all places is cuspidal, and
Lemma~\xref{I}{rw:lem:noncuspidal-levi-parameter}, the form of
this statement for a subalgebra of the Hecke algebra;
Lemma~\xref{I}{fl:lem:faithful-satake-model}, by which the Hecke
operators attached to one representation with finite kernel
suffice; and Lemma~\xref{I}{fl:lem:hecke-moment-extraction}, which
extracts an eigenfunction from a pairing.
\item \emph{Irreducible constituents.} An admissible subspace of
smooth vectors in a unitary representation is semisimple
(Lemma~\xref{I}{fl:lem:unitary-admissible-semisimplicity}), and
Proposition~\xref{I}{fl:prop:restricted-tensor-unitary-image} on
images of restricted tensor products.
\item \emph{Isogenies.} The pullback of cusp forms along a
homomorphism with central kernel and normal image
(Lemma~\xref{I}{fl:lem:arithmetic-central-pullback}), the descent
along the quotient by a central torus
(Lemma~\xref{I}{fl:lem:cuspidal-central-quotient}), and the
reduction of the existence of a cusp form with a given elliptic
parameter to simply connected simple groups
(Corollary~\xref{I}{fl:cor:simple-group-reduction}).
\end{enumerate}
Those conventions of
\cite[Section~\xnum{I}{fl:sec:parameters-parameters}]{HuI} which are
used in this paper are repeated in
Section~\ref{fl:sec:parameters-parameters}.

\section{Conventions}
\label{fl:sec:parameters-parameters}
\label{fl:app:conventions}

We fix the normalizations of Frobenius, of the Satake equivalence
and of class field theory used in the whole paper, and define the
excursion summand attached to a parameter. The spaces of functions
on which excursion operators act are constructed in
Sections~\xref{I}{fl:sec:compact-foundations}
and~\xref{I}{rw:sec:function-spaces-section}.

\subsection{Frobenius and the Satake equivalence}

Let $\deg_F:\Gamma_F\to\widehat{\mathbb Z}$ be the homomorphism
given by the action on the constant field, normalized so that an
arithmetic Frobenius element has degree $1$. A
geometric Frobenius element at a place $v$ of degree $d_v$ has
degree $-d_v$. The Satake equivalence, for $G$ and for all its Levi
subgroups, is normalized by one square root $q^{1/2}\in k$ chosen
once and for all. When $q$ is the square of an integer we take
the positive root; then in all cases there is an isomorphism of
$k$ with $\mathbb C$ which maps $q^{1/2}$ to the positive square
root of $q$.

\subsection{The centre and class field theory}

Let $T_G=(Z_G^\circ)_{\mathrm{red}}$ and
\[
 C_{T_G}=T_G(F)\backslash T_G(\mathbb A_F),\qquad
 \deg(t)(\chi)=\sum_v d_v\,v(\chi(t_v))
\]
for a character $\chi$ of $T_G$. This defines a homomorphism
$\deg:C_{T_G}\to X_*(T_G)$. The degree of the bundle attached to
$t$ is $-\deg(t)$.

\begin{definition}\label{fl:def:central-period-lattice}
A \emph{central lattice} is a free subgroup
$\Xi\subset C_{T_G}$ on which $\deg$ is injective and whose image
under $\deg$ has finite index in $X_*(T_G)$. A function on
$G(F)\backslash G(\mathbb A_F)$ is \emph{invariant under $\Xi$}
if it is invariant under translation by the elements of $\Xi$.
\end{definition}

The quotient of $C_{T_G}$ by a central lattice and an open
compact subgroup is finite.

Class field theory is normalized by the arithmetic Artin map,
$\operatorname{Art}_v(\varpi_v)=\Frob_v^{\mathrm{arith}}$, and a
character $\chi$ of $\Gamma_F$ corresponds to the character
\[
 \operatorname{CFT}_{\Gm}(\chi)(t)
       =\chi(\operatorname{Art}(t)^{-1})
\]
of the idele class group; for a split torus one takes the product
over a basis of characters. Right translation by $a$ is denoted
$T_a$, $(T_ah)(g)=h(ga)$. With these conventions the excursion
operator of a character $\lambda$ of $\widehat T_G$ and a
geometric Frobenius element at $v$ is $T_{\lambda(\varpi_v)}$
\cite[Proposition~6.2]{VLa18}, and a parameter of the form
$c^{\deg_F}$ corresponds to the character $t\mapsto c^{-\deg(t)}$.
Let $\alpha_G:\widehat G\to\widehat T_G$ be the homomorphism dual
to the inclusion $T_G\to G$. The \emph{central character} of a
parameter $\sigma$ is
\[
 \omega_\sigma=\operatorname{CFT}_{T_G}(\alpha_G\sigma),
\]
a character of $C_{T_G}$. This is the character which occurs in
Theorem~\xref{I}{fl:thm:central-period-realization}.

\subsection{Excursion summands}

\begin{definition}\label{fl:def:full-excursion-summand}
Let $V$ be a finite-dimensional vector space on which the
excursion operators $S_e$ act, for all finite sets $I$, all
functions $f$ and all tuples in $\Gamma_F^I$; they generate a
commutative algebra $\mathcal B$ of endomorphisms. Let
$\mathfrak m_\sigma\subset\mathcal B$ be the ideal generated by
the operators $S_e-\nu_\sigma(e)$. The \emph{excursion summand}
of $\sigma$ in $V$ is the generalized eigenspace
\[
 V_{\nu_\sigma}=\bigcup_{n\ge1}
     \{v\in V:\mathfrak m_\sigma^nv=0\}.
\]
For a space which is a union of subspaces $V$ of this kind, the
excursion summand is the union of the $V_{\nu_\sigma}$.
\end{definition}

The definition involves the excursion operators for all tuples
in the Galois group; the Hecke operators at the unramified places
are among them. A nonzero excursion summand in a space of
finite dimension contains a joint eigenvector of the excursion
operators, with eigenvalues $\nu_\sigma(e)$: the commuting
operators $S_e-\nu_\sigma(e)$ are nilpotent on it. So the
existence of a nonzero summand and the existence of an
eigenfunction are equivalent.

\section{Parameters and Fourier coefficients}
\label{fl:sec:classical-descent}
\label{fl:sec:parameters}

This paper proves Theorem~\ref{fl:thm:classical-realization}: for
the classical groups, every elliptic parameter is the parameter of
a cusp form, in every characteristic. The starting point is L.~Lafforgue's
correspondence for general linear groups, applied to the standard
representation $\varrho=\operatorname{Std}\sigma$ of the parameter.
The form preserved by $\varrho$ determines an Eisenstein series on a larger
classical group; a Fourier coefficient of its residue is a function
on the group we want, the \emph{descent} of Ginzburg, Rallis and
Soudry. For part of the symplectic case the descent is
replaced by a theta lift.

There are two separate questions. A local computation of Jacquet
modules identifies the Hecke eigenvalues of a descent \emph{if the
descent is nonzero}. That it is nonzero is a global statement, which
we prove by comparing Fourier coefficients over $F$ itself. The
comparison uses explicit root subgroups, and this is where
characteristic two needs separate calculations
(Section~\ref{fl:sec:char2-d}). Once a nonzero function with
the right Hecke eigenvalues is found, the results of
\cite{HuI} show that it is cuspidal and has the
parameter $\sigma$, for the excursion operators of all tuples
(Proposition~\ref{fl:prop:prelim-full-parameter}).

The present section collects what is common to all cases: how
$\sigma$ is recovered from $\varrho$
(Lemma~\ref{fl:lem:prelim-form},
Proposition~\ref{fl:prop:prelim-block}), the order of the poles of
the relevant $L$-functions (Lemma~\ref{fl:lem:prelim-pole}), the
recognition statement just mentioned, the case of type $A$
(Theorem~\ref{fl:thm:type-a-realization}), and two general facts
about Fourier coefficients
(Lemmas~\ref{fl:lem:odd-exchange} and~\ref{fl:lem:odd-averaging}).

Throughout the paper $k=\overline{\mathbb Q}_\ell$ with $\ell\ne p$.
Integrals have complex values, compared with $k$ through a fixed
isomorphism $\iota:k\simeq\mathbb C$ which maps the chosen
$q^{1/2}$ to the positive square root of $q$; so the Satake
parameters defined with $q^{1/2}$ are those of normalized
induction with the positive modulus character. All inductions are
normalized.
For a unipotent group $U$ we put
$[U]=U(F)\backslash U(\mathbb A_F)$, with the measure of volume one,
and we fix a nontrivial character
$\psi:F\backslash\mathbb A_F\to\mathbb C^\times$. The irreducible
summands of $\varrho$ are denoted $\varrho_i$. In computations with roots,
$E_{ab}$ is the matrix sending the basis vector $b$ to $a$, and
$x_\alpha(t)$ is the full matrix of the root subgroup, including its
quadratic entries when the root is short. The table shows where each
kind of input is established.
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{.25\textwidth}
                >{\raggedright\arraybackslash}p{.34\textwidth}
                >{\raggedright\arraybackslash}p{.27\textwidth}}
\toprule
Input & Assertion needed & Location\\ \midrule
Self-dual general-linear blocks & A residual representation with a
nonzero Siegel--Whittaker coefficient &
Proposition~\ref{fl:lem:residual-analytic}\\
Local descent & The parameter and the obstruction to a nonsplit
endpoint & Proposition~\ref{fl:prop:uniform-b-jacquet}\\
Global root operations & A nonzero descent over $F$ &
Propositions~\ref{fl:prop:uniform-b-nonzero},
\ref{fl:prop:even-generic-nonzero},
\ref{fl:prop:char2-direct-generic}\\
Quadratic kernels & Nonzero lifts and spherical
Hecke equations & Corollary~\ref{fl:cor:odd-theta-moment}\\
Common arithmetic & Cuspidality and the excursion character &
Proposition~\ref{fl:prop:prelim-full-parameter}\\ \bottomrule
\end{tabular}
\end{center}

\subsection{Recovering a parameter from its standard representation}

A parameter with values in a classical group is a representation
together with a form. The first lemma says that the representation determines the form
up to isometry. In even orthogonal dimension this leaves the outer
automorphism: two parameters with the same standard representation
are conjugate in the orthogonal group, and not necessarily in the
special orthogonal group.

\begin{lemma}[Forms and simultaneous conjugacy]
\label{fl:lem:prelim-form}
Let $r$ and $r'$ be semisimple representations of a group $\Gamma$
on a finite-dimensional $k$-vector space $V$ which preserve, up to
the same character $\chi$ of $\Gamma$, a nondegenerate symmetric or
alternating form $B$. If $r\simeq r'$, then $r'=grg^{-1}$ for an
isometry $g$ of $B$. If $B$ is symmetric and $\dim V$ is odd, $g$
can be taken of determinant one.
\end{lemma}
\begin{proof}
This is an instance of the following. Let $T$ be a
representation of $\mathrm{GL}(V)$ with an open orbit $\mathcal O$,
let $b\in\mathcal O$, and suppose $r$ and $r'$ both multiply $b$ by
$\chi$. Choose $a\in\mathrm{GL}(V)$ with $r'=ara^{-1}$. Then
$b'=a^{-1}b$ is again multiplied by $\chi$ under $r$. If $b'=cb$
for some $c$ in the centralizer $C$ of $r$, then $g=ac$ stabilizes
$b$ and $grg^{-1}=r'$. So it suffices to show that $C$ acts
transitively on
\[
 \mathcal N=\mathcal O\cap E,\qquad
 E=\{t\in T:r(\gamma)t=\chi(\gamma)t\text{ for all }\gamma\}.
\]
Let $H$ be the Zariski closure of $r(\Gamma)$, a reductive group.
The line $kb$ is stable under $r(\Gamma)$, hence under $H$, and $H$
acts on it through an algebraic character which extends $\chi$; we
denote this character by $\chi$ as well. At a point $t\in\mathcal N$ the map $\xi\mapsto\xi t$ from
$\mathfrak{gl}(V)$ to $T$ is surjective, because $\mathcal O$ is
open, and it is $H$-equivariant when the action of $H$ on $T$ is
twisted by $\chi^{-1}$. Taking invariants under $H$ is exact, so
the Lie algebra $\mathfrak{gl}(V)^H$ of $C$ maps onto $E$. Hence
every orbit of $C$ on $\mathcal N$ is open. But $\mathcal N$ is a
nonempty open subset of the vector space $E$ and therefore
irreducible, so it cannot contain two disjoint nonempty open
subsets. Thus $\mathcal N$ is a single orbit.

Take $T$ to be the space of symmetric or alternating bilinear
forms, in which the nondegenerate forms are an open orbit with
stabilizer the isometry group. In odd dimension $-1$ is an isometry
of determinant $-1$ which acts trivially by conjugation.
\end{proof}

\begin{proposition}[The blocks of an elliptic parameter]
\label{fl:prop:prelim-block}
Let $r$ be a semisimple representation of $\Gamma$ on $V$
preserving a nondegenerate symmetric or alternating form $B$ up to
a character $\chi$; in the symmetric case assume $\dim V\ge3$. The
following are equivalent.
\begin{enumerate}
\item The centralizer of $r$ in the group of similitudes of $B$ is
finite modulo scalars.
\item $V$ is an orthogonal direct sum of pairwise nonisomorphic
irreducible subrepresentations $V_i$, and the restriction of $B$
to each $V_i$ is nondegenerate.
\end{enumerate}
If $B$ is alternating and $\dim V_i=2d_i$, then
$\det V_i=\chi^{d_i}$.
\end{proposition}
\begin{proof}
Write $V=\bigoplus_WW\otimes M_W$, the sum being over the
irreducible representations and $M_W$ the multiplicity spaces. The
form pairs the summand of $W$ with that of
$W^*=W^\vee\otimes\chi$ and with no other.

Assume (1). If some $W\not\simeq W^*$ occurs, then for every
$t\in k^\times$ the transformation equal to $t$ on $W\otimes M_W$,
to $t^{-1}$ on $W^*\otimes M_{W^*}$ and to $1$ on the other
summands is an isometry commuting with $r$. These form a torus
which meets the scalars in a finite group, contrary to (1); in the
symmetric case this uses $\dim V\ge3$ when there is no other
summand. So every $W$ that occurs satisfies $W\simeq W^*$. By
Schur's lemma the form on $W\otimes M_W$ is then $b_W\otimes b_M$,
where $b_W$ is the invariant form of $W$, unique up to a scalar,
and $b_M$ is a nondegenerate symmetric or alternating form on
$M_W$. The isometry group of $b_M$ commutes with $r$, and it is
infinite as soon as $\dim M_W\ge2$. Hence $\dim M_W=1$, the form
$b_M$ is symmetric, and $b_W$ has the symmetry of $B$. This is
(2).

Assume (2). A similitude commuting with $r$ acts on each $V_i$ by a
scalar $c_i$, and $c_i^2$ is its multiplier, the same for all $i$.
So it is a scalar times an element of a finite group of signs.

For the last assertion, a similitude of an alternating form in
dimension $2d$ with multiplier $c$ has determinant $c^d$.
\end{proof}

\begin{remark}
Ellipticity excludes multiplicities; it does not make the standard
representation irreducible. In particular an orthogonal elliptic
parameter has at most one line of invariants under $\Gamma_F$,
which will determine the rank of the quadratic theta lift in
Section~\ref{fl:sec:odd-theta}.
\end{remark}

\subsection{Poles of \texorpdfstring{$L$}{L}-functions}

\begin{lemma}[The order of the pole at $s=1$]
\label{fl:lem:prelim-pole}
Let $V$ be a semisimple lisse sheaf on a nonempty open
$U\subset X$, pure of weight zero. Then the order of the pole of
$L^U(s,V)$ at $s=1$ is $\dim V^{\Gamma_F}$. The function has
neither zeros nor poles at real $s>1$, nor at $s=1$ if
$V^{\Gamma_F}=0$.
\end{lemma}
\begin{proof}
By the Grothendieck--Lefschetz formula,
\[
 L^U(s,V)=\prod_{j=0}^2
 \det\bigl(1-q^{-s}\operatorname{Frob}\bigm|
 H^j_c(U_{\overline{\mathbb F}_q},V)\bigr)^{(-1)^{j+1}}.
\]
The eigenvalues of Frobenius on $H^0_c$ and $H^1_c$ have absolute
values at most $1$ and $q^{1/2}$
\cite[Theorem~3.3.1 and \S3.3.10]{Del80}, so these two factors
have no zero for real $s\ge1$. By Poincar\'e duality $H^2_c$ is the
space of coinvariants of the geometric fundamental group on $V$,
twisted by $-1$. Its eigenvalues have absolute value $q$, so the
factor for $j=2$ has no zero for $s>1$, and its order of vanishing
at $s=1$ is the multiplicity of the eigenvalue $1$ of Frobenius on
the geometric coinvariants. Since $V$ is semisimple and the
geometric monodromy group is normal in the arithmetic one, the
geometric invariants are a direct summand of $V$, isomorphic to
the coinvariants, on which the quotient group acts. That quotient
is reductive with a dense cyclic subgroup, hence diagonalizable, so
Frobenius is semisimple there and the multiplicity of the
eigenvalue $1$ is $\dim V^{\Gamma_F}$.
\end{proof}

We shall apply the lemma to the blocks $V_i$ of an elliptic
parameter. By Schur's lemma the square $L$-function of the same sign
as the form, $L(s,\Lambda^2V_i\otimes\chi^{-1})$ or
$L(s,\operatorname{Sym}^2V_i\otimes\chi^{-1})$, has a simple pole
at $s=1$, and for $i\ne j$ the function
$L(s,V_i\otimes V_j\otimes\chi^{-1})$ has neither a pole nor a zero
there. This is what prevents cancellation in the Eisenstein
coefficient of Section~\ref{fl:sec:common-descent}.

\subsection{Recognizing the parameter of a function}

The constructions of this paper produce complex-valued functions.
The next lemma moves them to the coefficient field $k$.

\begin{lemma}[Transport of coefficients]\label{fl:lem:prelim-coeff}
Let $\varphi$ be a complex cusp form of finite level, invariant under a
central lattice. Then $\iota^{-1}\circ\varphi$ is a cusp form with
values in a finite extension of $\mathbb Q_\ell$. It satisfies the
same Hecke equations as $\varphi$, and its Whittaker coefficients are the
images of those of $\varphi$.
\end{lemma}
\begin{proof}
By Harder's theorem
\cite[Theorem~1.2.1 and Corollary~1.2.3]{Harder74} the support of
$\varphi$ at a given level is compact modulo the centre, and the lattice
makes it finite modulo $G(F)$ and the level subgroup. So $\varphi$ takes
finitely many values, and their images under $\iota^{-1}$ lie in a
finite extension of $\mathbb Q_\ell$. Hecke operators, constant
terms and Whittaker coefficients at a given level are finite sums
whose coefficients are rational numbers, powers of the chosen
square root of $q$ and roots of unity; $\iota^{-1}$ respects such
sums.
\end{proof}

A smooth complex function that is not yet known to be cuspidal can
also be composed with $\iota^{-1}$: its constant terms, its Fourier
coefficients and the Hecke operators are still finite sums. Only the
argument given above for the finiteness of the field of values
uses cuspidality.

\begin{proposition}[Recognition by standard Hecke data]
\label{fl:prop:prelim-full-parameter}
Suppose that the dual group of $G$ is $\mathrm{Sp}_{2n}$,
$\mathrm{SO}_d$ with $d\ge3$, $\mathrm{GSp}_{2n}$, or
$\mathrm{GSO}_{2n}$ with $n\ge2$. Let
$\sigma:\Gamma_F\to\widehat G(k)$ be continuous, finitely ramified
and semisimple, with multiplier of finite order in the similitude
cases. Let $h\ne0$ be a smooth function of finite level on
$G(F)\backslash G(\mathbb A_F)$, and let $S$ be a finite set of
places containing the places where $h$ or $\sigma$ is ramified.
Suppose that at every place outside $S$ the Hecke operators
attached to the standard representation act on $h$ through the
coefficients of the characteristic polynomial of
$\operatorname{Std}\sigma$ of Frobenius, possibly as generalized
eigenvalues; in the similitude cases assume the same for the
multiplier, and that $h$ has the corresponding central character of
finite order. (The set $S$ may be larger than the set of ramified
places: in the applications it also contains the places where an
auxiliary additive character, a section or a level is ramified.)
\begin{enumerate}
\item If $\sigma$ is elliptic, then $h$ is cuspidal.
\item If $h$ is cuspidal, the cuspidal excursion summand of
$\sigma$ is nonzero. If moreover a Whittaker coefficient of $h$ is
nonzero, this summand contains a function with a nonzero Whittaker
coefficient.
\end{enumerate}
\end{proposition}
\begin{proof}
\step{1}{parameters with the same standard data} Let $\sigma'$ be
a continuous semisimple parameter with the same characteristic
polynomials of the standard representation at almost all places,
and the same multiplier. By Chebotarev and Brauer--Nesbitt,
$\operatorname{Std}\sigma'\simeq\operatorname{Std}\sigma$.
Lemma~\ref{fl:lem:prelim-form} then shows that $\sigma'$ is
conjugate to $\sigma$ in the stabilizer of the tensor, that is, in
$\widehat G$ or, in even orthogonal type, in the full orthogonal or
similitude group.

\step{2}{cuspidality} Suppose that $\sigma$ is elliptic and that
$h$ is not cuspidal. Let $r$ be the standard representation of
$\widehat G$, and for $u\notin S$ let $\mathscr A_u$ be the
subalgebra of the spherical Hecke algebra at $u$ generated by the
operators which correspond to the coefficients of the
characteristic polynomial of $r$, to the inverse of its
determinant and, in the similitude cases, to the multiplier and
its inverse. The spherical Hecke algebra is a finitely generated
module over $\mathscr A_u$, by the proof of
Lemma~\xref{I}{fl:lem:faithful-satake-model}(1). (The determinant of
$r$ is one in the isometry cases and a power of the multiplier in
the similitude cases.) By hypothesis $\mathscr A_u$ acts on $h$
through the generalized character $\chi_u$ given by the standard
data of $\sigma(\operatorname{Frob}_u)$. A Satake parameter over
$\chi_u$ has in the standard representation the eigenvalues of
$\operatorname{Std}\sigma(\operatorname{Frob}_u)$, which are
$\ell$-adic units because $\sigma$ is continuous; since the
weights of the standard representation, together with the
multiplier in the similitude cases, generate a subgroup of finite
index in the character group of the dual torus, every character of
the dual torus takes a unit value at such a parameter.

So Lemma~\xref{I}{rw:lem:noncuspidal-levi-parameter} applies. It
gives a proper standard Levi subgroup $M$ and a continuous
semisimple parameter $\sigma_M$ of $M$, unramified outside $S$,
such that $i\sigma_M$ and $\sigma$ have the same characteristic
polynomials of the standard representation, and the same
multiplier, at the Frobenius elements of all places outside $S$.
By step~1, $\sigma$ is conjugate to $i\sigma_M$ in $\widehat G$
or, in even orthogonal type, in the full orthogonal or similitude
group. Conjugation by an element of that group preserves
$\widehat G$ and maps $i(\widehat M)$ onto a proper Levi subgroup
of $\widehat G$. So the image of $\sigma$ lies in a proper Levi
subgroup of $\widehat G$, whose connected centre centralizes it
and has positive dimension modulo $Z(\widehat G)$. This
contradicts ellipticity.

\step{3}{the excursion summand} Assume $h$ cuspidal. The space of
cusp forms of its level and central character is finite dimensional
and is the direct sum of its generalized excursion summands.
Excursion operators commute with Hecke operators, so every
component of $h$ satisfies the same Hecke equations, and by step~1
the parameter of every nonzero component is $\sigma$ or its outer
conjugate. Some component is nonzero, and if a Whittaker
coefficient of $h$ is nonzero then it is nonzero on some component.

\step{4}{the outer automorphism} In even orthogonal type let $s$
be the isometry, defined over $F$, which exchanges the two vectors
of the last hyperbolic pair and fixes the other vectors of the
basis. Conjugation by $s$ is an automorphism of the special
orthogonal group over $F$ which induces the outer automorphism of
the dual group. It lifts to $\mathrm{GSpin}$. An element of the
Clifford group which represents $s$ is odd, so it does not lie in
$\mathrm{GSpin}$; but conjugation by it preserves the even
Clifford group $\mathrm{GSpin}$, and fixes the scalars. This holds
in characteristic two as well, where $s$ has Dickson invariant
one. By Lemma~\xref{I}{fl:lem:arithmetic-central-pullback} this
automorphism maps the summand of a parameter onto the summand of
the outer conjugate of the parameter, and it maps a Whittaker
coefficient to the Whittaker coefficient for the character which
it transports. Hence the two summands are both nonzero.
\end{proof}

\subsection{Type \texorpdfstring{$A$}{A} and lifting along a central torus}
\label{fl:sec:type-a}

\begin{lemma}[Lifting along a central torus]\label{fl:lem:central-torus-lift}
Let $1\to Z\to H'\to H\to1$ be an exact sequence of algebraic
groups over $k$ with $H$ semisimple, $H'$ connected reductive and
$Z$ a central torus. Every continuous, finitely ramified parameter
$\tau:\Gamma_F\to H(k)$ lifts to a continuous, finitely ramified
parameter $\widetilde\tau:\Gamma_F\to H'(k)$ whose image in the
abelianization of $H'$ is finite. If $\tau$ is semisimple, or
elliptic, or strongly pure, then so is $\widetilde\tau$, ellipticity
being understood modulo the centre.
\end{lemma}
\begin{proof}
A continuous lift, ramified at finitely many additional places,
exists by \cite[Lemma~5.2 and Proposition~5.3]{Conrad2011}, and it
takes values in a finite extension of $\mathbb Q_\ell$ by
Lemma~\xref{I}{fl:lem:arithmetic-finite-coefficients}. Since $H$ is
semisimple,
$Z$ is the connected centre of $H'$ and maps onto the
abelianization of $H'$ with finite kernel. Multiplying the lift by
a character with values in $Z$ that factors through the degree, as
in Lemma~\xref{I}{fl:lem:finite-coefficients}, we make its image in
the abelianization finite without changing its projection to $H$
or its restriction to inertia.

If $\tau$ is semisimple, the unipotent radical of the Zariski
closure of the image of $\widetilde\tau$ maps to a unipotent normal
subgroup of the reductive closure of the image of $\tau$, hence
trivially; it lies in the torus $Z$ and is trivial. The centralizer
of $\widetilde\tau$ maps into that of $\tau$, and the inverse image
of the centre of $H$ is the centre of $H'$; this gives ellipticity.
For purity, let $r$ be an irreducible representation of $H'$. The
representation $\operatorname{End}(r)$ factors through $H$, so at
an unramified place the ratios of the Frobenius eigenvalues of
$r\widetilde\tau$ are algebraic of absolute value one under every
embedding; and $\det r$ factors through the abelianization, so the
product of the eigenvalues is a root of unity. Hence each
eigenvalue is algebraic of absolute value one.
\end{proof}

\begin{theorem}[Type $A$]\label{fl:thm:type-a-realization}
Every continuous, finitely ramified, semisimple elliptic parameter
with values in $\mathrm{PGL}_n(k)$ has a nonzero cuspidal excursion summand on $\mathrm{SL}_n(\mathbb A_F)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{fl:lem:central-torus-lift} the parameter lifts to a
representation $\widetilde\tau$ of dimension $n$ with determinant
of finite order. It is irreducible: if it were a sum of two
subrepresentations, scaling them independently would give a torus
in the centralizer of the original parameter. By L.~Lafforgue's
theorem \cite[Introduction, assertion $(\mathrm{ii})_n$]{LLa02}
there is a cuspidal representation of
$\mathrm{GL}_n(\mathbb A_F)$ with parameter $\widetilde\tau$ and
central character of finite order. Every excursion summand that
meets it has, by the compatibility of excursion operators with
Hecke operators and by Chebotarev, the parameter $\widetilde\tau$.
Choose a function in such a summand, translate it so that it is
nonzero at the identity, and restrict it to
$\mathrm{SL}_n(\mathbb A_F)$. The restriction is cuspidal because
the unipotent radicals of the parabolic subgroups of
$\mathrm{SL}_n$ and $\mathrm{GL}_n$ coincide, and by
Lemma~\xref{I}{fl:lem:arithmetic-central-pullback} it lies in the
summand of the image of $\widetilde\tau$ in $\mathrm{PGL}_n$.
\end{proof}

\subsection{Two facts about Fourier coefficients}
\label{fl:sec:odd-tools}

For a character $\zeta$ of $[U]$ write
\[
 \mathcal F_{U,\zeta}f(g)=\int_{[U]}f(ug)\zeta(u)^{-1}\,du.
\]
Let $\mathcal V$ be a space of automorphic functions stable under
right translation. We write $(U,\zeta)\sim(U',\zeta')$ if
$\mathcal F_{U,\zeta}$ vanishes identically on $\mathcal V$ exactly
when $\mathcal F_{U',\zeta'}$ does. This relates the two
coefficients only as conditions on the whole space; it does not
compare them on an individual function. The global arguments of
this paper consist of chains of such equivalences, obtained from the
following lemma and from conjugation by elements of $G(F)$.

\begin{lemma}[Exchange of root subgroups]\label{fl:lem:odd-exchange}
Let $U$ be a unipotent group with a character $\zeta$ of $[U]$, and
let $X$ and $Y$ be vector groups which normalize $U$, preserve
$\zeta$, meet $U$ trivially and satisfy $[X,Y]\subset U$. Suppose
that $\zeta$ extends to characters of $UX$ and of $UY$, trivial on
$X$ and on $Y$, and that $(x,y)\mapsto\zeta([x,y])$ is a perfect
pairing between $X$ and $Y$ defined over $F$. Then
\[
 (UX,\zeta)\sim(U,\zeta)\sim(UY,\zeta).
\]
\end{lemma}
\begin{proof}
Since $\mathcal F_{UX,\zeta}$ is the integral of
$\mathcal F_{U,\zeta}$ over $[X]$, the vanishing of the latter
implies that of the former. Conversely, for fixed $g$ the function
$x\mapsto\mathcal F_{U,\zeta}f(xg)$ on $[X]$ has a Fourier
expansion, which is a finite sum because $f$ is smooth. By the
perfect pairing its characters are $x\mapsto\zeta([x,y])$ with
$y\in Y(F)$. Write $[x,y]=xyx^{-1}y^{-1}$. The function
$\mathcal F_{U,\zeta}f$ is equivariant on the left under
$U(\mathbb A_F)$ and invariant on the left under $Y(F)$, so
$\mathcal F_{U,\zeta}f(xy^{-1}g)=
\zeta([x,y])^{-1}\mathcal F_{U,\zeta}f(xg)$.
Hence the coefficient of this character is
$\mathcal F_{UX,\zeta}f(y^{-1}g)$. Consequently, if
$\mathcal F_{UX,\zeta}$ vanishes on $\mathcal V$, then all the
coefficients vanish, and so does
$\mathcal F_{U,\zeta}$. The statement for $Y$ follows by symmetry.
\end{proof}

The second fact is local. It computes twisted Jacquet modules of
induced representations and is the tool for
Proposition~\ref{fl:prop:uniform-b-jacquet}.

\begin{lemma}[Twisted Jacquet modules of induced representations]
\label{fl:lem:odd-averaging}
\label{fl:cor:jacquet-coset-decomposition}
Let $G$ be a reductive group over a nonarchimedean local field,
$P=MU$ and $P'$ parabolic subgroups, $\zeta$ a character of $U$,
$H\subset M$ a subgroup preserving $\zeta$, and $\chi$ a character
of $P'$. For a representative $w$ of a double coset in
$P'\backslash G/P$, taken in the Weyl group of a maximal split torus
contained in both Levi subgroups, write $P\cap w^{-1}P'w=M_w\ltimes U_w$ and
\[
 Z_w=\{M_w\gamma\in M_w\backslash M:\zeta\text{ is trivial on }
 \gamma^{-1}U_w\gamma\}.
\]
Assume that the conditions defining $Z_w$ are closed conditions on
the matrix entries of $\gamma$.
\begin{enumerate}
\item The double coset of $w$ contributes to the twisted Jacquet
module $J_{U,\zeta}(i_{P'}^G\chi)$ only through the fibres over $Z_w$.
\item Suppose that $Z_w$ is empty for all double cosets but one,
and that for this one it is a finite disjoint union of closed
orbits $M_w\gamma_jH\simeq B_j\backslash H$ admitting local sections.
Put $U_j=U\cap (w\gamma_j)^{-1}P'w\gamma_j$. Then, as a representation of
$H$,
\[
 J_{U,\zeta}(i_{P'}^G\chi)\simeq
  \bigoplus_j \operatorname{c-Ind}_{B_j}^H\left(
 (\chi\delta_{P'}^{1/2})\circ\operatorname{Ad}(w\gamma_j)\,
 \left|\det\operatorname{Ad}(\cdot)|_{\Lie U/\Lie U_j}\right|\right).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The proof has three parts: exactness of twisted coinvariants, the
computation on a single fibre, and the passage from one fibre to a
family of fibres, which is the only delicate point.

\step{1}{exactness and a single fibre}
A contracting cocharacter exhausts $U$ by compact open subgroups
$U_n$. Coinvariants for $(U_n,\zeta)$ are the image of the
projector that averages against $\zeta^{-1}$, which is exact in
characteristic zero, and $J_{U,\zeta}$ is their direct limit; so
$J_{U,\zeta}$ is exact. For a closed subgroup $L\subset U$, the
twisted coinvariants of $\operatorname{c-Ind}_L^U1$ are zero if
$\zeta|_L$ is nontrivial, and if $\zeta|_L$ is trivial they are
one-dimensional, given by integration over $L\backslash U$ against
$\zeta^{-1}$. Indeed a function with compact support modulo $L$ is
supported in $LK_0$ for a compact open subgroup $K_0$, and
averaging over a sufficiently large $U_n$ proves both statements.

\step{2}{families of fibres}
By step~1 and the filtration of the induced representation by
the double cosets, these can be treated one at a time. The piece
attached to $P'wP$ is the space of sections with compact support
of the inducing line bundle on $(M_w\ltimes U_w)\backslash P$.
Over a chart of $M_w\backslash M$ choose a continuous section
$b\mapsto\gamma(b)$ of $M\to M_w\backslash M$. Writing the points of
the fibre over $b$ as $wv\gamma(b)$ identifies this fibre with
$U_w\backslash U$ and trivializes the line bundle on it. In these
coordinates $u\in U$ acts on the fibre by right translation by
$\gamma(b)u\gamma(b)^{-1}$, and the character becomes
$\zeta_b(v)=\zeta(\gamma(b)^{-1}v\gamma(b))$.

Let a section have vanishing integrals over the fibres above
$Z_w$, and let $b$ be a point of the projection of its support. On
a small compact open chart around $b$ the supports in the fibres
lie in the image of one compact open subgroup $K'$ of $U$. If
$b\notin Z_w$, enlarge $K'$ so that it contains an element of
$U_w$ on which $\zeta_b$ is not trivial. In both cases the average
of the section over $K'$ against $\zeta_b$ vanishes at $b$, by
step~1. It vanishes near $b$ as well. Indeed, after shrinking the
chart, the character $\zeta_{b'}$ on the compact set $K'$ and the
section, in the trivialization, do not depend on $b'$; and since
the normalizer of a compact open subgroup of $U$ is open in $M$,
we may also assume that $\gamma(b')^{-1}K'\gamma(b')=\gamma(b)^{-1}K'\gamma(b)$ on
the chart. So one compact open subgroup of $U$ kills the section
over the chart. The projection of the support is compact; cover it
by finitely many such charts. A subgroup $U_n$ which is large
enough then kills the section.

Conversely, a function with compact support on $Z_w$ extends to
the base, by means of a finite partition into open and closed
charts. On each chart choose $K'$ so small that $\zeta_b$ is
trivial on it for all $b$ in the chart, and multiply the extension
by the characteristic function of the image of $K'$ in
$U_w\backslash U$, divided by its volume. The integrals over the
fibres of the section obtained are the given function on $Z_w$.
This proves (1), and identifies the contribution of the double
coset.

\step{3}{the surviving layer}
Under the hypothesis of (2) the map
\[
 f\longmapsto\left[h\longmapsto
       \int_{U_j\backslash U}f(w\gamma_juh)\zeta(u)^{-1}\,du\right]
\]
identifies the contribution of the $j$th orbit with a space of
functions on $B_j\backslash H$. Substituting $u=bu'b^{-1}$ for
$b\in B_j$ gives its transformation law: the factor
$\chi\delta_{P'}^{1/2}$ of the induced representation evaluated at
$w\gamma_jb(w\gamma_j)^{-1}$, times the modulus of the change of variables on
$U_j\backslash U$. This is the compact induction of the statement.
If $B_j$ is a parabolic subgroup of a reductive group $H$, dividing
the character by $\delta_{B_j}^{1/2}$ writes it as a normalized
parabolic induction.
\end{proof}

\section{An Eisenstein residue with a nonzero Fourier coefficient}
\label{fl:sec:common-descent}

Let $\sigma$ be an elliptic symplectic or even orthogonal
parameter whose multiplier $\chi$ has finite order. By
Proposition~\ref{fl:prop:prelim-block} its standard representation
is a sum of distinct blocks $\varrho_i$, each carrying a form of the
same kind with multiplier $\chi$. Since
$(\det\varrho_i)^2=\chi^{\dim\varrho_i}$, the determinants have finite
order, and L.~Lafforgue's theorem gives unitary cuspidal
representations $\Pi_i$ of $\mathrm{GL}_{m_i}(\mathbb A_F)$ with
parameters $\varrho_i$. They satisfy
$\Pi_i^\vee\otimes\omega_\sigma\simeq\Pi_i$, where $\omega_\sigma$
is the character corresponding to $\chi$ by class field theory.

The descent starts from an Eisenstein series on a group
$S=\mathrm{GSpin}_{2m}$ or $\mathrm{GSpin}_{2m+1}$, induced from
$\boxtimes_i\Pi_i$ on a Levi subgroup contained in the Siegel Levi
subgroup. This section proves what is needed about it
(Proposition~\ref{fl:lem:residual-analytic}): its iterated residue is a
nonzero, irreducible, square-integrable automorphic representation,
and a specific Fourier coefficient, denoted $\mathcal{SW}$, does
not vanish on it. This is the function-field form of the first
step of the descent method of Ginzburg, Rallis and Soudry
\cite{GRS1999,GRS2011}.

The proof has the usual shape. The constant terms of the
Eisenstein series are sums over Weyl elements of intertwining
operators, whose unramified parts are ratios of $L$-functions; the
poles of these ratios at the point of interest come from
Lemma~\ref{fl:lem:prelim-pole}. In the constant term along the
Siegel parabolic subgroup exactly one term has a pole of maximal
order, and its Whittaker coefficient along the Levi subgroup is an
explicit nonzero product of $L$-values; this shows that the
leading coefficient is not zero. Separately, every exponent of
every cuspidal constant term of the leading coefficient is
strictly negative; this shows that it is square integrable. At
the ramified places nothing is computed: we exhibit test vectors
for which the local coefficient is $1$.

\subsection{Whittaker functionals on general linear groups}
\label{fl:sec:gl-whittaker}

Let $\psi_d(n)=\psi(\sum_{i<d}n_{i,i+1})$ on the group $U_d$ of
upper triangular unipotent matrices in $\mathrm{GL}_d$, and
$W_f(g)=\int_{[U_d]}f(ng)\psi_d(n)^{-1}\,dn$.

\begin{lemma}[Whittaker functionals on general linear groups]\label{fl:lem:gl-whittaker}
\begin{enumerate}
\item For a cusp form $f$ on $\mathrm{GL}_d(\mathbb A_F)$,
\[
 f(g)=\sum_{\gamma\in U_{d-1}(F)\backslash\mathrm{GL}_{d-1}(F)}
 W_f\!\left(\begin{pmatrix}\gamma&0\\0&1\end{pmatrix}g\right).
\]
In particular $W_f\ne0$ if $f\ne0$.
\item Over a nonarchimedean local field of any characteristic, the
space of Whittaker functionals on an irreducible smooth
representation of $\mathrm{GL}_d$ has dimension at most one.
\item The Whittaker functional $f\mapsto W_f(1)$ on a cuspidal
representation $\otimes'_v\Pi_v$ is a product of local Whittaker
functionals.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Expand $f$ along the last column of $U_d$, a vector group on
which $\mathrm{GL}_{d-1}(F)$ acts. The term of the trivial
character is a constant term along a proper parabolic subgroup and
vanishes. The nontrivial characters form one orbit, and the
stabilizer of a point is the mirabolic subgroup of
$\mathrm{GL}_{d-1}$. Repeating the argument inside the successive
mirabolic subgroups gives the formula; at each stage the term of
the trivial character is a constant term of $f$ integrated over a
unipotent group, and for fixed $g$ all the sums are finite.

(2) By \cite[Theorem~2.5]{BZ77} an irreducible representation
embeds in a representation induced from supercuspidal
representations of a Levi subgroup. The space of Whittaker
functionals of a representation of $\mathrm{GL}_d$ is the dual of
its derivative of order $d$ in the sense of Bernstein and
Zelevinsky, the derivatives are exact functors
\cite[Proposition~1.9(a)]{BZ77}, and the derivative of order $d$ of
such an induced representation is one-dimensional
\cite[Theorem~4.4, Lemma~4.5 and Corollary~4.6]{BZ77}. These
results hold over any nonarchimedean local field.

(3) Choose a pure tensor on which the functional is nonzero. For a
finite set of places, the restriction of the functional to the
tensors that agree with the chosen one outside that set is, by
(2), the product of the local functionals normalized to take the
value $1$ on the chosen components, times the value on the chosen
tensor. These descriptions are compatible when the set grows.
\end{proof}

\begin{lemma}[Whittaker functional of an induced representation]\label{fl:lem:gl-induced-whittaker}
Let $v$ be a place and consider the representation of
$\mathrm{GL}_m(F_v)$ induced from
$\boxtimes_i\Pi_{i,v}|\det|^{s_i}$, with the Whittaker functional
given by the integral over the open cell of the Whittaker
functionals of the $\Pi_{i,v}$.
\begin{enumerate}
\item If all the data are unramified, the value of this functional
on the spherical vector, normalized by the spherical Whittaker
vectors of the $\Pi_{i,v}$, is
\[
 \prod_{i<j}L_v(1+s_i-s_j,\Pi_i\times\Pi_j^\vee)^{-1}.
\]
\item In general there is a section supported in the open cell,
with compact support there, on which the functional is $1$ for
all $(s_i)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The functional is defined on the whole induced representation and
is compatible with induction in stages
\cite[Theorems~1.4 and 1.6, Corollary~1.7]{CS80}. For a principal
series with Satake parameters $z_a$ its value on the spherical
vector is $\prod_{a<b}(1-q_v^{-1}z_az_b^{-1})$
\cite[Theorem~5.4]{CS80}; the normalization is fixed by the case
of rank one, where the integral over $\mathcal O_v$ is $1$, the
next shell contributes $-q_v^{-1}z_1z_2^{-1}$ and the others
contribute zero. Writing each $\Pi_{i,v}$ as a subquotient of a
principal series and dividing by the factors with $a,b$ in the
same block gives (1), first for distinct parameters and then in
general because both sides are rational functions. For (2) take a
section supported on a small compact open subset of the open cell,
with values a vector on which the Whittaker functional of the
inducing representation is nonzero, and with the dependence on the
unipotent variable chosen to cancel the character.
\end{proof}

\subsection{Regularized values of Eisenstein series}

Let $S$ be a split GSpin group and $P_{\mathrm S}$ its Siegel
parabolic subgroup, with Levi subgroup $\mathrm{GL}_m\times\Gm$ and
unipotent radical $U_{P_{\mathrm S}}$. The coefficient
$\mathcal{SW}$ is the Whittaker coefficient, along the maximal
unipotent subgroup $U_{\mathrm{GL},m}$ of $\mathrm{GL}_m$, of the
constant term along $P_{\mathrm S}$:
\[
 \mathcal{SW}(f)(g)=
 \int_{[U_{\mathrm{GL},m}]}\int_{[U_{P_{\mathrm S}}]}
       f(ung)\psi_m(n)^{-1}\,du\,dn.
\]

The Eisenstein series we need has a pole of order equal to the
number of blocks, along several hyperplanes at once. The next
lemma defines its leading term without choosing an order in which
to take residues.

\begin{lemma}[Regularized Eisenstein value]
\label{fl:lem:regularized-eisenstein-family}
Let $E(f,x)$ be a family of Eisenstein series induced from
cuspidal data with unitary central character, depending on a
parameter $x$ near $0$ in a vector space, through unramified twists
which are trivial on the centre of the ambient group; so the centre
acts on all the members of the family through one unitary
character. Suppose that every
cuspidal constant term of $E(f,x)$ is a sum of terms of the form
$u(x)/\prod_{j\in J}L_j(x)$, with $u$ holomorphic and
$J\subset\{1,\ldots,N\}$, where $L_1,\ldots,L_N$ are distinct
linear forms. Put $\delta=\prod_{j=1}^NL_j$.
\begin{enumerate}
\item $\delta(x)E(f,x)$ is holomorphic at $x=0$.
\item Its value $\mathcal R(f)$ at $0$ depends only on the value of
the section $f$ at $x=0$, and $\mathcal R$ is equivariant.
\item A term of a constant term contributes to the constant term
of $\mathcal R(f)$ only if $J=\{1,\ldots,N\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
At a fixed level the Eisenstein series is meromorphic in $x$, and
its values at all $g$ have a common denominator locally
\cite[\S9.5]{G2BernsteinLapid24}; for a holomorphic family of
sections, take the product of the denominators for a basis of the
inducing space of the given level, in its compact realization.
Suppose that $\delta E$ has a pole. Choose a smooth point of an
irreducible component of its polar divisor which lies on no other
component, and at which the leading coefficient of some value of
$\delta E$ is not zero. In a coordinate transverse to the divisor,
this leading coefficient, as a function of $g$,
is an automorphic function all of whose cuspidal constant terms
vanish, by the hypothesis on the denominators. The centre acts on
it through the same unitary character, and it is orthogonal to the
cusp forms on which the centre acts through that character: in the
region of convergence, the
pairing of an Eisenstein series with a cusp form unfolds to an
integral of a constant term of the cusp form, which is zero, and
this persists by analytic continuation. An automorphic function
with these two properties is zero
\cite[\S9.1, equation (9.2), and \S9.5]{G2BernsteinLapid24}. This
proves (1). Two sections with the same value at $0$ differ by a
sum $\sum_ix_if_i(x)$, on which the regularized value vanishes;
and the equivariance of $E$ is an identity of meromorphic
functions.
This is (2). In (3), a term with $J\ne\{1,\ldots,N\}$ becomes,
after multiplication by $\delta$, divisible by a linear form and
vanishes at $0$.
\end{proof}

\begin{lemma}[Square integrability of the regularized value]\label{fl:lem:residual-image-square-integrable}
In the situation of Lemma~\ref{fl:lem:regularized-eisenstein-family},
where the centre acts through a unitary character, suppose that the exponents of all the terms contributing to the
constant terms of $\mathcal R(f)$ are strictly negative on the
relevant cones of reduction theory. Then the image of $\mathcal R$
consists of functions that are square integrable modulo the
centre. If in addition the coefficient $\mathcal{SW}$ of $E(f,x)$
is $u(x)/\delta(x)$ with $u$ holomorphic and $u(0)\ne0$ for some
$f$, then $\mathcal R\ne0$, and $\mathcal{SW}(\mathcal R(f))=u(0)$.
\end{lemma}
\begin{proof}
The first statement is the criterion for square integrability in
terms of constant terms. A function of finite level agrees with
its constant terms far in the cusps
\cite[Chapter~I, \S5.9]{Morris1982}, so a strictly negative
exponent bounds the square norm on a Siegel set by a sum
$C\sum_{d\in\mathbb Z_{\ge0}^r}(1+\|d\|)^aq^{-\epsilon\|d\|}$ with
$\epsilon>0$. The coefficient $\mathcal{SW}$ is an integral over a
compact set, so it commutes with multiplication by $\delta$ and
evaluation at $0$.
\end{proof}

\begin{corollary}[Irreducibility]\label{fl:cor:residual-image-irreducible}
Suppose moreover that at every place the local induced
representation at $x=0$ has an irreducible cosocle $J_v$, that is,
a unique maximal proper subrepresentation with quotient $J_v$, and
that at almost all places the spherical vector has nonzero
image in it. Then the image of $\mathcal R$ is the irreducible
representation $\bigotimes'_vJ_v$.
\end{corollary}
\begin{proof}
The image is a nonzero quotient of the restricted tensor product
of the local induced representations, and it is unitary, being
square integrable. Apply
Proposition~\xref{I}{fl:prop:restricted-tensor-unitary-image}.
\end{proof}

\subsection{The residue attached to self-dual blocks}

\begin{proposition}[The residual representation]\label{fl:lem:residual-analytic}
Let $m=\sum_im_i$, and let $\Pi_i$ be the distinct cuspidal
representations described at the beginning of the section. Let
$S=\mathrm{GSpin}_{2m}$ if the blocks are alternating and
$S=\mathrm{GSpin}_{2m+1}$ if they are symmetric, and consider the
Eisenstein series $E(f_t,t)$ on $S$ induced from
$\boxtimes_i\Pi_i|\det|^{t/2}\boxtimes\omega_\sigma$ on the
parabolic subgroup contained in $P_{\mathrm S}$ with Levi subgroup
$\prod_i\mathrm{GL}_{m_i}\times\Gm$. Let $N$ be the number of
blocks.
\begin{enumerate}
\item The limit $\mathcal R(f)=\lim_{t\to1}(t-1)^NE(f_t,t)$ exists,
and $\mathcal R$ is a nonzero equivariant map to functions that are
square integrable modulo the centre.
\item The image of $\mathcal R$ is irreducible, and the connected
centre acts on it through $\omega_\sigma$.
\item The coefficient $\mathcal{SW}$ is not identically zero on the
image of $\mathcal R$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $S_{\rm ram}$ be a finite set of places containing those where
some $\Pi_i$ or $\psi$ is ramified, and put
\[
 L_i(z)=L^{S_{\rm ram}}(z,\Pi_i,r\otimes\omega_\sigma^{-1}),\qquad
 L_{ij}(z)=L^{S_{\rm ram}}(z,\Pi_i\times\Pi_j\otimes\omega_\sigma^{-1}),
\]
where $r=\Lambda^2$ in the alternating case and
$r=\operatorname{Sym}^2$ in the symmetric case. These are the
$L$-functions of the representations of the dual Levi subgroup on
the Lie algebra of the dual Siegel radical, whose weights are
$z_az_b/c$ with $a<b$, respectively $a\le b$.

The twists $|\det|^{s_i}$ which occur below are trivial on the
centre of $S$, as Lemma~\ref{fl:lem:regularized-eisenstein-family}
requires. Write an element of the maximal torus of the Levi
subgroup $\mathrm{GL}_m\times\Gm$ as $(t_1,\ldots,t_m;t_0)$. In
type $B_m$ the roots $e_i$ vanish on the centre, which forces
$t_i=1$. In type $D_m$ the roots $e_i\pm e_j$ force
$t_1=\cdots=t_m=\varepsilon$ with $\varepsilon^2=1$. In both cases
$|\det|$ is one on the centre of each block, and the centre of $S$
acts through the character $t\mapsto\omega_\sigma(t_0)
\prod_i\omega_{\Pi_i}(\varepsilon)$, where $\omega_{\Pi_i}$ is the
central character of $\Pi_i$ and $\varepsilon=1$ in type $B$. It
does not depend on the twists, and it is unitary, because
$\omega_\sigma$ has finite order and $\varepsilon^2=1$.

\step{1}{the poles} We first let the exponents vary independently,
inducing from $\boxtimes_i\Pi_i|\det|^{s_i}$. The constant terms
are sums of intertwining operators, products of operators of rank
one. The unramified parts of the latter are
\[
 \frac{L_{ij}(s_i+s_j)}{L_{ij}(1+s_i+s_j)},\qquad
 \frac{L_i(2s_i)}{L_i(1+2s_i)},
\]
and similar ratios in the differences $s_i-s_j$. By
Lemma~\ref{fl:lem:prelim-pole} and the remark following it,
\[
 a_i=\operatorname*{Res}_{z=1}L_i(z)\ne0,
 \qquad L_i(2)L_{ij}(1)L_{ij}(2)\ne0\quad(i\ne j).
\]
We need the operators of rank one only near the real point at
which all the $s_i$ are equal to $1/2$; there the differences are
$0$ and the sums are $1$. An operator in a difference is
evaluated at the real point of the unitary axis, where the
operators of rank one are holomorphic
\cite[Chapter~III, Theorem~5.2(i)]{Morris1982}. Consider an
operator in a sum $s_i+s_j$ with $i\ne j$, as a function of
$z=s_i+s_j$. Its unramified part $L_{ij}(z)/L_{ij}(1+z)$ is
holomorphic at $z=1$, by Lemma~\ref{fl:lem:prelim-pole} and the
remark which follows it; this is where
$\Pi_j^\vee\otimes\omega_\sigma\simeq\Pi_j\not\simeq\Pi_i$ is used.
At the places of $S_{\rm ram}$ the local operators are given by
integrals which converge for $\Re z>0$, because the
representations $\Pi_{i,v}$ are tempered
(Input~\ref{rw:in:llafforgue}(3))
\cite[Proposition~IV.2.1]{Waldspurger2003}. So this operator is
holomorphic at $z=1$. The remaining operators, in $2s_i$, have at
most simple poles
\cite[Chapter~III, Theorem~5.2(i)--(ii)]{Morris1982}. So the
hypothesis of Lemma~\ref{fl:lem:regularized-eisenstein-family}
holds with the $N$ linear forms $2s_i-1$, and restricting to
$s_i=t/2$ gives the existence of
$\mathcal R(f)=\lim_{t\to1}(t-1)^NE(f_t,t)$.

\step{2}{the exponents} We verify the hypothesis of
Lemma~\ref{fl:lem:residual-image-square-integrable}. As explained
at the end of this step, it suffices to consider the cuspidal
components of the constant terms along the standard parabolic
subgroups $P'=M'U'$. Let $M$ be the inducing Levi subgroup. Since
the inducing datum is cuspidal, the cuspidal component of the
constant term along $P'$ is a sum over the Weyl elements $w$ with
$wMw^{-1}=M'$ \cite[(6.17) and (6.18)]{G2BernsteinLapid24}; the
terms induced from smaller Levi subgroups of $M'$ are orthogonal to
cusp forms of $M'$. By
Lemma~\ref{fl:lem:regularized-eisenstein-family}(3) a Weyl element
$w$ contributes to a remaining constant term only if it produces
all $N$ poles. Factor the intertwining operator of $w$ along a
reduced sequence of reflections in relative roots. The factors
attached to two different blocks are holomorphic at the point, and
the factor attached to the relative root $\beta_i$ of the $i$th
block which is fixed by the inducing datum has at most a simple
pole; so $w$ must make every $\beta_i$ negative. The coroots which
restrict to $\beta_i$ on the centre of the inducing Levi subgroup
are the $e_a+e_b$ with $a,b$ in the block $i$, including $a=b$ when
the block is of symmetric-square type. For such a coroot
$\alpha^\vee$, the restriction of $w\alpha^\vee$ to the centre of
$M'=wMw^{-1}$ is the relative root $w\beta_i$, which is negative.
The coroots outside $M'$ which are positive are those of the
unipotent radical of $P'$, and their restrictions to the centre of
$M'$ are positive relative roots; so $w\alpha^\vee$ is negative. Thus $w$ makes negative all the coroots
$e_a+e_b$ with $a,b$ in the same block. Let
\[
 \gamma_i=\frac{2}{m_i}\sum_{a\text{ in block }i}e_a,
 \qquad \lambda=\frac12\sum_{a=1}^me_a
              =\sum_i\frac{m_i}{4}\gamma_i ,
\]
so that $\lambda$ is the exponent at $t=1$ and the $\gamma_i$ span
the space of exponents fixed by the Weyl group of the inducing Levi
subgroup, modulo the central direction of the ambient group. Each
$\gamma_i$ is a positive combination of these coroots:
\[
 \gamma_i=\frac{2}{m_i(m_i-1)}\sum_{a<b}(e_a+e_b)
 \qquad\text{or}\qquad
 \gamma_i=\frac{2}{m_i(m_i+1)}\sum_{a\le b}(e_a+e_b),
\]
with $a,b$ in the block $i$, according to whether the block is of
alternating-square type, where $m_i\ge2$, or of symmetric-square
type; each coordinate occurs $m_i-1$ times in the first sum and
$m_i+1$ times in the second. For a contributing $w$, each
$w\gamma_i$ is therefore a positive combination of negative
coroots, hence a combination with coefficients $\le0$ of the simple
coroots. Consider a simple root that does not belong to the Levi
subgroup of the constant term. The coefficient of its coroot in
$w\lambda$ is a sum of nonpositive numbers, and it is not zero:
otherwise the coefficient would vanish in every $w\gamma_i$,
whereas the $w\gamma_i$ span the space of exponents fixed by the
Weyl group of $M'$, modulo the central direction of the ambient
group. For an inner product on the real space of coroots which is
invariant under the Weyl group, this space is the orthogonal
complement of the span of the coroots of $M'$, and it maps
isomorphically onto the quotient by that span. So the coefficient
of a simple coroot outside $M'$ does not vanish on the whole
space.
Hence $\langle w\lambda,d\rangle<0$ for all $d\ne0$ in the positive
cone, which is the negativity to be proved; the half-sum of roots
in the normalized induction
cancels the modulus character in the integral of the square. It
suffices to consider cuspidal constant terms: an exponent of an
arbitrary constant term is the restriction of an exponent of a
cuspidal constant term along a smaller parabolic subgroup, by the
transitivity of constant terms, and the positive cone of the
larger parabolic subgroup lies in the closed positive cone of the
smaller. The regularized value is a Laurent coefficient, so its
constant terms can contain polynomials in the degree multiplied by
the same exponentials; a polynomial does not affect the
convergence of the sum in the proof of
Lemma~\ref{fl:lem:residual-image-square-integrable}, in which the
factor $(1+\|d\|)^a$ already appears.

\step{3}{the coefficient $\mathcal{SW}$} This is the main point. In
the constant term along $P_{\mathrm S}$, only the terms with
$wMw^{-1}$ contained in the Siegel Levi subgroup remain, because
the inducing datum is cuspidal. For such a term the roots which
are differences of two indices of one block force all the indices
of the block to have the same sign. If the sign of a block is
positive, the roots which are sums of two of its indices remain
positive, and the block contributes no pole. So a term which
produces all the poles changes the sign of every block. Modulo
the Weyl group of the Siegel Levi subgroup there is one such
term, the one making the whole Siegel
radical negative. Its term is a function on $\mathrm{GL}_m$,
induced from $\boxtimes_i\Pi_i$ with shifted exponents, and its
Whittaker coefficient is computed on the Bruhat cells of
$\mathrm{GL}_m$: on a cell other than the open one the character
$\psi_m$ is nontrivial on a simple root subgroup contained in the
stabilizer, so that cell contributes zero. On the open cell, at
the places outside $S_{\rm ram}$ and for spherical data, the
intertwining operator and
Lemma~\ref{fl:lem:gl-induced-whittaker}(1) give the factor
\[
 \prod_i\frac{L_i(t)}{L_i(t+1)}
 \prod_{i<j}\frac{L_{ij}(t)}{L_{ij}(t+1)L_{ij}(1)},
\]
and $(t-1)^N$ times this tends to
$\prod_ia_iL_i(2)^{-1}\prod_{i<j}L_{ij}(2)^{-1}\ne0$.

At a place of $S_{\rm ram}$ we choose the section so that the
local factor is $1$ for all values of the parameter. The cell in
question is the product of the opposite Siegel radical, with
coordinate $z_P$, and of the open cell of the Whittaker
functional in $\mathrm{GL}_m$, with coordinate $z_A$. The
corresponding Weyl elements, whose inverses are the representatives
which occur in the integral, satisfy
\[
 w_P=w_{0,S}w_{0,L_{\mathrm S}},\qquad
 w_A=w_{0,M}w_{0,L_{\mathrm S}},\qquad w_Aw_P=-w_{0,M},
\]
with additive lengths, where $M$ is the inducing Levi subgroup and
$w_{0,S}=-1$; in the even orthogonal case this holds because $m$
is even. In the two successive integrations the product of the
representatives is
$w_P^{-1}u_Pw_A^{-1}u_A=(w_Aw_P)^{-1}(w_Au_Pw_A^{-1})u_A$. The
root coordinates of the two unipotent factors are disjoint, and
together they parametrize the open cell for the inducing parabolic
subgroup and the Borel subgroup of the ambient group. Choose a
small compact open neighbourhood $\Omega_v$
of the identity in these coordinates and a vector in the inducing
representation whose Whittaker function is $1$ at the identity,
and let the section be
$\operatorname{vol}(\Omega_v)^{-1}\psi_A(z_A)$ times this vector
on $\Omega_v$, extended by zero. On $\Omega_v$ the Levi components
in the Iwasawa decomposition are units, so the exponents do not
enter, and the local integral is $1$.

Thus for suitable $f$ the coefficient $\mathcal{SW}(E(f_t,t))$ is
$u(t)/(t-1)^N$ with $u(1)\ne0$, and
Lemma~\ref{fl:lem:residual-image-square-integrable} gives (1) and
(3).

\step{4}{irreducibility} Each $\Pi_{i,v}$ is tempered
\cite[Theorem~VI.10(i)]{LLa02}. The representation of
$\mathrm{GL}_m(F_v)$ induced from $\boxtimes_i\Pi_{i,v}$ is
irreducible and tempered: in terms of segments, those attached to
tempered representations are centred on the unitary axis, and two
such segments on the same cuspidal line are nested, hence not
linked \cite[Theorem~9.7(a)]{Zel80}. By induction in stages the
local induced representation at $t=1$ is induced from the Siegel
parabolic subgroup, from this tempered representation twisted by
a positive exponent. By the Langlands classification it is a
standard module, and a standard module has an irreducible cosocle
\cite[Theorem~A and \S2]{SolleveldStandard2025}; at an
unramified place the image of the spherical vector in it is
nonzero. Corollary~\ref{fl:cor:residual-image-irreducible} gives
(2); the central character is that of the inducing data.
\end{proof}

\begin{remark}
Purity of the blocks enters through the poles in step~1. Square
integrability comes from the signs of the exponents in step~2. The
test vectors at the ramified places in step~3 are needed because
the Euler product over the unramified places says nothing about
the remaining local factors of the coefficient.
\end{remark}

\section{Orthogonal descent and its local parameter}
\label{fl:sec:orthogonal-descent}

The residual representation of Proposition~\ref{fl:lem:residual-analytic}
lives on a special orthogonal group, or on the corresponding general
spin group $\operatorname{GSpin}$ (an extension of the special
orthogonal group by $\mathbb G_m$), about twice as large as the
group we want. The descent is a Fourier coefficient of it along a
unipotent subgroup $U_{\rm desc}$, for a character
$\psi_{\rm desc}$ whose stabilizer $H$ in the Levi subgroup is the
target group. This section does three things. It computes the
twisted Jacquet module of the local components for
$(U_{\rm desc},\psi_{\rm desc})$
(Proposition~\ref{fl:prop:uniform-b-jacquet}), which gives the
Hecke eigenvalues of the descent if it is nonzero. It proves two
lemmas on rearranging Fourier coefficients
(Lemmas~\ref{fl:lem:uniform-row-separation}
and~\ref{fl:lem:uniform-interleave}). And it proves that the
descent to an odd orthogonal group is nonzero, with a nonzero
Whittaker coefficient, in every characteristic
(Proposition~\ref{fl:prop:uniform-b-nonzero}). The descent to an
even orthogonal group is treated in
Sections~\ref{fl:sec:odd-symplectic} and~\ref{fl:sec:char2-d}.

Two features of the local computation are used later. In the even
orthogonal case the Jacquet module has two summands, exchanged by
the outer automorphism. And it vanishes when the stabilizer is not
split, so that the stabilizer of a nonzero global descent is split
at every unramified place.

\subsection{The descent datum}

Write a split even quadratic space as
\[
 V=\bigoplus_{i=1}^m(Fe_i\oplus Ff_i),\qquad
 Q\Bigl(\sum x_ie_i+y_if_i\Bigr)=\sum x_iy_i,
\]
with root vectors
\[
 E_{e_i-e_j}=E_{ij}-E_{f_jf_i},\qquad
 E_{e_i+e_j}=E_{if_j}-E_{jf_i},\qquad F_\alpha=E_\alpha^t.
\]
In odd dimension there is an additional basis vector $u$,
orthogonal to the others; its norm is $1$ in characteristic two,
and a convenient nonzero constant otherwise. Orthogonal groups are
the smooth special orthogonal groups. In even dimension this is the
kernel of the Dickson invariant on the orthogonal group of the
quadratic form; outside characteristic two it is the kernel of the
determinant. In odd dimension it is the kernel of the determinant
$\mathrm O(Q)\to\mu_2$ in every characteristic; in characteristic
two the bilinear form of an odd-dimensional space has the line of
$u$ as radical, and the quadratic form is not zero on it. The
rank of $g-1$ modulo two, which is the Dickson invariant in even
dimension, cannot be used in odd dimension: in characteristic two
a short root element of the odd orthogonal group differs from the
identity by a matrix of rank one. All unipotent
groups below are the same for the orthogonal group and for
$\operatorname{GSpin}$.

In both configurations $r\ge1$, and $U_{\rm desc}$ is the unipotent
radical of the parabolic subgroup fixing the flag
$\langle e_1\rangle\subset\cdots\subset\langle e_1,\ldots,e_r\rangle$,
whose Levi subgroup is the product of a torus of rank $r$ and the
orthogonal group of the space spanned by the remaining basis
vectors. The character $\psi_{\rm desc}$ is $\psi$ of the sum of
the coordinates on the simple roots $e_i-e_{i+1}$, $i<r$, plus a
linear form $\lambda$ of the last row, that is, of the component
of $U_{\rm desc}$ in the root subgroups from $e_r$ into the
remaining space.

\emph{First configuration.} Here $m=2r+2$ and the ambient group
has type $D_m$. The form $\lambda$ has coefficients $(-1,1)$ on
$(e_r-e_m,e_r+e_m)$ and zero elsewhere; it is the pairing with
$v=e_m-f_m$. Let $H$ be the subgroup of the Levi subgroup whose
torus component is trivial and whose orthogonal component fixes
$v$. It stabilizes $\psi_{\rm desc}$, and it is the special
orthogonal group of the orthogonal complement of $v$ in the
remaining space, a split group of type $B_{r+1}$; in characteristic
two this identification is explained below. The full stabilizer of
$\psi_{\rm desc}$ in the Levi subgroup is slightly larger: the
simple root coordinates force the $r$ torus coordinates to have a
common value $a$, the last row gives $gv=av$, and then $a^2=1$
because $Q(v)\ne0$; so the stabilizer is $\mu_2\times H$. Outside
characteristic two $H$ is its identity component. In characteristic
two $\mu_2$ is connected and not reduced, and $H$ is the reduced
identity component of the stabilizer.

\emph{Second configuration.} Here $m=2r$ and the ambient group has
type $B_m$. We assume
\[
 \lambda=B(v,\cdot)\text{ with }Q(v)\ne0\quad(p\ne2),
 \qquad \lambda(u)=1\quad(p=2).
\]
Then $V_\lambda=\ker\lambda$ is a nondegenerate even-dimensional
quadratic space and $H=\operatorname{SO}(V_\lambda)$ has type
$D_r$. It need not be split.

When the ambient group is $\operatorname{GSpin}$, we write $H$
also for the inverse image of this group.

In characteristic two the description of $H$ in the first
configuration requires an argument, because $v$ lies in its own
orthogonal complement. Put $v=e_m+f_m$ and $u_0=f_m$, and write the
remaining space as $Fv\oplus V_{\rm mid}\oplus Fu_0$, so that
\[
 Q(xv+w+yu_0)=x^2+xy+Q_{\rm mid}(w).
\]
An isometry of $v^\perp=Fv\oplus V_{\rm mid}$ fixing $v$ has the
form $w+xv\mapsto kw+(x+c(w))v$, with $k$ symplectic for the
bilinear form of $V_{\rm mid}$ and
$c(w)^2=Q_{\rm mid}(kw)+Q_{\rm mid}(w)$. Its extensions to the
whole space send
\[
 u_0\longmapsto u_0+b+Av,\qquad
 B(kw,b)=c(w),\qquad A^2+A=Q_{\rm mid}(b),
\]
over every base ring $R$. The equation for $A$ need not have a
solution in $R$; it has one in the $R$-algebra
$R'=R[A]/(A^2+A-Q_{\rm mid}(b))$, which is finite \'etale and
faithfully flat. Over $R'$ we thus have an extension. The
reflection $x\mapsto x+B(x,v)v$ changes $A$ into $A+1$ and has
Dickson invariant one; composing with it on the open and closed
part of $\operatorname{Spec}R'$ where the Dickson invariant of
the extension is one, we get an extension of Dickson invariant
zero. It is unique: the difference $T$ of two values of $A$
satisfies $T^2+T=0$, so it is an idempotent, and the two
extensions differ by the reflection on the part where $T=1$. By
uniqueness the two pullbacks of this extension to
$R'\otimes_RR'$ coincide, and it descends to $R$. Thus
restriction to $v^\perp$ identifies $H$ with the special orthogonal
group of the nondegenerate odd-dimensional quadratic space
$v^\perp$, the split group $\operatorname{SO}_{2r+3}$, as group
schemes. On a remaining
hyperbolic pair its short root subgroup is
\[
 h_j(s)=x_{e_j-e_m}(s)x_{e_j+e_m}(s),\qquad
 h_j(s)f_j=f_j+sv+s^2e_j,
\]
on which the torus acts through $z_j$.

\subsection{The local Jacquet module}

Let $P'$ be the parabolic subgroup of the ambient group whose Levi
subgroup consists of blocks $\operatorname{GL}_2$ on consecutive
pairs of basis vectors, $n$ in number, where $n=r+1$ in the first
configuration and $n=r$ in the second. In the first configuration
there are two such parabolic subgroups $P'_+$ and $P'_-$,
corresponding to the two families of maximal isotropic subspaces.
For characters $\mu_1,\ldots,\mu_n$ and $\omega_\sigma$ of the
multiplicative group of the local field put
\[
 I_{P'}(\boldsymbol\mu;\omega_\sigma)
 =i_{P'}^G\left(\mathop{\boxtimes}_j\mu_j\circ\det
                          \boxtimes\omega_\sigma\right),
\]
where the last factor is a character of the central $\mathbb G_m$
of $\operatorname{GSpin}$, which is a factor of the Levi subgroup,
and is omitted for orthogonal groups. Let
$z_1,\ldots,z_n$ be the coordinates of the maximal torus of $H$
and $z_0$ the coordinate of the central $\mathbb G_m$ of
$\operatorname{GSpin}$, that is, of the cocharacter $e_0^*$. In the
dual coordinates the similitude character of $\operatorname{GSpin}$
is $2e_0+\sum_ie_i$; the multiplier of the dual group
$\operatorname{GSp}$ or $\operatorname{GSO}$ is the character
$e_0^*$ of the dual torus.
Define characters of that torus by
\[
 \xi_\mu(z)=\omega_\sigma(z_0)\prod_{j=1}^n\mu_j(z_j),\qquad
 \xi_\mu^\iota(z)=\omega_\sigma(z_0)\prod_{j<n}\mu_j(z_j)
                              (\omega_\sigma\mu_n^{-1})(z_n).
\]

\begin{proposition}[Orthogonal Jacquet module]
\label{fl:prop:uniform-b-jacquet}
Over any nonarchimedean local field and for arbitrary smooth
characters $\mu_j$ and $\omega_\sigma$,
\[
 J_{U_{\rm desc},\psi_{\rm desc}}I_{P'}(\boldsymbol\mu;\omega_\sigma)
 \simeq\begin{cases}
 i_{B_H}^H\xi_\mu,&\text{ambient type }D_{2r+2},\\
 i_{B_H}^H\xi_\mu\oplus i_{B_H}^H\xi_\mu^\iota,
                     &\text{ambient type }B_{2r},\ V_\lambda\text{ split},\\
 0,&\text{ambient type }B_{2r},\ V_\lambda\text{ nonsplit}.
 \end{cases}
\]
In the first case the result is the same for $P'_+$ and for $P'_-$.
\end{proposition}
The proof occupies the rest of this subsection. It applies
Lemma~\ref{fl:lem:odd-averaging} with $P=MU_{\rm desc}$, the
parabolic subgroup of which $U_{\rm desc}$ is the radical, and it
has four parts. Only one double coset can contribute
(Lemma~\ref{rw:lem:jacquet-double-coset}). In this double coset
the intersection of $U_{\rm desc}$ with the conjugate of $P'$ is a
product of root subgroups, which we list
(Lemma~\ref{rw:lem:jacquet-intersection}). The locus on which the
character is trivial on this intersection is a flag variety of $H$
(Lemma~\ref{rw:lem:jacquet-locus}); this is the main point. The
characters given by Lemma~\ref{fl:lem:odd-averaging} are $\xi_\mu$
and $\xi_\mu^\iota$ (Lemma~\ref{rw:lem:jacquet-characters}). In the
first configuration we take $P'=P'_+$ in these four lemmas, and
compare with $P'_-$ afterwards
(Lemma~\ref{rw:lem:jacquet-two-parabolics}).

\medskip\noindent\emph{The character at a point of the Levi
subgroup.}\ The roots of $U_{\rm desc}$ are
\begin{equation}\label{rw:eq:descent-roots}
 e_i-e_j,\quad e_i+e_j\quad(1\le i\le r,\ i<j\le m),
 \qquad e_i\quad(1\le i\le r,\text{ ambient type }B).
\end{equation}
Let $W$ be the remaining space, spanned by the $e_h$, $f_h$ with
$h>r$ and by $u$ in odd dimension, so that
$M=\mathbb G_m^r\times G_W$ with $G_W$ the special orthogonal group
of $W$, or its inverse image in $\operatorname{GSpin}$. The elements
of the last row are the $n(y)$, $y\in W$, with
$n(y)f_r\equiv f_r+y$ modulo $e_r$; on them
$\psi_{\rm desc}(n(y))=\psi(\lambda(y))$, and the root subgroups are
\[
 x_{e_r-e_h}(t)=n(-tf_h),\qquad x_{e_r+e_h}(t)=n(-te_h),
\]
and in odd dimension the short root subgroup $U_{e_r}$ consists of
the $n(tu)$. Let $\gamma$ be an element of $M$, with components
$(a_1,\ldots,a_r)$ and $g\in G_W$. Put
$\psi^\gamma(n)=\psi_{\rm desc}(\gamma^{-1}n\gamma)$. Since
$\gamma^{-1}n(y)\gamma=n(a_r^{-1}g^{-1}y)$, this is the character of
$U_{\rm desc}$ of the same kind as $\psi_{\rm desc}$ in which the
coefficients on the simple roots $e_i-e_{i+1}$, $i<r$, are
multiplied by nonzero scalars and $\lambda$ is replaced by
$\lambda'=a_r^{-1}\lambda\circ g^{-1}$. It is trivial on every other
root subgroup of \eqref{rw:eq:descent-roots}. We shall use two
properties of $\lambda'$, valid for every $\gamma$.
\begin{enumerate}
\item[(a)] If $\lambda=B(v,\cdot)$, then $\lambda'=B(v',\cdot)$ with
$v'=a_r^{-1}gv$, and $Q(v')=a_r^{-2}Q(v)\ne0$. Writing
$v'=\sum_{h>r}(x_he_h+y_hf_h)+zu$, the coefficients of $\psi^\gamma$ on
$U_{e_r-e_h}$ and $U_{e_r+e_h}$ are $-x_h$ and $-y_h$, and
$Q(v')=\sum_hx_hy_h+Q(u)z^2$.
\item[(b)] In the second configuration in characteristic two,
$\lambda'(u)\ne0$: the line of $u$ is the radical of the bilinear
form of $W$ and $Q(u)\ne0$, so $g$ fixes $u$, and
$\lambda'(u)=a_r^{-1}\lambda(u)$.
\end{enumerate}
The condition of Lemma~\ref{fl:lem:odd-averaging} at the point $\gamma$
of the double coset of $w$ is that $\psi^\gamma$ be trivial on
$U_w=U_{\rm desc}\cap w^{-1}P'w$. This group is the product of the
root subgroups $U_\alpha$, $\alpha$ in \eqref{rw:eq:descent-roots},
for which $w\alpha$ is a root of $P'$, that is, a positive root or
a root $\pm(e_{2c-1}-e_{2c})$ of a block. So the condition is:
\begin{equation}\label{rw:eq:jacquet-criterion}
 \text{if }w\alpha\text{ is a root of }P',\text{ the coefficient of }
 \psi^\gamma\text{ on }U_\alpha\text{ is zero.}
\end{equation}
This is a condition on root subgroups and on the values of $\psi$
at their points, and the arguments below are the same in every
characteristic. The inducing character is trivial on all unipotent
elements of $P'$, including those of the blocks, so the $\mu_j$ do
not enter the condition.

\begin{lemma}[The contributing double coset]
\label{rw:lem:jacquet-double-coset}
Let $w$ be a signed permutation, and suppose that
\eqref{rw:eq:jacquet-criterion} holds at some point $\gamma$ of
$M$. Then $w$ lies in the double coset of the element $w_0$ with
\[
 w_0(e_i)=f_{2i-1},\qquad w_0(e_{r+k})=e_{2k}\quad(1\le i,k\le r),
\]
extended to the $f_i$ by duality. In the first configuration $w_0$
fixes $e_{m-1}$, and it exchanges $e_m$ and $f_m$ exactly when $r$
is odd; in the second configuration $w_0(u)=(-1)^ru$.
\end{lemma}
\begin{proof}
For $i\le r$ write
\[
 w(e_i)=e_{j_i}\ (\text{sign }+)\quad\text{or}\quad
 w(e_i)=f_{j_i}\ (\text{sign }-),\qquad A_i=\lceil j_i/2\rceil,
\]
so that $A_i$ is the block of $P'$ containing the image.

\step{1}{the sign of $e_r$ is negative} Suppose $w(e_r)=e_j$. Let
$h>r$. If $w(e_h)=e_l$, then $w(e_r+e_h)=e_j+e_l$ is a positive
root, so $y_h=0$. If $w(e_h)=f_l$, then $w(e_r-e_h)=e_j+e_l$, so
$x_h=0$. Hence $x_hy_h=0$ for all $h$. In even dimension this gives
$Q(v')=0$, which contradicts (a). In odd dimension $w(e_r)=e_j$ is
a positive short root, so $\lambda'(u)=0$. In odd characteristic
$\lambda'(u)=2Q(u)z$, hence $z=0$ and again $Q(v')=0$. In
characteristic two $\lambda'(u)\ne0$ by (b), a contradiction.

\step{2}{all signs are negative} If the signs of $e_i$ and
$e_{i+1}$ are $(+,-)$, then $w(e_i-e_{i+1})=e_{j_i}+e_{j_{i+1}}$ is
a positive root, while the coefficient of $\psi^\gamma$ on the
simple root $e_i-e_{i+1}$ is not zero. So a positive sign cannot be
followed by a negative one; since the last sign is negative, all
are.

\step{3}{the blocks} For $i<r$ we now have
$w(e_i-e_{i+1})=e_{j_{i+1}}-e_{j_i}$. If $A_{i+1}<A_i$, this is a
positive root; if $A_{i+1}=A_i$, it is a root of a block. Both are
excluded by \eqref{rw:eq:jacquet-criterion}, the coefficient on a
simple root being nonzero. Hence
\begin{equation}\label{rw:eq:blocks-increase}
 A_1<A_2<\cdots<A_r.
\end{equation}
In the
second configuration there are $r$ blocks, so $A_i=i$. In the first
there are $r+1$, and \eqref{rw:eq:blocks-increase} leaves the
possibility $A_r=r+1$. Suppose this is the case, and let $h>r$,
$w(e_h)=e_l$ or $f_l$. Then $l\ne j_r$ and $\lceil l/2\rceil\le
r+1=A_r$, so $e_l-e_{j_r}$ is a root of $P'$: a positive root if
$l$ lies in an earlier block than $j_r$, a root of the last block
otherwise. It is the image of $e_r+e_h$ if $w(e_h)=e_l$ and of
$e_r-e_h$ if $w(e_h)=f_l$. So again $x_hy_h=0$ for every $h$ and
$Q(v')=0$, a contradiction. Therefore $A_i=i$ for all $i$ in both
configurations.

\step{4}{the representative} Multiplying $w$ on
the left by the Weyl group of the Levi subgroup of $P'$, which
exchanges the two indices of a block, we may assume
$j_i=2i-1$. The images of the $e_h$, $h>r$, are then, up to signs,
the $e_{2k}$ with $k\le r$ and, in the first configuration,
$e_{m-1}$ and $e_m$. Multiplying on the right by the Weyl group of
$G_W$, which consists of the signed permutations of the indices
$h>r$, with an even number of sign changes when $W$ has even
dimension, we arrive at $w(e_i)=f_{2i-1}$ and $w(e_{r+k})=e_{2k}$
for $1\le i,k\le r$. In the first configuration we arrive in
addition at $w(e_{m-1})=e_{m-1}$, and then $w$ exchanges $e_m$ and
$f_m$ exactly when $r$ is odd, since the number of sign changes of
an element of the Weyl group of type $D_m$ is even. In the second
configuration $w(u)=(-1)^ru$, the determinant being one. This is
$w_0$.
\end{proof}

\begin{lemma}[The intersection]
\label{rw:lem:jacquet-intersection}
For $w=w_0$ the group $U_w=U_{\rm desc}\cap w^{-1}P'w$ is
\[
 U_{\rm int}=\prod_{1\le k\le i\le r}U_{e_i+e_{r+k}} ,
\]
a product of commuting root subgroups.
\end{lemma}
\begin{proof}
We apply $w_0$ to the list \eqref{rw:eq:descent-roots}. In the
following table $1\le i\le r$, $i<j\le r$ and $1\le k\le r$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
root $\alpha$ of $U_{\rm desc}$ & $w_0\alpha$ & root of $P'$\\
\midrule
$e_i-e_j$ & $e_{2j-1}-e_{2i-1}$ & no\\
$e_i+e_j$ & $-e_{2i-1}-e_{2j-1}$ & no\\
$e_i-e_{r+k}$ & $-e_{2i-1}-e_{2k}$ & no\\
$e_i+e_{r+k}$, $k<i$ & $e_{2k}-e_{2i-1}$ & yes, a positive root\\
$e_i+e_{r+i}$ & $e_{2i}-e_{2i-1}$ & yes, a root of the $i$th block\\
$e_i+e_{r+k}$, $k>i$ & $e_{2k}-e_{2i-1}$ & no\\
$e_i\pm e_{m-1}$, $e_i\pm e_m$ (type $D$) &
 $-e_{2i-1}\pm e_{m-1}$, $-e_{2i-1}\pm e_m$ & no\\
$e_i$ (type $B$) & $-e_{2i-1}$ & no\\
\bottomrule
\end{tabular}
\end{center}
The roots marked ``no'' are negative, and none of them is a root
$\pm(e_{2c-1}-e_{2c})$ of a block: in $e_{2j-1}-e_{2i-1}$ both
indices are odd, in $e_{2k}-e_{2i-1}$ with $k>i$ the indices lie in
different blocks, and in type $D$ we have $2i-1<m-1$. This gives
$U_{\rm int}$. The sum of two roots $e_i+e_{r+k}$ is not a root, so
the root subgroups commute.
\end{proof}

\begin{lemma}[The locus]
\label{rw:lem:jacquet-locus}
Let $w=w_0$, and put
$Z_k^0=\langle e_{r+1},\ldots,e_{r+k}\rangle$ for $k\le r$.
\begin{enumerate}
\item The quotient $M_w\backslash M$ is the variety of isotropic
flags $Z_1\subset\cdots\subset Z_r$ in $W$ with $\dim Z_k=k$,
completed in the first configuration by a maximal isotropic
subspace $Z_{r+2}\supset Z_r$ in a fixed family. The class of
$\gamma$ corresponds to the flag $(\gamma^{-1}Z_k^0)$.
\item The condition \eqref{rw:eq:jacquet-criterion} at $\gamma$ is
$\lambda(Z_r)=0$.
\item In the first configuration the locus defined by this
condition is one orbit of $H$, isomorphic to $B_H\backslash H$ for
a Borel subgroup $B_H$ of $H$.
\item In the second configuration the locus is empty if $V_\lambda$
is not split. If $V_\lambda$ is split, it consists of two orbits of
$H$, each isomorphic to $B_H\backslash H$ with the same Borel
subgroup $B_H$.
\end{enumerate}
In all cases the locus is closed and the orbit maps have local
sections. As base points we take $\gamma_1=1$, with the coordinates
of $W$ chosen so that $Z^0_r\subset\ker\lambda$, and for the second
orbit in (4) an element $\gamma_2\in G_W$ which normalizes the
torus, exchanges $e_{2r}$ and $f_{2r}$ and fixes the other basis
vectors of $V_\lambda$.
\end{lemma}
\begin{proof}
\step{1}{the flag variety} The group
$M_w=M\cap w^{-1}P'w$ contains the torus $\mathbb G_m^r$, and its
component in $G_W$ is the parabolic subgroup whose roots $\beta$
are those with $w\beta$ a root of $P'$. From
$w(e_{r+k}-e_{r+k'})=e_{2k}-e_{2k'}$ and
$w(e_{r+k}+e_{r+k'})=e_{2k}+e_{2k'}$, and the corresponding
formulas for $e_{m-1}$, $e_m$ and $u$, one finds that it is the
stabilizer of the flag
\[
 Z_1^0\subset\cdots\subset Z_r^0,
\]
completed in the first configuration by the maximal isotropic
subspace $Z^0_{r+2}$ spanned by $Z_r^0$, $e_{m-1}$ and $w^{-1}e_m$.
So $M_w\backslash M$ is the variety of isotropic flags
$(Z_k)=\gamma^{-1}(Z^0_k)$ in $W$ of dimensions $1,\ldots,r$, followed in
the first configuration by a maximal isotropic subspace $Z_{r+2}$
in the family of $Z^0_{r+2}$. This is (1).

\step{2}{the condition} By
Lemma~\ref{rw:lem:jacquet-intersection} the condition is that
$\psi^\gamma$ be trivial on the subgroups $U_{e_i+e_{r+k}}$ with
$k\le i\le r$. The character $\psi^\gamma$ is trivial on
$U_{e_i+e_{r+k}}$
for $i<r$, and on $x_{e_r+e_{r+k}}(t)=n(-te_{r+k})$ it is
$\psi(-t\lambda'(e_{r+k}))$. So the condition is
$\lambda'(Z^0_r)=0$, that is, $\lambda(Z_r)=0$. This is (2).

\step{3}{the first configuration} The condition says
$Z_r\subset v^\perp$. Then
$Y=Z_{r+2}\cap v^\perp$ has dimension $r+1$: it contains $Z_r$, and
it is not $Z_{r+2}$ because $v$, having nonzero norm, is not in
$Z_{r+2}^\perp=Z_{r+2}$. So $(Z_1,\ldots,Z_r,Y)$ is a complete
isotropic flag of the space $v^\perp$ of dimension $2r+3$.
Conversely, for such a flag the space $Y^\perp/Y$ is a split
quadratic plane; its two isotropic lines give the two maximal
isotropic subspaces of $W$ containing $Y$, one in each family, and
$Z_{r+2}$ is the one in the prescribed family. So the locus is the
variety of complete isotropic flags of $v^\perp$, on whose rational
points $H$ acts transitively with stabilizer a Borel subgroup: it
is one orbit $B_H\backslash H$. These statements hold in
characteristic two, where $v\in v^\perp$ and isotropic means that
the quadratic form vanishes.

\step{4}{the second configuration} The locus is the variety of
complete
isotropic flags of length $r$ in $W$ contained in
$V_\lambda=\ker\lambda$, a space of dimension $2r$. It has no
rational point if $V_\lambda$ is not split. If $V_\lambda$ is
split, the stabilizer in $H$ of
$(Z_1,\ldots,Z_{r-1})$ is a Borel subgroup $B_H$, and there are two
choices of $Z_r$, one in each family of maximal isotropic
subspaces. So the locus consists of two orbits of $H$, each
isomorphic to $B_H\backslash H$ with the same $B_H$. In
characteristic two the decomposition $W=Fu\oplus V_\lambda$, which
exists because $\lambda(u)=1$, gives the same description.

\step{5}{local sections} The locus is defined by the closed
condition $\lambda(Z_r)=0$, and the orbit maps have local sections,
given by the big cells. The elements $\gamma_1$ and $\gamma_2$ are
points of the two orbits.
\end{proof}

\begin{lemma}[The characters]
\label{rw:lem:jacquet-characters}
Suppose that the locus of Lemma~\ref{rw:lem:jacquet-locus} is not
empty, and let $\chi$ be the inducing character of
$I_{P'}(\boldsymbol\mu;\omega_\sigma)$. For the base point
$\gamma_j$ put
$U_j=U_{\rm desc}\cap(w_0\gamma_j)^{-1}P'w_0\gamma_j$. Then, on the
maximal torus of $H$,
\[
 (\chi\delta_{P'}^{1/2})\circ\operatorname{Ad}(w_0\gamma_j)\cdot
 \left|\det\operatorname{Ad}(\cdot)|_{\Lie U_{\rm desc}/\Lie U_j}\right|
 =\begin{cases}
   \xi_\mu\,\delta_{B_H}^{1/2},&j=1,\\
   \xi_\mu^\iota\,\delta_{B_H}^{1/2},&j=2.
  \end{cases}
\]
\end{lemma}
\begin{proof}
\step{1}{the modulus characters} Let $\epsilon=0$ in ambient type
$D$ and $\epsilon=1$ in ambient type $B$. On the $k$th remaining
pair $(e_{r+k},f_{r+k})$ the exponents of $|z_k|$ in the half
modulus of $P'$, in the modulus of $U_{\rm int}$ and in the half
modulus of $B_H$ are
\[
 m-2k+\frac{1+\epsilon}{2},\qquad r-k+1,\qquad
 m-r-k+\frac{\epsilon-1}{2}.
\]
The first is the coefficient $m-j+\epsilon/2$ of the half sum of
positive roots of the ambient group at $j=2k$, minus the
contribution $-1/2$ of the block. The second counts the $r-k+1$
roots $e_i+e_{r+k}$ in $U_{\rm int}$; the modulus of the whole of
$U_{\rm desc}$ is trivial on $H$ because the weights $z_k$ and
$z_k^{-1}$ occur in pairs. The first minus the second is the
third. For the last
coordinate in the first configuration the three exponents are
$1/2,0,1/2$. So at $\gamma_1=1$, where $U_1=U_{\rm int}$, the two
modulus factors on the left combine to $\delta_{B_H}^{1/2}$.

\step{2}{the inducing characters} Under $w_0$ the determinant of the
$k$th block restricts to $z_k$ on the torus of $H$. For
$\operatorname{GSpin}$, with coroots $e_i^*-e_j^*$ and
$e_i^*+e_j^*-e_0^*$, the coordinates made negative by $w_0$ are the
first $r$, and in the first configuration for odd $r$ also the last
one, since $w_0$ then exchanges $e_m$ and $f_m$. All of them are
trivial on $H$, so the central coordinate restricts to $z_0$. This gives $\xi_\mu$ at $\gamma_1$. At
$\gamma_2$ the left side is evaluated at
$\gamma_2z\gamma_2^{-1}$, which is $z$ with $z_n$ inverted and, for
$\operatorname{GSpin}$, with $z_0$ multiplied by $z_n$. The half
modulus of $B_H$ does not involve $z_n$, the exponent
$m-r-k+(\epsilon-1)/2$ being zero for $k=r=n$; so step~1 applies
without change, and the inducing character becomes
$\xi_\mu^\iota$.
\end{proof}

\begin{lemma}[The two parabolic subgroups]
\label{rw:lem:jacquet-two-parabolics}
In the first configuration there is an automorphism of the ambient
group which preserves $U_{\rm desc}$ and $\psi_{\rm desc}$, is the
identity on $H$, and carries $P'_+$ and its inducing character to
$P'_-$ and its inducing character.
\end{lemma}
\begin{proof}
Consider the isometry which exchanges $e_m$ and $f_m$ and acts by
$-1$ on the first $r$ hyperbolic pairs. The exchange of $e_m$ and
$f_m$ is the reflection in $v$. It fixes the vectors of $v^\perp$,
so it commutes with $H$, and it changes the sign of $\lambda$. The
sign $-1$ on the first $r$ pairs commutes with $H$ and restores the
sign of $\lambda$ without affecting the
coordinates on the roots $e_i-e_{i+1}$, $i<r$. So the isometry
preserves $\psi_{\rm desc}$ and commutes with $H$. The exchange of
$e_m$ and $f_m$ also exchanges the two families of
maximal isotropic subspaces, hence $P'_+$ and $P'_-$, and it
carries the last block of one to the last block of the other
compatibly with the determinants; the second factor lies in the
maximal torus and changes neither the parabolic subgroups nor
their characters. So conjugation by this isometry is the required
automorphism of the orthogonal group.

For $\operatorname{GSpin}$ we lift it. In the Clifford algebra,
normalized by $e_i^2=f_i^2=0$ and
$e_if_i+f_ie_i=1$, put
\[
 \tilde t_r=\prod_{i=1}^r(e_i+f_i)(e_i-f_i).
\]
This is an even element of the Clifford group whose image in the
orthogonal group is $-1$ on the first $r$ hyperbolic pairs and the
identity on their complement, and conjugation by the vector $v$
induces conjugation by the reflection in $v$. So the automorphism
of $\operatorname{GSpin}$ which lifts our isometry is conjugation
by $\tilde t_rv$; it preserves the even Clifford group although
$v$ is odd. It is trivial on $H$: the element $\tilde t_r$ lies in
the even Clifford algebra of the first $r$ hyperbolic pairs and
commutes with the even Clifford algebra of the remaining space,
and $v$ anticommutes with the vectors of $v^\perp$, hence commutes
with their even products. In characteristic two each factor
$(e_i+f_i)(e_i-f_i)$ is $(e_i+f_i)^2=1$, the automorphism is
conjugation by $v$, and the isometry has Dickson invariant one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fl:prop:uniform-b-jacquet}]
Take $P'=P'_+$ in the first configuration. The condition
\eqref{rw:eq:jacquet-criterion} is closed in $\gamma$. By
Lemma~\ref{fl:lem:odd-averaging}(1) a double coset contributes to
the Jacquet module only through the points at which this condition
holds, and by Lemma~\ref{rw:lem:jacquet-double-coset} there are
such points only in the double coset of $w_0$. If $V_\lambda$ is
not split, there are none in this double coset either
(Lemma~\ref{rw:lem:jacquet-locus}), and the Jacquet module is zero.
Otherwise the locus is a finite disjoint union of closed orbits
$B_H\backslash H$ with local sections, and
Lemma~\ref{fl:lem:odd-averaging}(2) gives the Jacquet module as the
sum over these orbits of the compact inductions from $B_H$ of the
characters of Lemma~\ref{rw:lem:jacquet-characters}. Since
$B_H\backslash H$ is compact, these are the normalized inductions
$i_{B_H}^H\xi_\mu$ and $i_{B_H}^H\xi_\mu^\iota$.

In the first configuration, composing
$I_{P'_+}(\boldsymbol\mu;\omega_\sigma)$ with the automorphism of
Lemma~\ref{rw:lem:jacquet-two-parabolics} gives
$I_{P'_-}(\boldsymbol\mu;\omega_\sigma)$, and it does not change the
twisted Jacquet module as a representation of $H$.
\end{proof}

Let $a_j=\mu_j(\varpi)$ and $c=\omega_\sigma(\varpi)$ for
unramified characters. Since Jacquet modules and invariants under
a compact open subgroup are exact, the proposition shows that
every spherical subquotient of the twisted Jacquet module of a
subquotient of $I_{P'}(\boldsymbol\mu;\omega_\sigma)$ has multiplier
$c$ and standard eigenvalues
\[
 a_1,\ldots,a_n,c/a_n,\ldots,c/a_1.
\]

\begin{remark}
The vanishing in the nonsplit case holds because the flag variety
of Lemma~\ref{rw:lem:jacquet-locus} has no rational point. It allows us to construct a global
descent without controlling the discriminant of $V_\lambda$ in
advance, and to conclude afterwards that $V_\lambda$ is split. In
characteristic two the discriminant is replaced by an
Artin--Schreier class, the Arf invariant.
\end{remark}

\subsection{The smallest case}
\label{rw:sec:smallest-case}

It may help to see the proof of
Proposition~\ref{fl:prop:uniform-b-jacquet} in the smallest case,
the second configuration with $r=1$. The ambient group is
$\operatorname{SO}_5$, with basis $e_1,e_2,f_2,f_1$ and $u$, and
$W=\langle e_2,f_2,u\rangle$. The group $U_{\rm desc}$ is the
unipotent radical of the stabilizer of the line of $e_1$. It is
abelian, $y\mapsto n(y)$ identifies it with $W$, and its root
subgroups are $U_{e_1-e_2}$, $U_{e_1+e_2}$ and $U_{e_1}$. There is
no simple root $e_i-e_{i+1}$ with $i<r$, so
$\psi_{\rm desc}=\psi\circ\lambda$ for a linear form $\lambda$ on
$W$ whose kernel $V_\lambda$ is a nondegenerate plane, and
$H=\operatorname{SO}(V_\lambda)$ is a torus of dimension one, split
if and only if $V_\lambda$ is a hyperbolic plane. The parabolic
subgroup $P'$ is the stabilizer of the isotropic plane
$\langle e_1,e_2\rangle$, its Levi subgroup is $\operatorname{GL}_2$,
and $I_{P'}(\mu)$ is induced from $\mu\circ\det$.

There are two double cosets, according to the sign of $w(e_1)$
(Lemma~\ref{rw:lem:jacquet-double-coset}). If the sign is positive
we may take $w=1$. All
three roots of $U_{\rm desc}$ are then roots of $P'$, so
\eqref{rw:eq:jacquet-criterion} asks that $\lambda'=0$, which never
happens: this double coset does not contribute. If the sign is
negative, $w(e_1)=f_1$, $w(e_2)=e_2$ and $w(u)=-u$. The images of
$e_1-e_2$, $e_1+e_2$ and $e_1$ are $-e_1-e_2$, $e_2-e_1$ and
$-e_1$, of which only the second is a root of $P'$, a root of the
block. So $U_{\rm int}=U_{e_1+e_2}$
(Lemma~\ref{rw:lem:jacquet-intersection}), and the condition at
the point $\gamma=(a_1,g)$ is $\lambda(g^{-1}e_2)=0$.

The quotient $M_w\backslash M$ is the variety of isotropic lines
$Z_1=g^{-1}\langle e_2\rangle$ in the quadratic space $W$ of
dimension three, a conic, and the condition says that $Z_1$ lies in
the plane $V_\lambda$ (Lemma~\ref{rw:lem:jacquet-locus}). So the
locus is the intersection of
a conic with a line. It consists of two rational points if
$V_\lambda$ is split and has no rational point otherwise; in the
second case the Jacquet module is zero. In the split case choose
the coordinates so that $V_\lambda=\langle e_2,f_2\rangle$; the two
points are the lines of $e_2$ and of $f_2$, both fixed by $H$, whose
element $z$ acts by $z$ on $e_2$ and by $z^{-1}$ on $f_2$. Here
$B_H=H$.

For the characters (Lemma~\ref{rw:lem:jacquet-characters}): at the
first point the element
$z$ is sent by $w$ to the element of the block with determinant $z$,
so the inducing character gives $\mu(z)$. The half modulus of $P'$
contributes $|z|$, because the half sum of the positive roots of
$\operatorname{SO}_5$ is $(3/2,1/2)$ and that of the block is
$(1/2,-1/2)$. The roots of $U_{\rm desc}$ have weights $z^{-1}$,
$z$ and $1$ on $H$, and removing $U_{\rm int}$, of weight $z$,
leaves $|z|^{-1}$. The two cancel. At the
second point $z$ is replaced by $z^{-1}$. Hence
\[
 J_{U_{\rm desc},\psi_{\rm desc}}I_{P'}(\mu)\simeq
 \begin{cases}\mu\oplus\mu^{-1},&V_\lambda\text{ split},\\
              0,&V_\lambda\text{ not split},\end{cases}
\]
as a representation of $H$, which in the split case is the
multiplicative group of the local field. The
two summands are the two points in which the line meets the conic,
and in general the two families of maximal isotropic subspaces of
$V_\lambda$ play the same role.

\subsection{Two rearrangements of Fourier coefficients}

The global argument uses the following two operations on root
subgroups. All the commutator pairings in them have coefficient
$\pm1$, so they are valid in characteristic two.

\begin{lemma}[Separating a row]
\label{fl:lem:uniform-row-separation}
In the odd orthogonal group, let $U$ be the standard maximal
unipotent subgroup, $U_{\rm last}^0=\{g\in U:g_{u,f_m}=0\}$, and
$L_i(g)=g_{i,m}+bg_{i,-m}$ for a constant $b$, where the indices
$m$ and $-m$ refer to $e_m$ and $f_m$. Let
$\nu:U_{\rm last}^0\to F$ be an additive homomorphism, so that
$\psi\circ\nu$ is a character, which is trivial on $U_{e_r-e_j}$
and on $U_{e_j-e_m}$ for $r<j<m$. Then
$(U_{\rm tail},\psi(\nu+L_r))\sim(U_{\rm row},\psi(\nu+L_r))$
for the subgroups of $U_{\rm last}^0$
\[
 U_{\rm tail}=\{L_i=0:r<i<m\},\qquad
 U_{\rm row}=\{g_{r,i}=0:r<i<m\}.
\]
\end{lemma}
\begin{proof}
Write the form as $Q=a_0z^2+\sum x_iy_i$. On $U_{\rm last}^0$ the
entry $g_{m,-m}=-a_0g_{u,f_m}^2$ vanishes. Hence in the entry
$(i,-m)$ of a product $gg'$ the terms passing through $u$ and
$e_m$ vanish, and those passing through the $f_j$ vanish because
the matrices are triangular. Adding $b$ times this entry to the
entry $(i,m)$ gives
\[
 L_i(gg')=L_i(g)+L_i(g')+\sum_{i<j<m}g_{ij}L_j(g').
\]
For $j=r+1,\ldots,m-1$ in turn, let the common subgroup be the one
defined by $g_{ri}=0$ for $r<i\le j$ and $L_i=0$ for $j\le i<m$, and
exchange
$U_{e_r-e_j}$ for $U_{e_j-e_m}$ by
Lemma~\ref{fl:lem:odd-exchange}. Before the exchange the entry
$g_{rj}$ is free and $L_j=0$; after it $g_{rj}=0$ and $L_j$ is
free. So the first step starts from $U_{\rm tail}$ and the last
ends at $U_{\rm row}$. The displayed formula shows that
the common subgroup is a group and that its character is
invariant. The commutator of the two root subgroups is
$U_{e_r-e_m}$, on which the character is nontrivial, and the
pairing is $\pm st$. In odd characteristic the condition defining
$U_{\rm last}^0$ is equivalent to $g_{m,u}=0$.
\end{proof}

\begin{lemma}[Interleaving two chains]
\label{fl:lem:uniform-interleave}
Let $A_1,\ldots,A_r$ and $B_1,\ldots,B_b$ be two sequences of
weights, with $b=r-d\ge1$ and $d\in\{-1,0,1\}$. Consider the
unipotent group generated by the root subgroups of the positive
roots $A_i-A_{i'}$ and $B_j-B_{j'}$ within each sequence and of
the cross roots $A_i-B_j$ with $i<r$, with a character which is
$\psi$ of the sum of the coordinates on the adjacent roots
$A_i-A_{i+1}$ and $B_j-B_{j+1}$, and possibly of further
coordinates on an auxiliary subgroup which is normalized by all
these root subgroups and by $U_{B_j-A_{i+1}}$ for $j\le i-d$, the
character being invariant. Then the coefficient is equivalent, in
the sense of $\sim$, to the one in which the cross roots are
replaced by
\[
 A_i-B_j\ (j>i-d),\qquad B_j-A_i\ (i\ge2,\ j<i-d).
\]
\end{lemma}
\begin{proof}
The roots involved are those of the general linear group on basis
vectors indexed by $A_1,\ldots,A_r,B_1,\ldots,B_b$, where
$[1+sE_{ab},1+tE_{bc}]=1+stE_{ac}$ for distinct $a,b,c$. Put
$X_{ij}=U_{A_i-B_j}$ and $Y_{ij}=U_{B_j-A_{i+1}}$. Their commutator
is $U_{A_i-A_{i+1}}$, on which the character is $\psi$, so the
pairing between $X_{ij}$ and $Y_{ij}$ is $\psi(st)$. We exchange
$X_{ij}$ for $Y_{ij}$ by Lemma~\ref{fl:lem:odd-exchange}, for
$i=r-1,r-2,\ldots,1$ in this order and, for each $i$, for
$j=1,\ldots,i-d$ in this order; here $i-d\le b-1$. At the end
the cross roots $A_i-B_j$ that remain are those with $j>i-d$, and
the root $B_j-A_h$ has been added, at the step $(h-1,j)$, exactly
when $h\ge2$ and $j<h-d$. This is the statement. It remains to
check the hypotheses of Lemma~\ref{fl:lem:odd-exchange} at the
step $(i,j)$.

\emph{The common subgroup.} Remove $X_{ij}$. The root $A_i-B_j$
could be a sum of two remaining roots only as
$(A_i-A_h)+(A_h-B_j)$ with $h>i$ or as $(A_i-B_h)+(B_h-B_j)$ with
$h<j$. But $A_h-B_j$ with $h>i$ was removed at an earlier value of
$i$, and $A_i-B_h$ with $h<j$ at an earlier value of $j$. So the
remaining roots form a group.

\emph{Conjugation by $Y_{ij}$.} The root $B_j-A_{i+1}$ can be added
to a remaining root in four ways:
\[
\begin{array}{c|c}
\text{remaining root}&\text{sum}\\ \hline
 A_h-B_j&A_h-A_{i+1}\\
 A_{i+1}-A_h&B_j-A_h\\
 B_h-B_j&B_h-A_{i+1}\\
 A_{i+1}-B_h&B_j-B_h.
\end{array}
\]
In the first row $h<i$, since the root with $h=i$ has just been
removed and those with $h>i$ earlier; the sum is a nonadjacent
root of the first chain. In the second row $h>i+1$, and the sum
was added at the step $(h-1,j)$. In the third row $h<j$, and the
sum was added at the step $(i,h)$. In the fourth row
$A_{i+1}-B_h$ remains only if $h>i+1-d\ge j+1$, and the sum is a
nonadjacent root of the second chain. In all cases the sum belongs
to the common subgroup and the character is trivial on it.

\emph{Conjugation by $X_{ij}$.} The possible sums are $A_i-B_h$
with $h>j$, $A_h-B_j$ with $h<i$, and $A_i-A_h$ with $h\ge i+2$.
The first two have not been removed yet and the third is not
adjacent. An adjacent root of the second chain could only arise
from a root $B_h-A_i$, and such roots are added only at the later
value $i-1$. So $X_{ij}$ normalizes the common subgroup and
preserves its character. The auxiliary subgroup is covered by the
hypothesis.
\end{proof}

Figure~\ref{rw:fig:interleave} shows the cross roots before and after
the exchanges, in the two cases in which the lemma is applied below.

\begin{figure}[tp]
\centering
\begin{tikzpicture}
\draw[black!45,very thin,step=0.55cm,shift={(0.00,0)}] (0,0) grid (2.20,-1.65);
\draw (0.00,0) rectangle (2.20,-1.65);
\node[left,font=\scriptsize] at (0.00,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (0.00,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (0.00,-1.38) {$A_3$};
\node[above,font=\scriptsize] at (0.28,0) {$B_1$};
\node[above,font=\scriptsize] at (0.83,0) {$B_2$};
\node[above,font=\scriptsize] at (1.38,0) {$B_3$};
\node[above,font=\scriptsize] at (1.93,0) {$B_4$};
\node[font=\footnotesize] at (0.28,-0.28) {$+$};
\node[font=\footnotesize] at (0.83,-0.28) {$+$};
\node[font=\footnotesize] at (1.38,-0.28) {$+$};
\node[font=\footnotesize] at (1.93,-0.28) {$+$};
\node[font=\footnotesize] at (0.28,-0.83) {$+$};
\node[font=\footnotesize] at (0.83,-0.83) {$+$};
\node[font=\footnotesize] at (1.38,-0.83) {$+$};
\node[font=\footnotesize] at (1.93,-0.83) {$+$};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (0.55,0.00) {4};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (1.10,0.00) {5};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (0.55,-0.55) {1};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (1.10,-0.55) {2};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (1.65,-0.55) {3};
\node[below,font=\small] at (1.10,-1.70) {before};
\draw[black!45,very thin,step=0.55cm,shift={(3.60,0)}] (0,0) grid (2.20,-1.65);
\draw (3.60,0) rectangle (5.80,-1.65);
\node[left,font=\scriptsize] at (3.60,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (3.60,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (3.60,-1.38) {$A_3$};
\node[above,font=\scriptsize] at (3.88,0) {$B_1$};
\node[above,font=\scriptsize] at (4.42,0) {$B_2$};
\node[above,font=\scriptsize] at (4.97,0) {$B_3$};
\node[above,font=\scriptsize] at (5.53,0) {$B_4$};
\node[font=\footnotesize] at (4.97,-0.28) {$+$};
\node[font=\footnotesize] at (5.53,-0.28) {$+$};
\node[font=\footnotesize] at (3.88,-0.83) {$-$};
\node[font=\footnotesize] at (4.42,-0.83) {$-$};
\node[font=\footnotesize] at (5.53,-0.83) {$+$};
\node[font=\footnotesize] at (3.88,-1.38) {$-$};
\node[font=\footnotesize] at (4.42,-1.38) {$-$};
\node[font=\footnotesize] at (4.97,-1.38) {$-$};
\node[below,font=\small] at (4.70,-1.70) {after};
\draw[black!45,very thin,step=0.55cm,shift={(8.00,0)}] (0,0) grid (1.65,-2.20);
\draw (8.00,0) rectangle (9.65,-2.20);
\node[left,font=\scriptsize] at (8.00,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (8.00,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (8.00,-1.38) {$A_3$};
\node[left,font=\scriptsize] at (8.00,-1.93) {$A_4$};
\node[above,font=\scriptsize] at (8.28,0) {$B_1$};
\node[above,font=\scriptsize] at (8.82,0) {$B_2$};
\node[above,font=\scriptsize] at (9.38,0) {$B_3$};
\node[font=\footnotesize] at (8.28,-0.28) {$+$};
\node[font=\footnotesize] at (8.82,-0.28) {$+$};
\node[font=\footnotesize] at (9.38,-0.28) {$+$};
\node[font=\footnotesize] at (8.28,-0.83) {$+$};
\node[font=\footnotesize] at (8.82,-0.83) {$+$};
\node[font=\footnotesize] at (9.38,-0.83) {$+$};
\node[font=\footnotesize] at (8.28,-1.38) {$+$};
\node[font=\footnotesize] at (8.82,-1.38) {$+$};
\node[font=\footnotesize] at (9.38,-1.38) {$+$};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (8.55,-0.55) {3};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (8.55,-1.10) {1};
\node[font=\tiny,anchor=north east,inner sep=0.8pt] at (9.10,-1.10) {2};
\node[below,font=\small] at (8.82,-2.25) {before};
\draw[black!45,very thin,step=0.55cm,shift={(11.00,0)}] (0,0) grid (1.65,-2.20);
\draw (11.00,0) rectangle (12.65,-2.20);
\node[left,font=\scriptsize] at (11.00,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (11.00,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (11.00,-1.38) {$A_3$};
\node[left,font=\scriptsize] at (11.00,-1.93) {$A_4$};
\node[above,font=\scriptsize] at (11.28,0) {$B_1$};
\node[above,font=\scriptsize] at (11.82,0) {$B_2$};
\node[above,font=\scriptsize] at (12.38,0) {$B_3$};
\node[font=\footnotesize] at (11.28,-0.28) {$+$};
\node[font=\footnotesize] at (11.82,-0.28) {$+$};
\node[font=\footnotesize] at (12.38,-0.28) {$+$};
\node[font=\footnotesize] at (11.82,-0.83) {$+$};
\node[font=\footnotesize] at (12.38,-0.83) {$+$};
\node[font=\footnotesize] at (11.28,-1.38) {$-$};
\node[font=\footnotesize] at (12.38,-1.38) {$+$};
\node[font=\footnotesize] at (11.28,-1.93) {$-$};
\node[font=\footnotesize] at (11.82,-1.93) {$-$};
\node[below,font=\small] at (11.82,-2.25) {after};
\end{tikzpicture}
\caption{The cross roots of Lemma~\ref{fl:lem:uniform-interleave}.
A cell in the row of $A_i$ and the column of $B_j$ contains the sign
$+$ if the root subgroup of $A_i-B_j$ belongs to the group, and the
sign $-$ if that of $B_j-A_i$ does. Left: $r=3$, $b=4$, $d=-1$, the
case of step~2 of the proof of
Proposition~\ref{fl:prop:uniform-b-nonzero} for $n=4$. Right: $r=4$,
$b=3$, $d=1$, the case of step~2 of the proof of
Lemma~\ref{fl:lem:even-period-to-generic} for $n=4$. The small numbers
give the order of the exchanges; each replaces the sign $+$ of a cell
by the sign $-$ in the cell below it. At the end the signs are those
of the degrees of the roots $A_i-B_j$ for a grading which decreases by
$2$ along each chain and in which $A_i$ and $B_{i-d}$ have the same
degree, except that for $d=-1$ the root $B_1-A_1$ is absent.}
\label{rw:fig:interleave}
\end{figure}

\subsection{Nonvanishing for an odd orthogonal target}

The next proposition shows that the descent in the first
configuration is nonzero. The Siegel--Whittaker coefficient is the
coefficient $\mathcal{SW}$ of Section~\ref{fl:sec:common-descent}.

\begin{proposition}[Nonvanishing of the odd orthogonal descent]
\label{fl:prop:uniform-b-nonzero}
Let $\mathcal V$ be a space of automorphic functions on
$\operatorname{SO}_{4n}$ or $\operatorname{GSpin}_{4n}$, $n\ge2$,
stable under right translation. If the Siegel--Whittaker
coefficient is not identically zero on $\mathcal V$, then the
descent of $\mathcal V$ to the split group of type $B_n$ has a
nonzero principal Whittaker coefficient.
\end{proposition}
\begin{proof}
The Whittaker coefficient of the descent is a Fourier coefficient
of $\mathcal V$ along a unipotent subgroup of the ambient group.
The coefficients to be compared are taken along subgroups
generated by the root subgroups of positive weight for a
cocharacter $D$. In the gradings used below the smallest positive
weight is $2$. The quotient of such a subgroup by the subgroup of
the weights greater than $2$ is a vector group, with the root
subgroups of weight $2$ as coordinates, and an element $f$ of
weight $-2$ defines a character of it, by the pairing over the
integers explained in step~3. We transform the pair for the
descent, by exchanges of root subgroups and by one conjugation
over $F$, into the pair $(D_{\rm SW},f_{\rm SW})$ of a principal
nilpotent element of the Siegel Levi subgroup, and then relate the
latter to the Siegel--Whittaker coefficient. The conjugation in
step~3 is the essential point.

\step{1}{combining the two coefficients} Put $m=2n$ and $r=n-1$.
The composite of the descent and of the Whittaker coefficient of
$H$ is the coefficient along the product of $U_{\rm desc}$ and of
the maximal unipotent subgroup of $H$.
Let $N$ be the unipotent radical of the parabolic subgroup with
Levi subgroup $\operatorname{GL}_{m-1}\times\operatorname{SO}_2$,
and $N_c\subset N$ the subgroup of the roots $e_i+e_j$ with
$i<j<m$. The quotient $N/N_c$ has coordinates $x_i$ and $y_i$,
for the roots $e_i-e_m$ and $e_i+e_m$, and the upper triangular
unipotent subgroup of $\operatorname{GL}_{m-1}$ acts on the two
columns $x$ and $y$ in the usual way. We write a point, modulo
$N_c$, as $(A,x,y)$, with $A$ in that unipotent subgroup. In the
initial group $x_j=y_j$ for $n\le j<m$, because its short root
subgroup in the row $j$ is $x_{e_j-e_m}(s)x_{e_j+e_m}(s)$. The
character is the sum of the adjacent coordinates of the two chains
of $A$, together with $L_r+y_{m-1}$, where $L_i=-x_i+y_i$.

For $j=n,\ldots,m-1$ in turn we exchange $U_{e_r-e_j}$ for
$U_{e_j-e_m}$. The common subgroup of the exchange is defined by
$A_{ri}=0$ for $n\le i\le j$ and $L_i=0$ for $j\le i<m$; it is a
subgroup, by the rule for the multiplication of the columns. The
root subgroup of $e_r-e_j$ preserves $L_r$ because $L_j=0$, and
that of $e_j-e_m$ preserves it because $A_{rj}=0$. Both normalize
the common subgroup and preserve the other coordinates of the
character, and the commutator of two of their elements changes
$L_r$ by $\pm st$. The subgroup $N_c$ is central in $N$ and is
normalized by the upper triangular unipotent subgroup of
$\operatorname{GL}_{m-1}$, hence by all the groups in question; and
it is contained in the common subgroup and in the kernel of the
character. So it suffices to check all this in the quotient. After the exchanges the conditions
$L_j=0$ have been replaced by $A_{rj}=0$. The resulting character
is the pairing with
\[
 f=\sum_{i<r}F_{e_i-e_{i+1}}-F_{e_r-e_m}+F_{e_r+e_m}
       +\sum_{j=n}^{m-2}F_{e_j-e_{j+1}}+F_{e_{m-1}+e_m}.
\]

\step{2}{interleaving} Apply
Lemma~\ref{fl:lem:uniform-interleave} with $A_i=e_i$,
$B_j=e_{n+j-1}$ and $d=-1$; the auxiliary subgroup is $N$.
The root elements of $\operatorname{GL}_{m-1}$ which are exchanged
act on the columns only in rows other than $r$ and $m-1$: the
root $A_i-B_j$ has row $i<r$, and the root $B_j-A_{i+1}$ has row
$n+j-1\le m-2$, since $j\le i+1\le r$. So they preserve the
auxiliary character $L_r+y_{m-1}$. The group
obtained is the subgroup $\{\delta=0\}$ of the group of positive
degree for the grading
\[
 D(e_i)=2(n-i)\ (i<n),\qquad
 D(e_j)=2(m-j)\ (j\ge n),\qquad D(f_i)=-D(e_i),
\]
where $\delta$ is the coordinate on the root $e_n-e_1$, of degree
$2$; all other positive degrees are at least $2$ as well. The
characters of the whole group of positive degree that extend ours
are the pairings with
\[
 f_t=f+tE_{e_1-e_n},\qquad t\in F .
\]

\step{3}{conjugation to a principal nilpotent element of the
Siegel Levi subgroup} For $t\in\{0,-1\}$ define vectors
\begin{align*}
 v_1&=e_n,\qquad w_1=f_n,\\
 v_k&=t e_{k-1}+e_{n+k-1},\qquad
 w_k=(2t+1)f_{k-1}+(t+1)f_{n+k-1}\quad(2\le k\le n),\\
 v_{n+1}&=-t e_m+(t+1)f_m,\qquad
 w_{n+1}=(t+1)e_m-tf_m,\\
 v_{n+2+h}&=(-1)^h\bigl((2t+1)f_{r-h}+t f_{m-1-h}\bigr),\\
 w_{n+2+h}&=(-1)^h\bigl((t+1)e_{r-h}-e_{m-1-h}\bigr)
                 \quad(0\le h\le n-2).
\end{align*}
For these two values of $t$ they form a hyperbolic basis:
$Q(v_i)=Q(w_i)=0$, $B(v_i,w_j)=\delta_{ij}$ and
$B(v_i,v_j)=B(w_i,w_j)=0$. So $P_t:e_i\mapsto v_i$, $f_i\mapsto w_i$
is an isometry, and
\[
 P_t^{-1}f_tP_t=\sum_{i<m}F_{e_i-e_{i+1}}=:f_{\rm SW},\qquad
 P_t^{-1}DP_t=D_{\rm SW},\quad D_{\rm SW}(e_i)=m+2-2i.
\]
These are identities between matrices with integer entries; the
defect of each for general $t$ is divisible by $t(t+1)$, for
instance $f_t^m=(-1)^{n-1}2t(t+1)E_{f_n,e_n}$ whereas
$f_{\rm SW}^m=0$. The span of the $v_i$ meets that of the $e_i$ in
dimension $n$ for $t=0$ and $n+1$ for $t=-1$. Hence $P_t$ lies in
the special orthogonal group, of Dickson invariant zero, for
exactly one of the two values:
\[
 t_*=0\ \text{ if $n$ is even},\qquad t_*=-1\ \text{ if $n$ is odd}.
\]
In characteristic two the pairing between the root vectors
$F_\alpha$ and $E_\alpha$ that defines the characters is the
reduction of the integral pairing $\operatorname{tr}(AB)/2$ on the
Lie algebra of the even orthogonal group over $\mathbb Z$, and the
identities above hold over $\mathbb Z$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}
\draw[black!45,very thin] (0.00,0.00) rectangle (0.55,-0.55);
\node[font=\footnotesize] at (0.28,-0.28) {$+$};
\draw[black!45,very thin] (0.55,0.00) rectangle (1.10,-0.55);
\node[font=\footnotesize] at (0.83,-0.28) {$+$};
\draw[black!45,very thin] (1.10,0.00) rectangle (1.65,-0.55);
\node[font=\footnotesize] at (1.38,-0.28) {$+$};
\draw[black!45,very thin] (1.65,0.00) rectangle (2.20,-0.55);
\node[font=\footnotesize] at (1.93,-0.28) {$+$};
\draw[black!45,very thin] (2.20,0.00) rectangle (2.75,-0.55);
\node[font=\footnotesize] at (2.48,-0.28) {$+$};
\draw[black!45,very thin] (0.55,-0.55) rectangle (1.10,-1.10);
\node[font=\footnotesize] at (0.83,-0.83) {$+$};
\draw[black!45,very thin] (1.10,-0.55) rectangle (1.65,-1.10);
\node[font=\footnotesize] at (1.38,-0.83) {$+$};
\draw[black!45,very thin] (1.65,-0.55) rectangle (2.20,-1.10);
\node[font=\footnotesize] at (1.93,-0.83) {$+$};
\draw[black!45,very thin] (2.20,-0.55) rectangle (2.75,-1.10);
\node[font=\footnotesize] at (2.48,-0.83) {$+$};
\draw[black!45,very thin] (1.10,-1.10) rectangle (1.65,-1.65);
\node[font=\footnotesize] at (1.38,-1.38) {$+$};
\draw[black!45,very thin] (1.65,-1.10) rectangle (2.20,-1.65);
\node[font=\footnotesize] at (1.93,-1.38) {$+$};
\draw[black!45,very thin] (2.20,-1.10) rectangle (2.75,-1.65);
\node[font=\footnotesize] at (2.48,-1.38) {$+$};
\draw[black!45,very thin] (1.65,-1.65) rectangle (2.20,-2.20);
\node[font=\footnotesize] at (1.93,-1.93) {$+$};
\draw[black!45,very thin] (2.20,-1.65) rectangle (2.75,-2.20);
\node[font=\footnotesize] at (2.48,-1.93) {$+$};
\draw[black!45,very thin] (2.20,-2.20) rectangle (2.75,-2.75);
\node[font=\footnotesize] at (2.48,-2.48) {$+$};
\node[left,font=\scriptsize] at (0.00,-0.28) {$1$};
\node[left,font=\scriptsize] at (0.55,-0.83) {$2$};
\node[left,font=\scriptsize] at (1.10,-1.38) {$3$};
\node[left,font=\scriptsize] at (1.65,-1.93) {$4$};
\node[left,font=\scriptsize] at (2.20,-2.48) {$5$};
\node[above,font=\scriptsize] at (0.28,0) {$2$};
\node[above,font=\scriptsize] at (0.83,0) {$3$};
\node[above,font=\scriptsize] at (1.38,0) {$4$};
\node[above,font=\scriptsize] at (1.93,0) {$5$};
\node[above,font=\scriptsize] at (2.48,0) {$6$};
\node[below,font=\small] at (1.38,-2.80) {start};
\draw[black!45,very thin] (3.60,0.00) rectangle (4.15,-0.55);
\node[font=\footnotesize] at (3.88,-0.28) {$+$};
\draw[black!45,very thin] (4.15,0.00) rectangle (4.70,-0.55);
\node[font=\footnotesize] at (4.43,-0.28) {$+$};
\draw[black!45,very thin] (4.70,0.00) rectangle (5.25,-0.55);
\node[font=\footnotesize] at (4.98,-0.28) {$+$};
\draw[black!45,very thin] (5.25,0.00) rectangle (5.80,-0.55);
\node[font=\footnotesize] at (5.53,-0.28) {$+$};
\draw[black!45,very thin] (5.80,0.00) rectangle (6.35,-0.55);
\node[font=\footnotesize] at (6.08,-0.28) {$+$};
\draw[black!45,very thin] (4.15,-0.55) rectangle (4.70,-1.10);
\node[font=\footnotesize] at (4.43,-0.83) {$+$};
\draw[black!45,very thin] (4.70,-0.55) rectangle (5.25,-1.10);
\node[font=\footnotesize] at (4.98,-0.83) {$+$};
\draw[black!45,very thin] (5.25,-0.55) rectangle (5.80,-1.10);
\node[font=\footnotesize] at (5.53,-0.83) {$+$};
\draw[black!45,very thin] (5.80,-0.55) rectangle (6.35,-1.10);
\node[font=\footnotesize] at (6.08,-0.83) {$+$};
\draw[black!45,very thin] (4.70,-1.10) rectangle (5.25,-1.65);
\node[font=\footnotesize] at (4.98,-1.38) {$+$};
\draw[black!45,very thin] (5.25,-1.10) rectangle (5.80,-1.65);
\node[font=\footnotesize] at (5.53,-1.38) {$+$};
\draw[black!45,very thin] (5.80,-1.10) rectangle (6.35,-1.65);
\node[font=\footnotesize] at (6.08,-1.38) {$+$};
\draw[black!45,very thin] (5.25,-1.65) rectangle (5.80,-2.20);
\node[font=\footnotesize] at (5.53,-1.93) {$+$};
\draw[black!45,very thin] (5.80,-1.65) rectangle (6.35,-2.20);
\draw[black!45,very thin] (5.80,-2.20) rectangle (6.35,-2.75);
\node[font=\footnotesize] at (6.08,-2.48) {$-$};
\node[left,font=\scriptsize] at (3.60,-0.28) {$1$};
\node[left,font=\scriptsize] at (4.15,-0.83) {$2$};
\node[left,font=\scriptsize] at (4.70,-1.38) {$3$};
\node[left,font=\scriptsize] at (5.25,-1.93) {$4$};
\node[left,font=\scriptsize] at (5.80,-2.48) {$5$};
\node[above,font=\scriptsize] at (3.88,0) {$2$};
\node[above,font=\scriptsize] at (4.42,0) {$3$};
\node[above,font=\scriptsize] at (4.97,0) {$4$};
\node[above,font=\scriptsize] at (5.53,0) {$5$};
\node[above,font=\scriptsize] at (6.08,0) {$6$};
\node[below,font=\small] at (4.97,-2.80) {after $i=4$};
\draw[black!45,very thin] (7.20,0.00) rectangle (7.75,-0.55);
\node[font=\footnotesize] at (7.48,-0.28) {$+$};
\draw[black!45,very thin] (7.75,0.00) rectangle (8.30,-0.55);
\node[font=\footnotesize] at (8.03,-0.28) {$+$};
\draw[black!45,very thin] (8.30,0.00) rectangle (8.85,-0.55);
\node[font=\footnotesize] at (8.58,-0.28) {$+$};
\draw[black!45,very thin] (8.85,0.00) rectangle (9.40,-0.55);
\node[font=\footnotesize] at (9.12,-0.28) {$+$};
\draw[black!45,very thin] (9.40,0.00) rectangle (9.95,-0.55);
\node[font=\footnotesize] at (9.68,-0.28) {$+$};
\draw[black!45,very thin] (7.75,-0.55) rectangle (8.30,-1.10);
\node[font=\footnotesize] at (8.03,-0.83) {$+$};
\draw[black!45,very thin] (8.30,-0.55) rectangle (8.85,-1.10);
\node[font=\footnotesize] at (8.58,-0.83) {$+$};
\draw[black!45,very thin] (8.85,-0.55) rectangle (9.40,-1.10);
\node[font=\footnotesize] at (9.12,-0.83) {$+$};
\draw[black!45,very thin] (9.40,-0.55) rectangle (9.95,-1.10);
\node[font=\footnotesize] at (9.68,-0.83) {$+$};
\draw[black!45,very thin] (8.30,-1.10) rectangle (8.85,-1.65);
\node[font=\footnotesize] at (8.58,-1.38) {$+$};
\draw[black!45,very thin] (8.85,-1.10) rectangle (9.40,-1.65);
\draw[black!45,very thin] (9.40,-1.10) rectangle (9.95,-1.65);
\draw[black!45,very thin] (8.85,-1.65) rectangle (9.40,-2.20);
\node[font=\footnotesize] at (9.12,-1.93) {$-$};
\draw[black!45,very thin] (9.40,-1.65) rectangle (9.95,-2.20);
\node[font=\footnotesize] at (9.68,-1.93) {$-$};
\draw[black!45,very thin] (9.40,-2.20) rectangle (9.95,-2.75);
\node[font=\footnotesize] at (9.68,-2.48) {$-$};
\node[left,font=\scriptsize] at (7.20,-0.28) {$1$};
\node[left,font=\scriptsize] at (7.75,-0.83) {$2$};
\node[left,font=\scriptsize] at (8.30,-1.38) {$3$};
\node[left,font=\scriptsize] at (8.85,-1.93) {$4$};
\node[left,font=\scriptsize] at (9.40,-2.48) {$5$};
\node[above,font=\scriptsize] at (7.48,0) {$2$};
\node[above,font=\scriptsize] at (8.03,0) {$3$};
\node[above,font=\scriptsize] at (8.57,0) {$4$};
\node[above,font=\scriptsize] at (9.12,0) {$5$};
\node[above,font=\scriptsize] at (9.68,0) {$6$};
\node[below,font=\small] at (8.57,-2.80) {after $i=3$};
\draw[black!45,very thin] (10.80,0.00) rectangle (11.35,-0.55);
\node[font=\footnotesize] at (11.08,-0.28) {$+$};
\draw[black!45,very thin] (11.35,0.00) rectangle (11.90,-0.55);
\node[font=\footnotesize] at (11.63,-0.28) {$+$};
\draw[black!45,very thin] (11.90,0.00) rectangle (12.45,-0.55);
\node[font=\footnotesize] at (12.18,-0.28) {$+$};
\draw[black!45,very thin] (12.45,0.00) rectangle (13.00,-0.55);
\node[font=\footnotesize] at (12.73,-0.28) {$+$};
\draw[black!45,very thin] (13.00,0.00) rectangle (13.55,-0.55);
\node[font=\footnotesize] at (13.28,-0.28) {$+$};
\draw[black!45,very thin] (11.35,-0.55) rectangle (11.90,-1.10);
\node[font=\footnotesize] at (11.63,-0.83) {$+$};
\draw[black!45,very thin] (11.90,-0.55) rectangle (12.45,-1.10);
\node[font=\footnotesize] at (12.18,-0.83) {$+$};
\draw[black!45,very thin] (12.45,-0.55) rectangle (13.00,-1.10);
\node[font=\footnotesize] at (12.73,-0.83) {$+$};
\draw[black!45,very thin] (13.00,-0.55) rectangle (13.55,-1.10);
\draw[black!45,very thin] (11.90,-1.10) rectangle (12.45,-1.65);
\node[font=\footnotesize] at (12.18,-1.38) {$+$};
\draw[black!45,very thin] (12.45,-1.10) rectangle (13.00,-1.65);
\draw[black!45,very thin] (13.00,-1.10) rectangle (13.55,-1.65);
\node[font=\footnotesize] at (13.28,-1.38) {$-$};
\draw[black!45,very thin] (12.45,-1.65) rectangle (13.00,-2.20);
\node[font=\footnotesize] at (12.73,-1.93) {$-$};
\draw[black!45,very thin] (13.00,-1.65) rectangle (13.55,-2.20);
\node[font=\footnotesize] at (13.28,-1.93) {$-$};
\draw[black!45,very thin] (13.00,-2.20) rectangle (13.55,-2.75);
\node[font=\footnotesize] at (13.28,-2.48) {$-$};
\node[left,font=\scriptsize] at (10.80,-0.28) {$1$};
\node[left,font=\scriptsize] at (11.35,-0.83) {$2$};
\node[left,font=\scriptsize] at (11.90,-1.38) {$3$};
\node[left,font=\scriptsize] at (12.45,-1.93) {$4$};
\node[left,font=\scriptsize] at (13.00,-2.48) {$5$};
\node[above,font=\scriptsize] at (11.08,0) {$2$};
\node[above,font=\scriptsize] at (11.62,0) {$3$};
\node[above,font=\scriptsize] at (12.18,0) {$4$};
\node[above,font=\scriptsize] at (12.73,0) {$5$};
\node[above,font=\scriptsize] at (13.28,0) {$6$};
\node[below,font=\small] at (12.18,-2.80) {after $i=2$};
\end{tikzpicture}
\caption{Step~4 of the proof of
Proposition~\ref{fl:prop:uniform-b-nonzero} for $m=6$. The cell in
row $k$ and column $l$, $k<l$, contains the sign $+$ if the root
subgroup of $e_k+e_l$ belongs to the group and the sign $-$ if that of
$-e_k-e_l$ does. At the start all the signs are $+$, as for the
Siegel--Whittaker coefficient. For $i=4$ and $i=3$ the root
$e_{i+1}+e_{i+2}$ is removed first; each exchange then replaces the
sign $+$ of a cell $(i,j)$ by the sign $-$ in the cell $(i+1,j)$
below it. At the end the sign is $+$ for $k+l<8$ and $-$ for $k+l>8$,
and the cells with $k+l=8$ are empty: these are the roots of positive
degree for $D_{\rm SW}$.}
\label{rw:fig:siegel-exchange}
\end{figure}

\step{4}{from $(D_{\rm SW},f_{\rm SW})$ to the Siegel--Whittaker
coefficient} The group of positive degree for $D_{\rm SW}$
contains the roots $e_i+e_j$ with $i+j<m+2$ and $-e_i-e_j$ with
$i+j>m+2$, whereas the Siegel--Whittaker coefficient is along the
group of all positive roots. We pass from the second to the first;
Figure~\ref{rw:fig:siegel-exchange} shows the case $m=6$.
For $i=m-2,\ldots,2$ in decreasing order: if $i\ge n$, first
remove the root $e_{i+1}+e_{i+2}$, on which the character is
trivial; then, for $j=m,\ldots,\max(i+2,m+2-i)$ in decreasing
order, exchange
\[
 U_{e_i+e_j}\quad\hbox{for}\quad U_{-e_{i+1}-e_j}.
\]
At the step $(i,j)$ the positive roots $e_k+e_l$ present are those
with $k<i$, or $k=i$ and $l\le j$, or $k>i$ and $k+l<m+2$, and the
negative roots $-e_k-e_l$ present are those with $k\ge i+2$ and
$k+l>m+2$, or $k=i+1$ and $l>j$; in both lists $k<l$. Call these
sets $\mathsf P$ and $\mathsf N$. Together with the roots
$e_k-e_l$, $k<l$, of the upper triangular group of
$\operatorname{GL}_m$ they form a closed set of roots which
contains no pair of opposite roots, and therefore the product of
their root subgroups is a unipotent group. We check this directly.
Recall that
$j\ge\max(i+2,m+2-i)$.
\begin{itemize}
\item \emph{$\mathsf P$ is stable under lowering an index.} If
$e_k+e_l\in\mathsf P$ and one of the two indices is replaced by a
smaller one, the result is in $\mathsf P$. The only case which is
not immediate is that of $k,l>i$ with $k+l<m+2$ when the new index
is $i$; then the other index is at most $m-i<j$. This gives the
sums of a root $e_a-e_b$ with a root of $\mathsf P$.
\item \emph{$\mathsf N$ is stable under raising an index.} If
$-e_k-e_l\in\mathsf N$ and an index is replaced by a larger one,
the result is in $\mathsf N$: in the case $k=i+1$, $l>j$, raising
$k$ gives two indices which are at least $i+2$, with sum larger
than $m+2$ because $l>m+2-i$. This gives the sums of a root
$e_a-e_b$ with a root of $\mathsf N$.
\item \emph{A root of $\mathsf P$ plus a root of $\mathsf N$.} If
$e_a+e_b\in\mathsf P$ and $-e_b-e_c\in\mathsf N$ with $a\ne c$,
the sum is $e_a-e_c$, and we must show $a<c$. Both $b$ and $c$ are
at least $i+1$. If $a\le i$ there is nothing to prove. If $a>i$,
then $a+b<m+2$. When $b,c\ge i+2$ and $b+c>m+2$ we get
$c>m+2-b>a$. When $b=i+1$ and $c>j$ we get
$a<m+1-i\le j-1<c$. The case $c=i+1$, $b>j$ does not occur, since
it would give $a<m+2-b<i$.
\item \emph{No opposite roots.} A pair $\{k,l\}$ cannot give a
root of $\mathsf P$ and one of $\mathsf N$: for $k\ge i+2$ the
conditions $k+l<m+2$ and $k+l>m+2$ exclude each other, and for
$k=i+1$ the conditions $l<m+1-i$ and $l>j$ do.
\end{itemize}
The same verification applies with the root $e_i+e_j$ removed, so
the common subgroup of the two groups of an exchange is a group.
The only commutator on which the character is nontrivial is the
root $e_i-e_{i+1}$, with coefficient $\pm1$: it is the commutator
of the two exchanged root subgroups. The other sums of an
exchanged root with a present root which could be simple roots do
not occur, because $e_{i+1}+e_{j-1}\notin\mathsf P$, as
$i+j\ge m+2$, and because no root of $\mathsf N$ involves the
index $i$. Consider the root removed at the beginning of the step
for $i\ge n$. Among the positive roots which are sums and are
still present, $e_{i+1}+e_{i+2}$ is the only one with both indices
greater than $i$; lowering one of its indices gives a root which
is still present, and the removed root is not obtained by lowering
an index of a root which is kept. Among the negative roots which
are sums, none involves the index $i+1$, and with a root
$-e_{i+2}-e_l$ one obtains $e_{i+1}-e_l$ with $l\ge i+3$, on which
the character is trivial. So the root subgroup which is removed
normalizes the subgroup which is kept, and its character. The
coefficient before a removal is an
integral of the coefficient after it, so nonvanishing is
preserved, and each exchange is an equivalence by
Lemma~\ref{fl:lem:odd-exchange}. At the end the
roots are those of positive degree for $D_{\rm SW}$.

\step{5}{conclusion} If the Siegel--Whittaker coefficient is not
identically zero on $\mathcal V$, then by step~4 neither is the
coefficient for $(D_{\rm SW},f_{\rm SW})$, and conjugating by
$P_{t_*}\in G(F)$ neither is the coefficient for $(D,f_{t_*})$.
The latter is a Fourier coefficient, along the root subgroup of
$e_n-e_1$, of the coefficient on $\{\delta=0\}$ of step~2, which
is therefore not identically zero. By steps~2 and~1 the Whittaker
coefficient of the descent is not identically zero.
\end{proof}

\begin{remark}\label{rw:rem:odd-descent-computer}
Of the two values $t=0,-1$ exactly one gives an isometry in the
identity component of the orthogonal group; which one depends on
the parity of $n$. The argument works in characteristic two because
it uses the quadratic form and not only its bilinear form: the
latter does not see the component or the action of the short root
subgroup. The identities of step~3, the determinant of $P_t$ and
the dimensions of the intersections have been verified by computer
for $n\le5$. The sequences of exchanges in steps~1, 2 and~4 and in
Lemma~\ref{fl:lem:uniform-interleave}, and the statements of
Lemmas~\ref{rw:lem:jacquet-double-coset}
and~\ref{rw:lem:jacquet-intersection}, have been verified in
small rank by a program. At each exchange it checks the conditions
of Lemma~\ref{fl:lem:odd-exchange} on the sets of roots and on the
supports of the characters, in the form in which the program
encodes them. The same was done for Lemmas~\ref{fl:lem:even-period-to-generic}
and~\ref{fl:lem:descent-vanishing-and-period}.
\end{remark}

\section{Even orthogonal descent and its final Fourier coefficient}
\label{fl:sec:odd-symplectic}

For an even orthogonal target the descent depends on a vector $v$
in the last row of the unipotent radical, and it is the stabilizer
of a nondegenerate $v$ that has the right type. The
Siegel--Whittaker coefficient of the residue only gives a
coefficient in which the corresponding frequency is zero. The
problem of this section is to pass from frequency zero to a nonzero
frequency $c\in F^\times$. In odd characteristic this is done by a
Fourier--Jacobi argument (Lemma~\ref{fl:lem:even-jacobi-nonzero});
the argument in characteristic two is different and is given in
Section~\ref{fl:sec:char2-d}. In both cases the vector is found
over $F$ without control of its norm, and the vanishing of the
local Jacquet module in the nonsplit case
(Proposition~\ref{fl:prop:uniform-b-jacquet}) then shows that the
stabilizer is split. The result is
Proposition~\ref{fl:prop:even-generic-nonzero}.

The argument has the following shape. A family of Fourier
coefficients $\Lambda_c$, $c\in F$, is defined on a unipotent
subgroup $U_{\rm corr}$ of the source group. For $c\ne0$ it is
equivalent to the Whittaker coefficient of the descent with
endpoint of norm $c/2$
(Lemma~\ref{fl:lem:even-period-to-generic}); for $c=0$ it is
implied by the Siegel--Whittaker coefficient
(Lemma~\ref{fl:lem:descent-vanishing-and-period}). The group
$U_{\rm rad}$ of the parabolic subgroup with Levi subgroup
$\operatorname{GL}_2^{n-1}\times\operatorname{SO}_5$ is normalized
by a Jacobi group which preserves $\lambda_{\rm rad}$. After
integration over $(U_{\rm rad},\psi\lambda_{\rm rad})$ one has a
function on the Jacobi group, and the $\Lambda_c$ are its Fourier
coefficients. A function on the Jacobi group with a nonzero
coefficient at $c=0$
has a nonzero coefficient at some $c\ne0$.

\subsection{The residual representation attached to a parameter}
\label{fl:sec:even-residual}

Let $\sigma$ take values in $\operatorname{GSp}_{2n}(k)$ or
$\operatorname{GSO}_{2n}(k)$, with $n\ge2$, and suppose it is
continuous, finitely ramified, semisimple, elliptic modulo scalars
and strongly pure, with multiplier $\chi$ of finite order and
$\omega_\sigma=\operatorname{CFT}(\chi)$. The descent goes
\[
 \operatorname{GSpin}_{4n}\longrightarrow\operatorname{GSpin}_{2n+1},
 \qquad
 \operatorname{GSpin}_{4n+1}\longrightarrow\operatorname{GSpin}_{2n}
\]
in the two cases. By Proposition~\ref{fl:prop:prelim-block},
$\operatorname{Std}\sigma=\bigoplus_i\varrho_i$ with distinct
irreducible $\varrho_i$ of dimensions $m_i$, $\sum m_i=2n$, each
carrying a form of the same kind with multiplier $\chi$. In the
alternating case the $m_i$ are even and
$\det\varrho_i=\chi^{m_i/2}$; in the symmetric case odd dimensions,
including one, are allowed, and $(\det\varrho_i)^2=\chi^{m_i}$. By
L.~Lafforgue's theorem, and class field theory in dimension one,
there are unitary cuspidal representations $\Pi_i$ with parameters
$\varrho_i$; they satisfy
$\Pi_i^\vee\otimes\omega_\sigma\simeq\Pi_i$ and are tempered at
every place \cite[Theorem VI.10(i)]{LLa02}. The hypotheses of
Proposition~\ref{fl:lem:residual-analytic} hold, by the remark after
Lemma~\ref{fl:lem:prelim-pole}, and we obtain an irreducible
residual representation $\pi$ of the source group, on which the
connected centre acts through $\omega_\sigma$, with nonzero
Siegel--Whittaker coefficient.

At a place where everything is unramified, let the standard
eigenvalues of $\sigma$ be $a_j$ and $c/a_j$, $1\le j\le n$, with
$c=\chi(\operatorname{Frob}_v)$. The Satake parameter of $\pi_v$ on
the Siegel Levi subgroup $\operatorname{GL}_{2n}$ consists of all
these numbers shifted by $q_v^{-1/2}$. Replacing $c/a_j$ by its
partner under the Weyl group of the source, we can write it as the
pairs $(a_jq_v^{-1/2},a_jq_v^{1/2})$, so that $\pi_v$ is a
spherical subquotient of the representation
$I_{P'}(\boldsymbol\mu;\omega_\sigma)$ of
Proposition~\ref{fl:prop:uniform-b-jacquet} with
$\mu_j(\varpi)=a_j$. In type $B_{2n}$ the Weyl group contains all
the sign changes needed. In type $D_{2n}$ it contains only an even
number of them; one uses $P'_+$ if $n$ is even and $P'_-$ if $n$ is
odd, which accounts for the remaining sign. Since only spherical
subquotients are involved, this holds also when eigenvalues
coincide.

\subsection{A nonzero frequency}
\label{fl:sec:even-jacobi}

For the rest of this section assume $p\ne2$. Let $\mathsf H$ be the
Heisenberg group with coordinates $(x,y,z)$ and multiplication
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+(xy'-yx')/2),
\]
on which $\operatorname{SL}_2$ acts; its upper unipotent element
$n(b)$ acts by $(x,y,z)\mapsto(x,y-bx,z)$. We write $X,Y,Z$ for the
three coordinate subgroups. The subgroup generated by $Y$, $Z$ and
the $n(b)$ is abelian, and we consider its characters
$\psi(z+cb)$, $c\in F$.

\begin{lemma}[A nonzero frequency]
\label{fl:lem:even-jacobi-nonzero}
Let $\mathcal V$ be a space of automorphic functions on the Jacobi
group $\mathsf H\rtimes\operatorname{SL}_2$, stable under right
translation. If the Fourier coefficient for the character
$\psi(z)$, that is $c=0$, is not identically zero on $\mathcal V$,
then the coefficient for $\psi(z+cb)$ is not identically zero for
some $c\in F^\times$.
\end{lemma}
\begin{proof}
We pair with a theta series. This turns the coefficients into the
Fourier coefficients, along the upper unipotent subgroup, of a
genuine function on the metaplectic group, and a genuine function
cannot be invariant under both unipotent subgroups of
$\operatorname{SL}_2$.

\step{1}{unfolding} Let $\omega_\psi$ be the Schr\"odinger
representation,
\[
 \omega_\psi(x,y,z)\phi(t)=\psi(z+yt+xy/2)\phi(t+x),\qquad
 \omega_\psi(n(b))\phi(t)=\psi(bt^2/2)\phi(t).
\]
The functional $\phi\mapsto\sum_{\xi\in F}\phi(\xi)$ is invariant
under the rational points of the Jacobi group in its metaplectic
cover \cite[\S\S29,40--41, Proposition 5 and Theorem 6]{Weil64}.
For $f\in\mathcal V$ and a Schwartz function $\phi$, integrate $f$
against the theta series of $\omega_{\psi^{-1}}$ over
$[\mathsf H]$; the result is a genuine automorphic function $\Phi$
on the metaplectic group. Let $\mathcal F_cf$ be the coefficient
of $f$ for $\psi(z+cb)$. We claim that the Fourier coefficient of
$\Phi$ for the character $\psi(cb)$ of the upper unipotent
subgroup is
\[
 \int_{\mathbb A}\mathcal F_cf(X(x)g)
             (\omega_{\psi^{-1}}(g)\phi)(x)\,dx.
\]
Indeed, write the Heisenberg variable in the order $YZX$. The term
of the theta series with index $\xi$ has the phase
$\psi(-z-y\xi-b(\xi+x)^2/2)$; translating the variable by the
rational element $X(\xi)$ removes $\xi$ and combines the sum with
the integral over $[X]$ into an integral over $X(\mathbb A)$, and
the relation
\[
 X(x)n(b)=Y(bx)Z(bx^2/2)n(b)X(x)
\]
cancels the quadratic phase. All the quotients are compact, so
the manipulations are justified. Since the functions
$\omega_{\psi^{-1}}(g)\phi$ are arbitrary Schwartz functions of
$x$, the hypothesis $\mathcal F_0\ne0$ implies that $\Phi$ is not
identically zero for suitable $f$ and $\phi$, and it suffices to
show that some Fourier coefficient of some such $\Phi$ with
$c\ne0$ is nonzero.

\step{2}{a genuine function has a nonzero frequency} Suppose all
the coefficients with $c\ne0$ vanished, for all $f$ and $\phi$.
Then every $\Phi$ would be invariant under the upper unipotent
subgroup, and, conjugating by the rational Weyl element, under the
lower one. But the canonical lifts of these two subgroups to the
metaplectic group generate the kernel of the covering at a place
$v$: with $w(t)=n_+(t)n_-(-t^{-1})n_+(t)$ and $h(t)=w(t)w(-1)$ one
has $h(s)h(t)=(s,t)_vh(st)$
\cite[Theorem 5.3, Corollary 5.5(2), Lemma 5.1(iii), Theorem A.4]{Rao1993},
and the Hilbert symbol of a uniformizer and a nonsquare unit is
$-1$, because norms from the unramified quadratic extension have
even valuation. So $\Phi$ would be invariant under the nontrivial
element of the kernel, on which a genuine function changes sign,
and $\Phi$ would vanish.
\end{proof}

The Jacobi group occurs in the source group as follows. Consider a
quadratic space of dimension five with basis
$(e_1,e_2,u,f_2,f_1)$, where $B(e_i,f_j)=\delta_{ij}$ and
$B(u,u)=1$, and let
\[
 x_{e_i}(t)=1+tE_{i,0}-tE_{0,-i}-\tfrac12t^2E_{i,-i}
\]
be its short root subgroups, the index $0$ referring to $u$ and
$-i$ to $f_i$.

\begin{lemma}[The Jacobi group in $\operatorname{SO}_5$]
\label{rw:lem:jacobi-embedding}
The assignments
\[
 X(x)\mapsto x_{e_2}(-2x),\quad
 Y(y)\mapsto x_{e_1}(y),\quad
 Z(z)\mapsto x_{e_1+e_2}(-2z),\quad
 n(b)\mapsto x_{e_1-e_2}(b/2)
\]
extend to an embedding of the Jacobi group in
$\operatorname{SO}_5$, in which $\operatorname{SL}_2$ is the
subgroup $\operatorname{SL}(\langle e_1,e_2\rangle)$ of the Levi
subgroup $\operatorname{GL}_2$. It lifts to
$\operatorname{GSpin}_5$.
\end{lemma}
\begin{proof}
One computes
\[
 X(x)Y(y)Z(z-xy/2)=
 \begin{pmatrix}
 1&0&y&xy-2z&-y^2/2\\
 0&1&-2x&-2x^2&xy+2z\\
 0&0&1&2x&-y\\
 0&0&0&1&0\\
 0&0&0&0&1
 \end{pmatrix}.
\]
In the product of two such matrices the entry $(1,4)$ is
$xy-2z+x'y'-2z'+2yx'$, which is the entry attached to
$(x+x',y+y',z+z'+(xy'-yx')/2)$; the other entries are checked in
the same way. Conjugation by $1+(b/2)(E_{1,2}-E_{-2,-1})$ replaces
$y$ by $y-bx$, and conjugation by $1+2a(E_{2,1}-E_{-1,-2})$
replaces $x$ by $x-ay$; both fix $z$. The group
$\operatorname{SL}_2$ and the unipotent elements lift canonically
to the spin group.
\end{proof}

Now let $m=2n$ and consider the source group of type $B_m$, with
the notation of Section~\ref{fl:sec:orthogonal-descent}. Let
$U_{\rm rad}$ be the unipotent radical of the parabolic subgroup
with Levi subgroup
$\operatorname{GL}_2^{n-1}\times\operatorname{SO}_5$, the last
factor acting on the span of
$e_{m-1},e_m,u,f_m,f_{m-1}$, with the character
\[
 \lambda_{\rm rad}(g)=\sum_{i=1}^{m-2}g_{i,i+2},
\]
the sum of the traces of the $n-1$ blocks of size two that
describe $U_{\rm rad}$ modulo its commutator subgroup. An element
$(g,\ldots,g,h)$ of the Levi subgroup preserves this character if
$hj=jg$, where $j$ is the inclusion of
$\langle e_{m-1},e_m\rangle$ in the five-dimensional space. So the
Jacobi group of Lemma~\ref{rw:lem:jacobi-embedding}, with
$\operatorname{SL}_2$ embedded diagonally in all the blocks,
normalizes $U_{\rm rad}$ and preserves $\lambda_{\rm rad}$, and
acts on the coefficients of automorphic functions along
$(U_{\rm rad},\psi\lambda_{\rm rad})$.

\subsection{The coefficients \texorpdfstring{$\Lambda_c$}{Lambda-c}}

Let $U$ be the standard maximal unipotent subgroup of the source
group and $U_{\rm last}^0=\{g\in U:g_{m,0}=0\}$. Let
$U_{\rm corr}\subset U_{\rm last}^0$ be the subgroup on which the
entries $g_{1,2},g_{3,4},\ldots,g_{m-1,m}$ have a common value,
denoted $a$. In terms of the preceding paragraph,
\[
 U_{\rm corr}=U_{\rm rad}\rtimes(YZn),\qquad a=b/2 ,
\]
where $YZn$ is the abelian subgroup of the Jacobi group. For
$c\in F$ define on $U_{\rm corr}$
\begin{equation}\label{fl:eq:even-corrected-period}
 \Lambda_c(g)=\sum_{i=1}^{m-2}g_{i,i+2}
       -a\sum_{j=1}^{n-1}g_{2j,2j+1}
       +g_{m-1,-m}+\frac c2a.
\end{equation}
The first sum is not $\lambda_{\rm rad}$ of the component of $g$
in $U_{\rm rad}$: a block $C_i$ of $g$ is the corresponding block
of that component times
$\left(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\right)$, and
the trace of $C_i\left(\begin{smallmatrix}1&a\\0&1
\end{smallmatrix}\right)^{-1}$ is the trace of $C_i$ minus
$ag_{2i,2i+1}$. This is the second sum. The entry $g_{m-1,-m}$ is
$-2z$. Thus
\[
 \Lambda_c=\lambda_{\rm rad}-2z+cb/4 ,
\]
and $\psi\Lambda_c$ is the character $\lambda_{\rm rad}$ on
$U_{\rm rad}$ times the character of $YZn$ which, for the additive
character $\psi(-2\,\cdot)$, is the one with frequency $-c/8$ in
Lemma~\ref{fl:lem:even-jacobi-nonzero}.

The rest of this section passes between the coefficients along
five families of subgroups of $U_{\rm last}^0$.
Table~\ref{rw:tab:even-descent-route} lists these subgroups with
their characters, and then the order in which the coefficients are
reached in the proof of
Proposition~\ref{fl:prop:even-generic-nonzero}. The groups
$U_{{\rm Wh},c}$ and $U_{\rm alt}$ are defined in
Lemma~\ref{fl:lem:even-period-to-generic} and its proof, the groups
$U_{{\rm chain},r}$ in the proof of
Lemma~\ref{fl:lem:descent-vanishing-and-period}.
Figure~\ref{rw:fig:even-groups} shows three of them for $n=3$.

\begin{table}[tp]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
subgroup & defined in $U_{\rm last}^0$ by & character, composed with $\psi$\\
\midrule
$U_{{\rm chain},m-1}$ & no condition &
 $\lambda_{m-1}=\sum_{i<m}g_{i,i+1}$\\
$U_{{\rm chain},r}$, $r\le m-2$ & $g_{i,m}=0$ for $r<i<m$ &
 $\lambda_r=\sum_{i<r}g_{i,i+1}+g_{r,m}
   +\sum_{i=r+1}^{m-2}g_{i,i+1}+g_{m-1,-m}$\\
$U_{{\rm Wh},c}$ & $L_i=0$ for $n<i<m$ &
 $\lambda_{{\rm Wh},c}=\sum_{i<n}g_{i,i+1}+L_n
   +\sum_{i=n+1}^{m-2}g_{i,i+1}+g_{m-1,-m}$\\
$U_{\rm alt}$ & $g_{2j,2j+1}=0$ for $j<n$ &
 $\lambda_{{\rm alt},c}=\sum_{i=1}^{m-2}g_{i,i+2}
   +g_{m-1,-m}+\tfrac c2g_{m-1,m}$\\
$U_{\rm corr}$ & $g_{2j-1,2j}=a$ for $j\le n$ &
 $\Lambda_c=\sum_{i=1}^{m-2}g_{i,i+2}
   -a\sum_{j<n}g_{2j,2j+1}+g_{m-1,-m}+\tfrac c2a$\\
\bottomrule
\end{tabular}

\bigskip
\begin{tabular}{@{}rlcl>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
 & from & & to & by\\
\midrule
1 & Siegel--Whittaker coefficient & $\Rightarrow$ &
 $(U_{{\rm chain},m-1},\lambda_{m-1})$ &
 the first is the integral of the second over $U_{e_m}$
 (Lemma~\ref{fl:lem:descent-vanishing-and-period}, step~1)\\
2 & $(U_{{\rm chain},r},\lambda_r)$ & $\Rightarrow$ &
 $(U_{{\rm chain},r-1},\lambda_{r-1})$ &
 for $r=m-1,\ldots,n+1$: row separation, removal of
 $U_{e_r+e_m}$, exchange of $U_{e_r}$ for $U_{-e_m}$, conjugation
 by $w_r$
 (Lemma~\ref{fl:lem:descent-vanishing-and-period}, steps~2 and~3)\\
3 & $(U_{{\rm chain},n},\lambda_n)$ & $=$ &
 $(U_{{\rm Wh},0},\lambda_{{\rm Wh},0})$ & the definitions agree\\
4 & $(U_{{\rm Wh},0},\lambda_{{\rm Wh},0})$ & $\sim$ &
 $(U_{\rm alt},\lambda_{{\rm alt},0})$ &
 row separation, interleaving of the chains $e_1,\ldots,e_n$ and
 $e_{n+1},\ldots,e_{m-1}$, an isometry
 (Lemma~\ref{fl:lem:even-period-to-generic}, step~2)\\
5 & $(U_{\rm alt},\lambda_{{\rm alt},0})$ & $\sim$ &
 $(U_{\rm corr},\Lambda_0)$ &
 exchange of $\prod_{j<n}U_{e_{2j-1}-e_{2j}}$ for
 $\prod_{j<n}U_{e_{2j}-e_{2j+1}}$
 (Lemma~\ref{fl:lem:even-period-to-generic}, step~1)\\
6 & $(U_{\rm corr},\Lambda_0)$ & $\Rightarrow$ &
 $(U_{\rm corr},\Lambda_c)$, some $c\ne0$ &
 Fourier expansion on the Jacobi group, after integration over
 $(U_{\rm rad},\psi\lambda_{\rm rad})$
 (Lemma~\ref{fl:lem:even-jacobi-nonzero};
 Proposition~\ref{fl:prop:even-generic-nonzero}, step~1)\\
7 & $(U_{\rm corr},\Lambda_c)$ & $\sim$ &
 $(U_{{\rm Wh},c},\lambda_{{\rm Wh},c})$ &
 lines 5 and 4 for this $c$, through
 $(U_{\rm alt},\lambda_{{\rm alt},c})$\\
8 & $(U_{{\rm Wh},c},\lambda_{{\rm Wh},c})$ & $=$ &
 descent, then Whittaker &
 $U_{{\rm Wh},c}=U_{{\rm desc},n}\rtimes U_{H_c}$: the descent with
 $r=n$ and endpoint $-v_c$, then a Whittaker coefficient of $H_c$
 (Lemma~\ref{fl:lem:even-period-to-generic}, step~3)\\
\bottomrule
\end{tabular}
\caption{The coefficients of Section~\ref{fl:sec:odd-symplectic}, for
$m=2n$ and $p\ne2$. Above: the subgroups and their characters; here
$n\le r\le m-1$ and $c\in F$, $L_i=g_{i,m}+(c/2)g_{i,-m}$, and $a$
denotes the common value of the entries
$g_{1,2},g_{3,4},\ldots,g_{m-1,m}$. Below: the route from the
Siegel--Whittaker coefficient to the Whittaker coefficient of the
descent. The sign $\Rightarrow$ means that if the coefficient on the
left is not identically zero on the space of functions considered,
neither is the one on the right; $\sim$ is the relation of
Section~\ref{fl:sec:odd-tools}. The frequency $c$ changes only in
line~6. That $c$ is then a square, so that $H_c$ is split, is step~2
of the proof of Proposition~\ref{fl:prop:even-generic-nonzero}.}
\label{rw:tab:even-descent-route}
\end{table}

\begin{figure}[tp]
\centering
\begin{tikzpicture}
\draw[black!45,very thin] (0.00,0.00) rectangle (0.55,-0.55);
\draw[black!45,very thin] (0.55,0.00) rectangle (1.10,-0.55);
\draw[black!45,very thin] (1.10,0.00) rectangle (1.65,-0.55);
\draw[black!45,very thin] (1.65,0.00) rectangle (2.20,-0.55);
\draw[black!45,very thin] (2.20,0.00) rectangle (2.75,-0.55);
\draw[black!45,very thin] (2.75,0.00) rectangle (3.30,-0.55);
\draw[black!45,very thin] (0.55,-0.55) rectangle (1.10,-1.10);
\draw[black!45,very thin] (1.10,-0.55) rectangle (1.65,-1.10);
\draw[black!45,very thin] (1.65,-0.55) rectangle (2.20,-1.10);
\draw[black!45,very thin] (2.20,-0.55) rectangle (2.75,-1.10);
\draw[black!45,very thin] (2.75,-0.55) rectangle (3.30,-1.10);
\draw[black!45,very thin] (1.10,-1.10) rectangle (1.65,-1.65);
\draw[black!45,very thin] (1.65,-1.10) rectangle (2.20,-1.65);
\draw[black!45,very thin] (2.20,-1.10) rectangle (2.75,-1.65);
\draw[black!45,very thin] (2.75,-1.10) rectangle (3.30,-1.65);
\draw[black!45,very thin] (1.65,-1.65) rectangle (2.20,-2.20);
\fill[black!14] (2.20,-1.65) rectangle (2.75,-2.20);
\draw[black!45,very thin] (2.20,-1.65) rectangle (2.75,-2.20);
\fill[black!14] (2.75,-1.65) rectangle (3.30,-2.20);
\draw[black!45,very thin] (2.75,-1.65) rectangle (3.30,-2.20);
\fill[black!14] (2.20,-2.20) rectangle (2.75,-2.75);
\draw[black!45,very thin] (2.20,-2.20) rectangle (2.75,-2.75);
\fill[black!14] (2.75,-2.20) rectangle (3.30,-2.75);
\draw[black!45,very thin] (2.75,-2.20) rectangle (3.30,-2.75);
\draw[line width=1.1pt] (2.37,-2.10) -- (3.13,-2.10);
\draw[line width=1.1pt] (2.37,-2.65) -- (3.13,-2.65);
\node[font=\scriptsize,inner sep=0pt] at (0.28,-0.28) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (0.83,-0.83) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (2.48,-1.38) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (3.02,-1.38) {$\frac c2$};
\node[font=\scriptsize,inner sep=0pt] at (1.93,-1.93) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (3.02,-2.43) {$\bullet$};
\node[left,font=\scriptsize] at (0.00,-0.28) {$e_{1}$};
\node[left,font=\scriptsize] at (0.55,-0.83) {$e_{2}$};
\node[left,font=\scriptsize] at (1.10,-1.38) {$e_{3}$};
\node[left,font=\scriptsize] at (1.65,-1.93) {$e_{4}$};
\node[left,font=\scriptsize] at (2.20,-2.48) {$e_{5}$};
\node[above,font=\scriptsize] at (0.28,0) {$e_{2}$};
\node[above,font=\scriptsize] at (0.83,0) {$e_{3}$};
\node[above,font=\scriptsize] at (1.38,0) {$e_{4}$};
\node[above,font=\scriptsize] at (1.93,0) {$e_{5}$};
\node[above,font=\scriptsize] at (2.48,0) {$e_{6}$};
\node[above,font=\scriptsize] at (3.03,0) {$f_{6}$};
\node[below,font=\small] at (1.65,-2.80) {$U_{{\rm Wh},c}$, $\lambda_{{\rm Wh},c}$};
\draw[black!45,very thin] (4.80,0.00) rectangle (5.35,-0.55);
\draw[black!45,very thin] (5.35,0.00) rectangle (5.90,-0.55);
\draw[black!45,very thin] (5.90,0.00) rectangle (6.45,-0.55);
\draw[black!45,very thin] (6.45,0.00) rectangle (7.00,-0.55);
\draw[black!45,very thin] (7.00,0.00) rectangle (7.55,-0.55);
\draw[black!45,very thin] (7.55,0.00) rectangle (8.10,-0.55);
\fill[black!14] (5.35,-0.55) rectangle (5.90,-1.10);
\draw[black!45,very thin] (5.35,-0.55) rectangle (5.90,-1.10);
\draw[black!45,very thin] (5.90,-0.55) rectangle (6.45,-1.10);
\draw[black!45,very thin] (6.45,-0.55) rectangle (7.00,-1.10);
\draw[black!45,very thin] (7.00,-0.55) rectangle (7.55,-1.10);
\draw[black!45,very thin] (7.55,-0.55) rectangle (8.10,-1.10);
\draw[black!45,very thin] (5.90,-1.10) rectangle (6.45,-1.65);
\draw[black!45,very thin] (6.45,-1.10) rectangle (7.00,-1.65);
\draw[black!45,very thin] (7.00,-1.10) rectangle (7.55,-1.65);
\draw[black!45,very thin] (7.55,-1.10) rectangle (8.10,-1.65);
\fill[black!14] (6.45,-1.65) rectangle (7.00,-2.20);
\draw[black!45,very thin] (6.45,-1.65) rectangle (7.00,-2.20);
\draw[black!45,very thin] (7.00,-1.65) rectangle (7.55,-2.20);
\draw[black!45,very thin] (7.55,-1.65) rectangle (8.10,-2.20);
\draw[black!45,very thin] (7.00,-2.20) rectangle (7.55,-2.75);
\draw[black!45,very thin] (7.55,-2.20) rectangle (8.10,-2.75);
\node[font=\scriptsize] at (5.62,-0.83) {$0$};
\node[font=\scriptsize] at (6.73,-1.93) {$0$};
\node[font=\scriptsize,inner sep=0pt] at (5.62,-0.28) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (6.18,-0.83) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (6.73,-1.38) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (7.28,-1.93) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (7.28,-2.48) {$\frac c2$};
\node[font=\scriptsize,inner sep=0pt] at (7.83,-2.48) {$\bullet$};
\node[left,font=\scriptsize] at (4.80,-0.28) {$e_{1}$};
\node[left,font=\scriptsize] at (5.35,-0.83) {$e_{2}$};
\node[left,font=\scriptsize] at (5.90,-1.38) {$e_{3}$};
\node[left,font=\scriptsize] at (6.45,-1.93) {$e_{4}$};
\node[left,font=\scriptsize] at (7.00,-2.48) {$e_{5}$};
\node[above,font=\scriptsize] at (5.08,0) {$e_{2}$};
\node[above,font=\scriptsize] at (5.62,0) {$e_{3}$};
\node[above,font=\scriptsize] at (6.17,0) {$e_{4}$};
\node[above,font=\scriptsize] at (6.72,0) {$e_{5}$};
\node[above,font=\scriptsize] at (7.28,0) {$e_{6}$};
\node[above,font=\scriptsize] at (7.83,0) {$f_{6}$};
\node[below,font=\small] at (6.45,-2.80) {$U_{\rm alt}$, $\lambda_{{\rm alt},c}$};
\fill[black!14] (9.60,0.00) rectangle (10.15,-0.55);
\draw[black!45,very thin] (9.60,0.00) rectangle (10.15,-0.55);
\draw[black!45,very thin] (10.15,0.00) rectangle (10.70,-0.55);
\draw[black!45,very thin] (10.70,0.00) rectangle (11.25,-0.55);
\draw[black!45,very thin] (11.25,0.00) rectangle (11.80,-0.55);
\draw[black!45,very thin] (11.80,0.00) rectangle (12.35,-0.55);
\draw[black!45,very thin] (12.35,0.00) rectangle (12.90,-0.55);
\draw[black!45,very thin] (10.15,-0.55) rectangle (10.70,-1.10);
\draw[black!45,very thin] (10.70,-0.55) rectangle (11.25,-1.10);
\draw[black!45,very thin] (11.25,-0.55) rectangle (11.80,-1.10);
\draw[black!45,very thin] (11.80,-0.55) rectangle (12.35,-1.10);
\draw[black!45,very thin] (12.35,-0.55) rectangle (12.90,-1.10);
\fill[black!14] (10.70,-1.10) rectangle (11.25,-1.65);
\draw[black!45,very thin] (10.70,-1.10) rectangle (11.25,-1.65);
\draw[black!45,very thin] (11.25,-1.10) rectangle (11.80,-1.65);
\draw[black!45,very thin] (11.80,-1.10) rectangle (12.35,-1.65);
\draw[black!45,very thin] (12.35,-1.10) rectangle (12.90,-1.65);
\draw[black!45,very thin] (11.25,-1.65) rectangle (11.80,-2.20);
\draw[black!45,very thin] (11.80,-1.65) rectangle (12.35,-2.20);
\draw[black!45,very thin] (12.35,-1.65) rectangle (12.90,-2.20);
\fill[black!14] (11.80,-2.20) rectangle (12.35,-2.75);
\draw[black!45,very thin] (11.80,-2.20) rectangle (12.35,-2.75);
\draw[black!45,very thin] (12.35,-2.20) rectangle (12.90,-2.75);
\node[font=\scriptsize] at (9.88,-0.28) {$a$};
\node[font=\scriptsize] at (10.97,-1.38) {$a$};
\node[font=\scriptsize] at (12.08,-2.48) {$a$};
\node[font=\scriptsize,inner sep=0pt] at (10.43,-0.28) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (10.43,-0.83) {$-a$};
\node[font=\scriptsize,inner sep=0pt] at (10.97,-0.83) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (11.53,-1.38) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (11.53,-1.93) {$-a$};
\node[font=\scriptsize,inner sep=0pt] at (12.08,-1.93) {$\bullet$};
\node[font=\scriptsize,inner sep=0pt] at (12.62,-2.48) {$\bullet$};
\node[left,font=\scriptsize] at (9.60,-0.28) {$e_{1}$};
\node[left,font=\scriptsize] at (10.15,-0.83) {$e_{2}$};
\node[left,font=\scriptsize] at (10.70,-1.38) {$e_{3}$};
\node[left,font=\scriptsize] at (11.25,-1.93) {$e_{4}$};
\node[left,font=\scriptsize] at (11.80,-2.48) {$e_{5}$};
\node[above,font=\scriptsize] at (9.88,0) {$e_{2}$};
\node[above,font=\scriptsize] at (10.42,0) {$e_{3}$};
\node[above,font=\scriptsize] at (10.97,0) {$e_{4}$};
\node[above,font=\scriptsize] at (11.53,0) {$e_{5}$};
\node[above,font=\scriptsize] at (12.07,0) {$e_{6}$};
\node[above,font=\scriptsize] at (12.62,0) {$f_{6}$};
\node[below,font=\small] at (11.25,-2.80) {$U_{\rm corr}$, $\Lambda_c$};
\end{tikzpicture}
\caption{Three of the subgroups of $U_{\rm last}^0$ of
Table~\ref{rw:tab:even-descent-route}, with their characters, for
$n=3$ and $m=6$. The cells are the entries $g_{i,j}$ in the rows of
$e_1,\ldots,e_5$ and the columns of $e_2,\ldots,e_6$ and $f_6$; the
remaining root subgroups of $U_{\rm last}^0$ belong to the three
groups, and the characters are trivial on them. A shaded cell is an entry subject to a condition: it
vanishes, or it has the common value $a$, or it is one of two entries
joined by a bar, which satisfy $L_i=0$. The symbol in a cell is the
coefficient of that entry in the character, a dot standing for $1$;
the character $\Lambda_c$ contains in addition the term
$\tfrac c2a$. In $U_{{\rm Wh},c}$ the character follows the two chains
$e_1,e_2,e_3$ and $e_4,e_5$. Row separation, interleaving and the
isometry of step~2 of the proof of
Lemma~\ref{fl:lem:even-period-to-generic}, which sends
$e_1,e_2,e_3$ to $e_1,e_3,e_5$ and $e_4,e_5$ to $e_2,e_4$ and
exchanges $e_6$ and $f_6$, carry it to the second diagonal of
$U_{\rm alt}$.}
\label{rw:fig:even-groups}
\end{figure}

\begin{lemma}[The coefficient $\Lambda_c$ and the descent]
\label{fl:lem:even-period-to-generic}
For $c\in F$ put $L_i=g_{i,m}+(c/2)g_{i,-m}$, let
$U_{{\rm Wh},c}\subset U_{\rm last}^0$ be defined by $L_i=0$ for
$n<i<m$, and let
\[
 \lambda_{{\rm Wh},c}=\sum_{i<n}g_{i,i+1}+L_n
                  +\sum_{i=n+1}^{m-2}g_{i,i+1}+g_{m-1,-m}
\]
on $U_{{\rm Wh},c}$. Then
$(U_{{\rm Wh},c},\psi\lambda_{{\rm Wh},c})\sim
(U_{\rm corr},\psi\Lambda_c)$.
For $c\ne0$ the coefficient along
$(U_{{\rm Wh},c},\psi\lambda_{{\rm Wh},c})$ is the descent of
Section~\ref{fl:sec:orthogonal-descent}, in the second
configuration with $r=n$ and endpoint $-v_c$, where
$v_c=e_m+(c/2)f_m$, followed
by a Whittaker coefficient of its stabilizer.
\end{lemma}
\begin{proof}
Both coefficients are compared with a third. Let
$U_{\rm alt}\subset U_{\rm last}^0$ be defined by the vanishing of
the entries $g_{2j,2j+1}$, with the character
$\psi\lambda_{{\rm alt},c}$, where
\[
 \lambda_{{\rm alt},c}(g)
   =\sum_{i=1}^{m-2}g_{i,i+2}+g_{m-1,-m}+(c/2)g_{m-1,m}.
\]

\step{1}{$U_{\rm corr}\sim U_{\rm alt}$} The two groups contain
$U_{\rm corr}\cap U_{\rm alt}$, and are obtained from it by adding
$\prod_{j<n}U_{e_{2j}-e_{2j+1}}$, respectively
$\prod_{j<n}U_{e_{2j-1}-e_{2j}}$. Conjugation by $U_{e_{2j}-e_{2j+1}}$ changes two
neighbouring entries on the second superdiagonal by opposite
multiples of $a$, which cancel in
\eqref{fl:eq:even-corrected-period}; conjugation by a root
subgroup $U_{e_{2j-1}-e_{2j}}$ preserves the character of
$U_{\rm alt}$ because the entries $g_{2j,2j+1}$ vanish there. The
commutator pairing, in coordinates $s_j$ on the first group and
$t_j$ on the second, with $t_n=0$, is
$\sum_{j<n}(t_j-t_{j+1})s_j$, a perfect pairing. So
Lemma~\ref{fl:lem:odd-exchange} applies.

\step{2}{$U_{{\rm Wh},c}\sim U_{\rm alt}$} By
Lemma~\ref{fl:lem:uniform-row-separation} with $r=n$ and $b=c/2$
the conditions $L_i=0$ can be replaced by $g_{n,j}=0$ for
$n<j<m$. Then apply Lemma~\ref{fl:lem:uniform-interleave} to the
chains $A_i=e_i$, $i\le n$, and $B_j=e_{n+j}$, $j<n$, with $d=1$.
The auxiliary subgroup is the unipotent radical of the parabolic
subgroup with Levi subgroup
$\operatorname{GL}_{m-1}\times\operatorname{SO}_3$; the character
on it only involves the rows of $A_n$ and $B_{n-1}$, paired with
$e_m+(c/2)f_m$ and with $f_m$, and the commutators that occur in
the exchanges lie in other rows. The isometry over $F$
\[
 A_i\mapsto e_{2i-1},\quad B_j\mapsto e_{2j},\quad
 e_m\leftrightarrow f_m,\quad u\mapsto-u ,
\]
of determinant one, carries the resulting group and character to
$U_{\rm alt}$ and $\psi\lambda_{{\rm alt},c}$.

\step{3}{the case $c\ne0$} The equations $L_i=0$ say that the rows
$n<i<m$ are orthogonal to $v_c$, so that
$U_{{\rm Wh},c}=U_{{\rm desc},n}\rtimes U_{H_c}$, where
$U_{{\rm desc},n}$ is the descent radical with $r=n$ and $U_{H_c}$
is a maximal unipotent subgroup of
$H_c=\operatorname{GSpin}(v_c^\perp)$, the orthogonal complement
being taken in the space spanned by the last $n$ hyperbolic pairs
and $u$. In the convention $n(y)f_i\equiv f_i+y\bmod Fe_i$
of \eqref{rw:eq:descent-roots} and the following formulas,
$g_{i,m}=-B(y,e_m)$ and $g_{i,-m}=-B(y,f_m)$. Thus $L_n$ is the
pairing with $-v_c$, and $\psi\lambda_{{\rm Wh},c}$ restricts to
$\psi_{\rm desc}$ with endpoint $-v_c$. Its restriction to
$U_{H_c}$ has coefficient one on the simple roots $e_i-e_{i+1}$,
$n<i<m-1$. The last term $g_{m-1,-m}$ pairs the last row with
$-f_m$, whose component in $v_c^\perp$ is
$z_c=-f_m+c^{-1}v_c$. This vector is orthogonal to
the other basis vectors of $v_c^\perp$ and $B(z_c,z_c)=-c^{-1}$;
over a field where $H_c$ splits, it has nonzero components along
both of the last two simple root vectors. So the character is a
nondegenerate character of the maximal unipotent subgroup of the
quasi-split group $H_c$.
\end{proof}

\begin{lemma}[From the Siegel--Whittaker coefficient to frequency zero]
\label{fl:lem:descent-vanishing-and-period}
Let $\mathcal V$ be a space of automorphic functions on
$\operatorname{GSpin}_{4n+1}$, stable under right translation. If
the Siegel--Whittaker coefficient is not identically zero on
$\mathcal V$, neither is the coefficient along
$(U_{\rm corr},\psi\Lambda_0)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{fl:lem:even-period-to-generic} with $c=0$ it
suffices to treat the coefficient along
$(U_{{\rm Wh},0},\psi\lambda_{{\rm Wh},0})$. We reach it through a
chain of
coefficients indexed by $r=m-1,m-2,\ldots,n$, each implied by the
preceding one.

\step{1}{the chain} For $n\le r\le m-2$ let
$U_{{\rm chain},r}\subset U_{\rm last}^0$ be defined by
$g_{i,m}=0$ for $r<i<m$, with the character
\[
 \lambda_r=\sum_{i<r}g_{i,i+1}+g_{r,m}
                   +\sum_{i=r+1}^{m-2}g_{i,i+1}+g_{m-1,-m}.
\]
For $r=m-1$ let $U_{{\rm chain},m-1}=U_{\rm last}^0$ and
$\lambda_{m-1}=\sum_{i<m}g_{i,i+1}$. For $r=n$ this is
$(U_{{\rm Wh},0},\lambda_{{\rm Wh},0})$. The Siegel--Whittaker
coefficient is
the integral of the coefficient for $r=m-1$ over the root subgroup
$U_{e_m}$, so the latter is not identically zero.

\step{2}{from $r$ to $r-1$: an exchange} Let $n<r\le m-1$. By
Lemma~\ref{fl:lem:uniform-row-separation} with $b=0$ we may
replace the conditions $g_{i,m}=0$ by $g_{r,j}=0$ for $r<j<m$.
Remove the root subgroup $U_{e_r+e_m}$, on which the character is
trivial; this preserves nonvanishing. What remains is
$U_{{\rm com},r}\rtimes Z_r$ with $Z_r=U_{e_r}$, where
$U_{{\rm com},r}$ is the group with roots
\[
 \Phi^+\setminus\{e_m,\ e_r,\ e_r+e_m,\ e_r-e_j\ (r<j<m)\}.
\]
Let $Y_r=U_{-e_m}$, with
\[
 x_{-e_m}(s)=1+s(E_{f_m,u}-E_{u,e_m})-\tfrac12s^2E_{f_m,e_m}.
\]
We exchange $Z_r$ for $Y_r$ by Lemma~\ref{fl:lem:odd-exchange}.
Both normalize $U_{{\rm com},r}$ and preserve its character:
conjugation by $Y_r$ produces from $e_i+e_m$ the roots $e_i$ and
$e_i-e_m$, and from $e_i$ the root $e_i-e_m$, with $i\ne r$;
conjugation by $Z_r$ produces from $e_i-e_r$ the roots $e_i$ and
$e_i+e_r$, and from $e_i$ the root $e_i+e_r$. All of these belong
to $U_{{\rm com},r}$ and the character is trivial on them; the
root $e_{m-1}+e_m$, on which it is not trivial, does not occur
because $r<m$. Finally
\[
 [x_{-e_m}(s),x_{e_r}(t)]=x_{e_r-e_m}(st),
\]
as one checks in the five-dimensional space with basis
$(e_r,e_m,u,f_m,f_r)$, and the character on $U_{e_r-e_m}$ is
$\psi$. So the pairing is perfect.

\step{3}{from $r$ to $r-1$: a conjugation} Let $w_r$ be the
isometry which fixes the first $r-1$ hyperbolic pairs, sends
$(e_i,f_i)$ to $(-e_{i+1},-f_{i+1})$ for $r\le i\le m-2$, sends
$(e_{m-1},f_{m-1})$ to $(-f_m,-e_m)$ and $(e_m,f_m)$ to
$(e_r,f_r)$, and sends $u$ to $-u$. It has determinant one, the
exchange of $e$ and $f$ in one pair being compensated by the sign
on $u$. For $i\le m-2$ put $i'=i$ if $i<r$ and $i'=i+1$
otherwise. The roots supported on the indices at most $m-2$ are
mapped to all the positive roots which involve neither $r$ nor
$m$. The roots $e_i\pm e_{m-1}$ are mapped to $e_{i'}\mp e_m$, and
$e_{m-1}$ to $-e_m$. The sums $e_i+e_m$ with $i\le m-2$ are mapped
to the sums which involve $e_r$ and not $e_m$, and
$e_{m-1}+e_m$ to $e_r-e_m$. The differences $e_i-e_m$ which are
allowed, those with $i<r$, are mapped to $e_i-e_r$. Altogether
these are the roots of $U_{{\rm com},r}$ and $-e_m$, so
\[
 w_rU_{{\rm chain},r-1}w_r^{-1}=U_{{\rm com},r}Y_r,
\]
and on the roots where $\lambda_{r-1}$ is nontrivial it acts as
follows, for $r\le m-2$:
\[
\begin{array}{c|c}
\text{root}&\text{image}\\ \hline
e_i-e_{i+1}\ (i<r-1)&e_i-e_{i+1}\\
e_{r-1}-e_m&e_{r-1}-e_r\\
e_i-e_{i+1}\ (r\le i\le m-3)&e_{i+1}-e_{i+2}\\
e_{m-2}-e_{m-1}&e_{m-1}+e_m\\
e_{m-1}+e_m&e_r-e_m.
\end{array}
\]
The coefficient is $+1$ in each row: in a root $e_i-e_j$ the two
signs cancel, and in the last two rows the exchange of $e_m$ and
$f_m$ turns the sign of $E_{e_i+e_j}$ into that of
$E_{e_i-e_j}$. For $r=m-1$ the last two rows are replaced by
$e_{m-2}-e_{m-1}$ and $e_{m-1}-e_m$. So conjugation by
$w_r\in G(F)$ carries the coefficient for $r-1$ to the coefficient
obtained in step~2.
\end{proof}

\subsection{Nonvanishing}

\begin{proposition}[Nonvanishing of the even orthogonal descent, $p\ne2$]
\label{fl:prop:even-generic-nonzero}
Assume $p\ne2$. The descent of the residual representation of
Section~\ref{fl:sec:even-residual} on $\operatorname{GSpin}_{4n+1}$
to the split group $\operatorname{GSpin}_{2n}$ is nonzero and has a
nonzero Whittaker coefficient.
\end{proposition}
\begin{proof}
\step{1}{a nonzero descent for some $c$} The residual
representation has a nonzero Siegel--Whittaker coefficient. By
Lemma~\ref{fl:lem:descent-vanishing-and-period} the coefficient
$\Lambda_0$ is not identically zero on it. The coefficients
$\Lambda_c$ are the Fourier coefficients, for the characters of
Lemma~\ref{fl:lem:even-jacobi-nonzero}, of the functions on the
Jacobi group obtained by integrating over
$(U_{\rm rad},\psi\lambda_{\rm rad})$. So $\Lambda_c$ is not
identically zero for some $c\in F^\times$, and by
Lemma~\ref{fl:lem:even-period-to-generic} the descent with
endpoint $-v_c$ has a nonzero Whittaker coefficient on $H_c$. The
conjugations by isometries used in these lemmas lift to elements
of $\operatorname{GSpin}(F)$, because $H^1(F,\Gm)=0$, and two
lifts differ by a rational point of the centre, which acts
trivially on automorphic functions; so all the coefficients are
coefficients of $\pi$.

\step{2}{$c$ is a square} By Witt cancellation the space
$v_c^\perp$ is split if and only if $Q(v_c)/Q(u)$ is a square;
since $Q(v_c)=c/2$ and $Q(u)=1/2$, this means that $c$ is a
square. If it were not, by Chebotarev there would be a place $v$ where
$\pi$ and $\psi$ are unramified and $H_c$ is not split. There
$\pi_v$ is a subquotient of the representation $I_{P'}$ of
Section~\ref{fl:sec:even-residual}, and its twisted Jacquet module
vanishes by Proposition~\ref{fl:prop:uniform-b-jacquet} and
exactness. On the other hand a nonzero descent gives a nonzero
functional on this Jacquet module. Translate a vector with nonzero
descent on the right so that the integral which defines its
descent is not zero at the identity; write it as a sum of pure
tensors, one of which has a nonzero integral; fix the components
of this tensor at the places other than $v$, and let the component
at $v$ vary. By a change of variable in the adelic integral the
functional obtained is equivariant for $U_{{\rm desc},n}(F_v)$ and
$\psi_{{\rm desc},v}$, so it factors through the Jacquet module,
which is zero. This contradiction shows that $H_c$ is split. By
Witt's theorem and a suitable element of
the torus the endpoint $-v_c$ and the character are conjugate over
$F$ to the split datum.
\end{proof}

\begin{remark}
The Fourier--Jacobi argument only shows that some frequency
$c\ne0$ occurs. That the stabilizer is split follows from the
unramified local components together with the global nonvanishing.
Because these two steps are separate, the first can be replaced by
another argument in characteristic two without changing the
second. The identities of Lemma~\ref{rw:lem:jacobi-embedding} and
the commutator in step~2 of the proof of
Lemma~\ref{fl:lem:descent-vanishing-and-period} have been verified
by computer.
\end{remark}

\section{Even orthogonal descent in characteristic two}
\label{fl:sec:char2-d}

Section~\ref{fl:sec:odd-symplectic} produced, in odd characteristic,
a nonzero generic descent from $\operatorname{GSpin}_{4n+1}$ to
split $\operatorname{GSpin}_{2n}$. The step that fails in
characteristic two is the Fourier--Jacobi argument: it moves a
Fourier coefficient from frequency zero to a nonzero frequency on
the unipotent subgroup of the $\operatorname{SL}_2$ in the Jacobi
group, a long root group, and it uses a quadratic exponent divided
by two. This
section gives a replacement. Its result is
Proposition~\ref{fl:prop:char2-direct-generic} together with
Corollary~\ref{fl:cor:char2-descent-split}; the realization
theorems for orthogonal groups, in all characteristics, are then
deduced in Section~\ref{rw:sec:orthogonal-realization}.

Throughout this section $p=2$. The argument has three parts.
\begin{enumerate}
\item In characteristic two the short root element contains a
square, and the commutator that should move the frequency has
character $\psi(sa^2)$ instead of $\psi(sa)$. The map
$a\mapsto a^2$ is not surjective on $F$, so this looks weaker. But
$a\mapsto\psi(sa^2)$ is an additive character of $a$, and the
Cartier operator computes it: it equals $\psi(C_\psi(s)a)$ for an
explicit additive map $C_\psi:F\to F$ that is surjective. This
allows us to prescribe the frequency
(Lemmas~\ref{fl:lem:cartier-character-formula}
and~\ref{fl:lem:char2-cartier}).
\item Iterating this along the rows of the unipotent radical moves
the Siegel--Whittaker coefficient of the residual representation
to a coefficient with a prescribed short-root frequency
(Lemma~\ref{fl:lem:char2-row-iteration}).
\item A second Fourier expansion then produces a descent whose
target is the special orthogonal group of a quadratic space
containing a plane $x^2+xy+c_0^2y^2$. Here the frequency $c_0$
cannot be prescribed, and the plane may a priori be anisotropic.
The local Jacquet module of
Proposition~\ref{fl:prop:uniform-b-jacquet} vanishes for an
anisotropic plane, which forces the Arf invariant of the plane to
be trivial (Proposition~\ref{fl:prop:char2-direct-generic} and
Corollary~\ref{fl:cor:char2-descent-split}).
\end{enumerate}
The matrix identities of this section and its statements about
sets of roots were also checked by computer, in small rank. These
checks are not part of the proofs; Appendix~\ref{rw:app:computer}
lists them, with the programs and the ranges covered.

\subsection{Conventions in characteristic two}

We use the quadratic space with basis
$e_1,\ldots,e_m,u,f_m,\ldots,f_1$ and form
\[
 Q\Bigl(zu+\sum_i(x_ie_i+y_if_i)\Bigr)=z^2+\sum_ix_iy_i .
\]
Its polar form $B$ has radical spanned by $u$. As before, $E_{a,b}$
denotes the matrix sending the basis vector $b$ to $a$ and the
other basis vectors to zero. The short root elements and their
coordinates are
\[
 x_{e_i}(a)=1+aE_{u,f_i}+a^2E_{e_i,f_i},\qquad
 x_{-e_i}(a)=1+aE_{u,e_i}+a^2E_{f_i,e_i},\qquad
 c_i(g)=g_{u,f_i}.
\]
The root $e_i$ has coroot $2e_i^*$ in the special orthogonal group
and $2e_i^*-e_0^*$ in $\operatorname{GSpin}$; the quadratic entry
$a^2$ does not affect this. The map $a\mapsto x_{e_i}(a)$ is a
homomorphism, and the short root groups of two different
hyperbolic pairs commute, because $B(u,u)=0$.

Fix a separating element $t\in F$, so that $dt$ is a basis of
$\Omega^1_{F/\mathbb F_q}$, and write the nontrivial additive
character $\psi$ of $F\backslash\mathbb A_F$ as
$\psi=\psi_{\eta\,dt}$ with $\eta\in F^\times$:
\[
 \psi(a)=\prod_v\psi_v(a_v),\qquad
 \psi_v(a)=(-1)^{\operatorname{Tr}_{\kappa(v)/\mathbb F_2}
                         \operatorname{Res}_v(a\eta\,dt)}.
\]
For a unipotent $F$-group $N$ write
$[N]=N(F)\backslash N(\mathbb A_F)$, with Haar measure of volume
one. For a character $\zeta$ of $N(\mathbb A_F)$ trivial on $N(F)$,
the Fourier coefficient of an automorphic function $\phi$ is
\[
 \mathcal F_{N,\zeta}\phi(g)=\int_{[N]}\phi(ng)\zeta(n)^{-1}\,dn.
\]
We say that the coefficient $(N,\zeta)$ is \emph{nonzero on} a
space of automorphic functions stable under right translation if
$\mathcal F_{N,\zeta}\phi(g)\ne0$ for some $\phi$ in the space and
some $g$.

\subsection{The Cartier operator and characters of squares}

\begin{lemma}[The character of a square]
\label{fl:lem:cartier-character-formula}
Every element of $F$ can be written uniquely as $A^2+tB^2$ with
$A,B\in F$. Put
\[
 C_t(A^2+tB^2)=B,\qquad C_\psi(s)=\eta^{-1}C_t(\eta s).
\]
Then for $s\in F$ and $a\in\mathbb A_F$,
\begin{equation}\label{fl:eq:cartier-character}
 \psi(sa^2)=\psi(C_\psi(s)a),
\end{equation}
and $C_\psi(t\eta\beta^2)=\beta$ for every $\beta\in F$. In
particular $C_\psi:F\to F$ is surjective.
\end{lemma}
\begin{proof}
Since $F$ is a function field in one variable over a perfect field
of characteristic two, $[F:F^2]=2$, and $t\notin F^2$ because
$dt\ne0$. So $1,t$ is a basis of $F$ over $F^2$. The same holds
for each completion: $[F_v:F_v^2]=2$ by the expansion of Laurent
series into even and odd parts, and $t$ is not a square in $F_v$,
since otherwise $F=F^2(t)$ would be contained in $F_v^2$, although
$F$ contains an element of valuation one at $v$.

Write $\eta s=A^2+tB^2$ with $A,B\in F$. Let $\mathcal C$ be the
Cartier operator on differentials of $F_v$; it is additive and
satisfies $\mathcal C(g^2\,dt)=0$ and
$\mathcal C(g^2t\,dt)=g\,dt$. For $a\in F_v$ this gives
\[
 \mathcal C(sa^2\eta\,dt)
 =\mathcal C\bigl((Aa)^2\,dt+(Ba)^2t\,dt\bigr)
 =aB\,dt=C_\psi(s)a\,\eta\,dt.
\]
In a local uniformizer $z$ the Cartier operator sends
$\sum_ja_jz^j\,dz$ to $\sum_ja_{2j+1}^{1/2}z^j\,dz$, so the
residue of $\mathcal C\omega$ is the square root of the residue of
$\omega$. The trace from $\kappa(v)$ to $\mathbb F_2$ is invariant
under the square root. Hence
$\psi_v(sa^2)=\psi_v(C_\psi(s)a)$ at every place $v$, including
those where $\eta\,dt$ has a zero or a pole, and taking the product
gives \eqref{fl:eq:cartier-character}. Finally
$\eta\cdot t\eta\beta^2=t(\eta\beta)^2$, so
$C_\psi(t\eta\beta^2)=\eta^{-1}\eta\beta=\beta$.
\end{proof}

\begin{lemma}[Prescribing a frequency]
\label{fl:lem:char2-cartier}
Let $N$ be a unipotent group with a character $\zeta$ trivial on
$N(F)$, and let $X=x(\mathbb G_a)$ and $Y=y(\mathbb G_a)$ be
one-parameter groups that normalize $N$ and preserve $\zeta$.
Assume that $X\cap N=Y\cap N=1$, that $[X,Y]\subset N$, and that
\[
 \zeta([x(s),y(a)])=\psi(sa^2).
\]
If the coefficient $(N,\zeta)$ is nonzero on a space $\mathcal V$
of automorphic functions stable under right translation, then for
every $\beta\in F$ the coefficient on $NY$ of the character
extending $\zeta$ by $y(a)\mapsto\psi(\beta a)$ is nonzero on
$\mathcal V$.
\end{lemma}
\begin{proof}
For $\phi\in\mathcal V$ put $h=\mathcal F_{N,\zeta}\phi$ and, for
$\beta\in F$,
\[
 h_\beta(g)=\int_{F\backslash\mathbb A_F}
                   h(y(a)g)\psi(\beta a)\,da.
\]
By the hypotheses on $Y$ this is the coefficient of $\phi$ in the
statement. For fixed $g$ the function $a\mapsto h(y(a)g)$ on
$F\backslash\mathbb A_F$ is locally constant, so it is a finite sum
of characters $\psi(\alpha a)$ with $\alpha\in F$. If $h\ne0$,
choose $\phi$, $g$ and $\alpha$ with $h_\alpha(g)\ne0$.

Let $s\in F$. Since $\phi$ is left invariant under $x(s)$ and
$x(s)$ normalizes $N$ and preserves $\zeta$, we have
$h(x(s)g')=h(g')$ for all $g'$. Moving $x(s)$ past $y(a)$ produces
the commutator, an element of $N$ on which $\zeta$ takes the value
$\psi(sa^2)$; signs play no role, since $\psi$ takes the values
$\pm1$. With Lemma~\ref{fl:lem:cartier-character-formula} we obtain
\begin{equation}\label{fl:eq:cartier-frequency-translation}
 h_\beta(x(s)g)
 =\int_{F\backslash\mathbb A_F}h(y(a)g)
     \psi\bigl((\beta+C_\psi(s))a\bigr)\,da
 =h_{\beta+C_\psi(s)}(g).
\end{equation}
Given $\beta$, take $s=t\eta(\alpha+\beta)^2$. Then
$C_\psi(s)=\alpha+\beta$ and
$h_\beta(x(s)g)=h_\alpha(g)\ne0$. The translation is by an element
of $G(F)$, so the nonzero coefficient is a coefficient of a
function in $\mathcal V$ over $F$.
\end{proof}

\subsection{Moving the frequency along the rows}

Let $G$ be $\operatorname{SO}_{2m+1}$ or $\operatorname{GSpin}_{2m+1}$,
let $U$ be its upper triangular maximal unipotent subgroup in the
basis above, and put $U_{\rm last}^0=\{g\in U:c_m(g)=0\}$, the
subgroup generated by the positive root groups other than
$U_{e_m}$. Matrix entries are indexed by the basis; we write
$g_{i,j}$ for the entry at $(e_i,e_j)$ and $g_{i,-j}$ for the entry
at $(e_i,f_j)$. For $1\le r<m-1$ define
\[
 \begin{split}
 U_{{\rm chain},r}&=\{g\in U_{\rm last}^0:g_{i,m}=0\ (r<i<m)\},\\
 U_{{\rm row},r}&=\{g\in U_{\rm last}^0:g_{r,j}=0\ (r<j<m)\},\\
 \lambda_r&=\sum_{i<r}g_{i,i+1}+g_{r,m}
              +\sum_{i=r+1}^{m-2}g_{i,i+1}+g_{m-1,-m}.
 \end{split}
\]
In terms of roots, $\lambda_r$ is the sum of the coordinates on the
chain $e_1-e_2,\ldots,e_{r-1}-e_r$, on $e_r-e_m$, on the chain
$e_{r+1}-e_{r+2},\ldots,e_{m-2}-e_{m-1}$, and on $e_{m-1}+e_m$. For
$r=m-1$ both groups are defined to be $U_{\rm last}^0$, and
$\lambda_{m-1}=\sum_{i<m}g_{i,i+1}$. We call
$(U_{\rm last}^0,\psi\lambda_{m-1})$ the \emph{endpoint
coefficient}. The Siegel--Whittaker coefficient $\mathcal{SW}$ of
Section~\ref{fl:sec:common-descent} is its integral over the
remaining root group $U_{e_m}$, so if $\mathcal{SW}$ is nonzero on
a space of functions, the endpoint coefficient is too.

\begin{lemma}[Row iteration]
\label{fl:lem:char2-row-iteration}
Let $\mathcal V$ be a space of automorphic functions on $G$, stable
under right translation, on which the Siegel--Whittaker coefficient
is nonzero. Then for every $r$ with $1\le r\le m-1$ the coefficient
$(U_{{\rm chain},r},\psi\lambda_r)$ is nonzero on $\mathcal V$.
Moreover, for every $r$ with $1\le r<m-1$ and every $\beta\in F$,
the coefficient
$(U_{{\rm chain},r},\psi(\lambda_r+\beta c_{m-1}))$ is nonzero on
$\mathcal V$.
\end{lemma}
\begin{proof}
The case $r=m-1$ is the endpoint coefficient. We show, for
$2\le r\le m-1$ and $\beta\in F$, that if
$(U_{{\rm chain},r},\psi\lambda_r)$ is nonzero on $\mathcal V$ then
so is
$(U_{{\rm chain},r-1},\psi(\lambda_{r-1}+\beta c_{m-1}))$. Taking
$\beta=0$ and descending induction on $r$ gives the first
assertion, and a general $\beta$ in the last step gives the second.

The step which is special to characteristic two is the second.
The commutator of the two root groups is quadratic in one of the
variables, and Lemma~\ref{fl:lem:char2-cartier} turns the
character $\psi(sa^2)$ which results into a character which is
linear in $a$. Steps~3 and~5 are verifications on roots.

\step{1}{from the chain group to the row group} By
Lemma~\ref{fl:lem:uniform-row-separation} with $b=0$, the
coefficients of $\psi\lambda_r$ on $U_{{\rm chain},r}$ and on
$U_{{\rm row},r}$ vanish identically together. Put
\[
 Z_r=U_{e_r},\qquad X_r=U_{e_r+e_m},\qquad Y=U_{-e_m},
\]
and let $N_r$ be generated by the positive root groups other than
those of
\[
 e_m,\quad e_r,\quad e_r+e_m,\quad e_r-e_j\ \ (r<j<m).
\]
Then $U_{{\rm row},r}=N_rZ_rX_r$. The character $\psi\lambda_r$ is
trivial on $Z_r$ and on $X_r$; for $r=m-1$ this uses that
$\lambda_{m-1}$ has no term on a root $e_i+e_m$. Integrating over
fewer variables, we see that the coefficient
$(N_rZ_r,\psi\lambda_r)$ is nonzero on $\mathcal V$.

\step{2}{the commutator} We apply
Lemma~\ref{fl:lem:char2-cartier} to $N=N_rZ_r$, $X=X_r$ and $Y$.
In the ordered basis $(e_r,e_m,u,f_m,f_r)$ of the relevant
five-dimensional space,
\[
 x_{e_r+e_m}(s)=1+s(E_{e_r,f_m}+E_{e_m,f_r}),\qquad
 x_{-e_m}(a)=1+aE_{u,e_m}+a^2E_{f_m,e_m},
\]
and a direct computation gives
\begin{equation}\label{fl:eq:char2-root-commutator}
 [x_{e_r+e_m}(s),x_{-e_m}(a)]
       =x_{e_r}(sa)\,x_{e_r-e_m}(sa^2):
\end{equation}
both sides fix $e_r,u,f_m$ and send
\[
 e_m\longmapsto e_m+sa^2e_r,\qquad
 f_r\longmapsto f_r+sa\,u+sa^2f_m+s^2a^2e_r.
\]
The first factor on the right lies in $Z_r$, where the character
is trivial, and the second has character $\psi(sa^2)$, because
$\lambda_r$ contains the coordinate on $e_r-e_m$ with coefficient
one. So $[X_r,Y]\subset N_rZ_r$ with the commutator character
required by Lemma~\ref{fl:lem:char2-cartier}.

\step{3}{normalization} We check that $X_r$ and $Y$ normalize
$N_rZ_r$ and preserve its character.

Conjugation by $Y=U_{-e_m}$ moves a root group $U_{e_i+e_m}$ into
$U_{e_i}U_{e_i-e_m}$. For $i\ne r$ both of these lie in $N_r$ and
carry the trivial character, and $U_{e_r+e_m}$ is not in $N_rZ_r$.
The remaining positive root groups in $N_rZ_r$ commute with $Y$:
the only positive root that could interact with $-e_m$ otherwise is
$e_m$, which is excluded, and the short root groups of the other
hyperbolic pairs commute with $Y$ in characteristic two.

Conjugation by $X_r=U_{e_r+e_m}$ can only produce root groups
$U_{e_i+e_m}$, from $e_i-e_r$, and $U_{e_i+e_r}$, from $e_i-e_m$.
These lie in $N_r$ and carry the trivial character. The one root
of this form on which $\lambda_r$ is not trivial, $e_{m-1}+e_m$,
would have to come from $e_{m-1}-e_r$, which is not a positive
root since $r\le m-1$.

\step{4}{prescribing the frequency on $Y$}
Lemma~\ref{fl:lem:char2-cartier} now shows that the coefficient on
$N_rZ_rY$ of the character $\psi\lambda_r$ extended by
$y(a)\mapsto\psi(\beta a)$ is nonzero on $\mathcal V$, for every
$\beta\in F$. Since $Z_r$ commutes with $Y$ and carries the trivial
character, the same holds for the group $N_rY$.

\step{5}{identification with the previous row} Let $w_r$ be the
element of the Weyl group, represented over $F$, that fixes
$e_i,f_i$ for $i<r$ and $u$, and satisfies
\[
 w_r(e_i)=e_{i+1}\ \ (r\le i\le m-2),\qquad
 w_r(e_{m-1})=f_m,\qquad w_r(e_m)=e_r,
\]
with the corresponding action on the dual vectors. We claim that
\[
 w_rU_{{\rm chain},r-1}w_r^{-1}=N_rY
\]
and that conjugation carries
$\psi(\lambda_{r-1}+\beta c_{m-1})$ to the character of step 4. For
$r\le m-2$ the roots on which $\lambda_{r-1}+\beta c_{m-1}$ is
nontrivial are transformed as follows.
\[
\begin{array}{c|c}
\text{root of }U_{{\rm chain},r-1}&\text{image under }w_r\\ \hline
 e_i-e_{i+1}\ (i<r-1)&e_i-e_{i+1}\\
 e_{r-1}-e_m&e_{r-1}-e_r\\
 e_i-e_{i+1}\ (r\le i\le m-3)&e_{i+1}-e_{i+2}\\
 e_{m-2}-e_{m-1}&e_{m-1}+e_m\\
 e_{m-1}+e_m&e_r-e_m\\
 e_{m-1}&-e_m
\end{array}
\]
The images in the first five rows are exactly the roots of
$\lambda_r$, and the last row carries the coordinate $c_{m-1}$ to
the coordinate of $Y$. For $r=m-1$ the last two roots of
$\lambda_{m-2}$ are carried to $e_{m-2}-e_{m-1}$ and
$e_{m-1}-e_m$, the last two roots of the endpoint character.

For the groups we compare the sets of roots. On the indices, $w_r$
is the map $i\mapsto i$ for $i<r$, $i\mapsto i+1$ for
$r\le i\le m-2$, $m-1\mapsto-m$ and $m\mapsto r$. It maps the
indices $1,\ldots,m-2$ onto the indices other than $r$ and $m$,
preserving their order; so the roots of $U_{{\rm chain},r-1}$
supported on the first $m-2$ indices give all the positive roots
which involve neither $r$ nor $m$. The roots $e_i\pm e_{m-1}$ with
$i\le m-2$ give the roots $e_j\mp e_m$ with $j\notin\{r,m\}$, and
$e_{m-1}$ gives $-e_m$. The sums $e_i+e_m$ with $i\le m-2$ give
the sums which involve $e_r$ and not $e_m$, the sum
$e_{m-1}+e_m$ gives $e_r-e_m$, and the differences $e_i-e_m$ with
$i<r$, the only ones in $U_{{\rm chain},r-1}$, give $e_i-e_r$.
These are the roots of $N_rY$. The matrix of $w_r$ permutes the
vectors of the basis, so it maps each root subgroup of the table
to its image with the same parameter, also in characteristic two.
The two characters are homomorphisms which agree on these root
subgroups, hence they agree.

Since the functions in $\mathcal V$ are left invariant under the
rational element $w_r$, the coefficient
$(U_{{\rm chain},r-1},\psi(\lambda_{r-1}+\beta c_{m-1}))$ of $\phi$
at $g$ equals the coefficient of step 4 at $w_rg$. It is therefore
nonzero on $\mathcal V$.
\end{proof}

\subsection{The descent and its terminal plane}

Now take $m=2n$ with $n\ge2$, so that $G$ is
$\operatorname{SO}_{4n+1}$ or $\operatorname{GSpin}_{4n+1}$. Let
$V_{\rm tail}$ be the span of the basis vectors other than
$e_1,\ldots,e_n,f_1,\ldots,f_n$. A linear form $\lambda$ on
$V_{\rm tail}$ with $\lambda(u)=1$ defines the descent character
\[
 \psi_\lambda(g)=\psi\Bigl(\sum_{i<n}g_{i,i+1}
       +\lambda\bigl(\operatorname{pr}_{V_{\rm tail}}(gf_n)\bigr)\Bigr)
\]
on the unipotent radical of the parabolic subgroup stabilizing the
flag spanned by $e_1,\ldots,e_n$. Its connected stabilizer in the
Levi subgroup is $\operatorname{GSpin}(\ker\lambda)$, and the
\emph{descent} with terminal covector $\lambda$ is the Fourier
coefficient with respect to $\psi_\lambda$, viewed as a function
on that group. The descent is \emph{generic} if it has a nonzero
Whittaker coefficient.

The construction below involves two linear forms on the last
three-dimensional space $V_{\rm term}=\langle e,u,f\rangle$, where
$e=e_m$ and $f=f_m$. One, called $\lambda_{c_0}$, defines the
group to which we descend; the other, called $\kappa_{\rm W}$,
defines a Whittaker character on that group.

\begin{proposition}[A generic descent in characteristic two]
\label{fl:prop:char2-direct-generic}
Let $\mathcal V$ be a space of automorphic functions on
$\operatorname{GSpin}_{4n+1}$, stable under right translation, on
which the Siegel--Whittaker coefficient is nonzero. Then there is
$c_0\in F$ such that $\mathcal V$ has a nonzero generic descent of
length $n$ whose terminal covector is
\[
 \lambda_{c_0}(zu+xe+yf)=z+x+c_0y
\]
on $V_{\rm term}$, extended by zero on the other hyperbolic pairs
of $V_{\rm tail}$. The restriction of $Q$ to
$\ker\lambda_{c_0}\cap V_{\rm term}$ is the binary form
$x^2+xy+c_0^2y^2$, whose Arf invariant is the class of $c_0$ in
$F/\{s^2+s:s\in F\}$. If the connected centre acts on
$\mathcal V$ through a character, it acts on the descent through
the same character.
\end{proposition}
\begin{proof}
The proof transforms the coefficient provided by row iteration
into a Whittaker coefficient of a descent, through a sequence of
Fourier exchanges
(Lemmas~\ref{fl:lem:odd-exchange} and~\ref{fl:lem:uniform-interleave})
and one Fourier expansion. Each exchange preserves the property of
being nonzero on $\mathcal V$. The expansion, in step~3, is the one
step which is not an equivalence: it produces a frequency $c_0$
which cannot be prescribed, and this is why
Corollary~\ref{fl:cor:char2-descent-split} is needed afterwards.

Table~\ref{rw:tab:char2-route} records the group and the character
after each step. They have the same shape throughout. The weights
of a basis of $\langle e_1,\ldots,e_{m-1}\rangle$, the standard
basis in steps~1 to~3 and a new basis from step~4 on, are divided
into two chains. Write $N$ for the
unipotent radical of the parabolic subgroup with Levi subgroup
$\operatorname{GL}_{m-1}\times\operatorname{SO}(V_{\rm term})$; it is
generated by the root groups of the sums of two weights of the
chains and by the terminal rows $r_i(V_{\rm term})$ of step~5. The
group is generated by $N$, by the root groups of the positive
differences within each chain, and by the root groups of certain
differences between the two chains. The character is $\psi$ of the
sum of the coordinates on the adjacent roots of each chain and of
one linear form on the terminal row of the last weight of each
chain, written in the coordinates $v=zu+xe+yf$ of $V_{\rm term}$. In
this description the roots $A_{n-1}-\epsilon_{\rm last}$,
$B_n+\epsilon_{\rm last}$ and $B_n$ of step~1 are the coordinates
$y$ on the row of $A_{n-1}$, and $x$ and $z$ on the row of $B_n$.

\begin{table}[bp]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}l
 >{\raggedright\arraybackslash}p{0.19\textwidth}
 >{\raggedright\arraybackslash}p{0.23\textwidth}
 >{\raggedright\arraybackslash}p{0.19\textwidth}
 >{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
step & the two chains & differences between the chains
 & forms on the last rows & obtained by\\
\midrule
1 & $A_1,\ldots,A_{n-1}$ and $B_1,\ldots,B_n$ &
 $A_i-B_j$ with $i<n-1$ &
 $y$ on $A_{n-1}$,\newline $z+x$ on $B_n$ &
 row iteration with $r=n-1$ and $\beta=1$; row separation\\
2 & the same &
 $A_i-B_j$ with $j>i+1$,\newline
 $B_j-A_i$ with $i\ge2$, $j\le i$ &
 the same &
 interleaving with $d=-1$\\
3 & the same &
 those of step 2 and $B_1-A_1$ &
 the same; in addition $c_0\delta$ on $B_1-A_1$ &
 Fourier expansion along $\delta$; this produces $c_0$\\
4 & $A'_1,\ldots,A'_n$ and $B'_1,\ldots,B'_{n-1}$ &
 $A'_i-B'_j$ with $j>i-1$,\newline
 $B'_j-A'_i$ with $j<i-1$ &
 $z+x+c_0y$ on $A'_n$,\newline $y$ on $B'_{n-1}$ &
 the same group in the basis changed by $g_{\rm pair}$\\
4 & the same &
 $A'_i-B'_j$ with $i<n$ &
 the same &
 interleaving with $d=1$, in the opposite direction\\
6 & the same, renamed $A_1,\ldots,A_n$ and $B_1,\ldots,B_{n-1}$ &
 all $A_i-B_j$ &
 the same &
 exchange of $U_{B_j}$ for $U_{A_n-B_j}$, $j<n$\\
\bottomrule
\end{tabular}
\caption{The group and the character after each step of the proof of
Proposition~\ref{fl:prop:char2-direct-generic}; step~4 has two
stages. In steps~1 to~3,
$A_i=e_i$ and $B_j=e_{n-1+j}$. In step~4 the new weights are those of
the vectors $b_1,c_0a_1+b_2,\ldots,c_0a_{n-1}+b_n$ for the chain
$A'$ and $a_1,\ldots,a_{n-1}$ for the chain $B'$; the term
$c_0\delta$ of step~3 has become part of the coordinate on the
adjacent root $A'_1-A'_2$. The forms are
$\lambda_{c_0}=z+x+c_0y$ and $\kappa_{\rm W}=y$. In the last line
the terminal rows of the weights $B_j$ are restricted to
$L_{c_0}=\ker\lambda_{c_0}$, so that the group is no longer
generated by $N$ and root groups; it is the group $R$ of step~6.}
\label{rw:tab:char2-route}
\end{table}

Comparing the first line with the last: the chain of length $n$
carries the form $z+x$ at the start and $z+x+c_0y$ at the end, the chain of
length $n-1$ carries the form $y$ throughout, and the differences
between the chains, which at the start are of the form (short
chain) minus (long chain), are at the end all the differences (long
chain) minus (short chain). The last configuration is the one of a
descent along the long chain followed by a Whittaker coefficient
along the short chain. Figure~\ref{rw:fig:char2-cross} shows the
differences between the chains at each step for $n=4$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}
\draw[black!45,very thin,step=0.55cm,shift={(0.00,0)}] (0,0) grid (2.20,-1.65);
\draw (0.00,0) rectangle (2.20,-1.65);
\node[left,font=\scriptsize] at (0.00,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (0.00,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (0.00,-1.38) {$A_3$};
\node[above,font=\scriptsize] at (0.28,0) {$B_1$};
\node[above,font=\scriptsize] at (0.83,0) {$B_2$};
\node[above,font=\scriptsize] at (1.38,0) {$B_3$};
\node[above,font=\scriptsize] at (1.93,0) {$B_4$};
\node[font=\footnotesize] at (0.28,-0.28) {$+$};
\node[font=\footnotesize] at (0.83,-0.28) {$+$};
\node[font=\footnotesize] at (1.38,-0.28) {$+$};
\node[font=\footnotesize] at (1.93,-0.28) {$+$};
\node[font=\footnotesize] at (0.28,-0.83) {$+$};
\node[font=\footnotesize] at (0.83,-0.83) {$+$};
\node[font=\footnotesize] at (1.38,-0.83) {$+$};
\node[font=\footnotesize] at (1.93,-0.83) {$+$};
\node[below,font=\small] at (1.10,-1.70) {step 1};
\draw[black!45,very thin,step=0.55cm,shift={(4.20,0)}] (0,0) grid (2.20,-1.65);
\draw (4.20,0) rectangle (6.40,-1.65);
\node[left,font=\scriptsize] at (4.20,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (4.20,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (4.20,-1.38) {$A_3$};
\node[above,font=\scriptsize] at (4.48,0) {$B_1$};
\node[above,font=\scriptsize] at (5.03,0) {$B_2$};
\node[above,font=\scriptsize] at (5.58,0) {$B_3$};
\node[above,font=\scriptsize] at (6.12,0) {$B_4$};
\node[font=\footnotesize] at (5.58,-0.28) {$+$};
\node[font=\footnotesize] at (6.12,-0.28) {$+$};
\node[font=\footnotesize] at (4.48,-0.83) {$-$};
\node[font=\footnotesize] at (5.03,-0.83) {$-$};
\node[font=\footnotesize] at (6.12,-0.83) {$+$};
\node[font=\footnotesize] at (4.48,-1.38) {$-$};
\node[font=\footnotesize] at (5.03,-1.38) {$-$};
\node[font=\footnotesize] at (5.58,-1.38) {$-$};
\node[below,font=\small] at (5.30,-1.70) {step 2};
\fill[black!12] (8.95,0.00) rectangle (9.50,-0.55);
\fill[black!12] (9.50,-0.55) rectangle (10.05,-1.10);
\fill[black!12] (10.05,-1.10) rectangle (10.60,-1.65);
\draw[black!45,very thin,step=0.55cm,shift={(8.40,0)}] (0,0) grid (2.20,-1.65);
\draw (8.40,0) rectangle (10.60,-1.65);
\node[left,font=\scriptsize] at (8.40,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (8.40,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (8.40,-1.38) {$A_3$};
\node[above,font=\scriptsize] at (8.68,0) {$B_1$};
\node[above,font=\scriptsize] at (9.22,0) {$B_2$};
\node[above,font=\scriptsize] at (9.78,0) {$B_3$};
\node[above,font=\scriptsize] at (10.33,0) {$B_4$};
\node[font=\footnotesize] at (8.68,-0.28) {$-$};
\node[font=\footnotesize] at (9.78,-0.28) {$+$};
\node[font=\footnotesize] at (10.33,-0.28) {$+$};
\node[font=\footnotesize] at (8.68,-0.83) {$-$};
\node[font=\footnotesize] at (9.22,-0.83) {$-$};
\node[font=\footnotesize] at (10.33,-0.83) {$+$};
\node[font=\footnotesize] at (8.68,-1.38) {$-$};
\node[font=\footnotesize] at (9.22,-1.38) {$-$};
\node[font=\footnotesize] at (9.78,-1.38) {$-$};
\node[below,font=\small] at (9.50,-1.70) {step 3};
\begin{scope}[yshift=-3.1cm]
\fill[black!12] (0.27,-0.55) rectangle (0.82,-1.10);
\fill[black!12] (0.82,-1.10) rectangle (1.37,-1.65);
\fill[black!12] (1.37,-1.65) rectangle (1.92,-2.20);
\draw[black!45,very thin,step=0.55cm,shift={(0.27,0)}] (0,0) grid (1.65,-2.20);
\draw (0.27,0) rectangle (1.92,-2.20);
\node[left,font=\scriptsize] at (0.27,-0.28) {$A'_1$};
\node[left,font=\scriptsize] at (0.27,-0.83) {$A'_2$};
\node[left,font=\scriptsize] at (0.27,-1.38) {$A'_3$};
\node[left,font=\scriptsize] at (0.27,-1.93) {$A'_4$};
\node[above,font=\scriptsize] at (0.55,0) {$B'_1$};
\node[above,font=\scriptsize] at (1.10,0) {$B'_2$};
\node[above,font=\scriptsize] at (1.65,0) {$B'_3$};
\node[font=\footnotesize] at (0.55,-0.28) {$+$};
\node[font=\footnotesize] at (1.10,-0.28) {$+$};
\node[font=\footnotesize] at (1.65,-0.28) {$+$};
\node[font=\footnotesize] at (1.10,-0.83) {$+$};
\node[font=\footnotesize] at (1.65,-0.83) {$+$};
\node[font=\footnotesize] at (0.55,-1.38) {$-$};
\node[font=\footnotesize] at (1.65,-1.38) {$+$};
\node[font=\footnotesize] at (0.55,-1.93) {$-$};
\node[font=\footnotesize] at (1.10,-1.93) {$-$};
\node[below,font=\small] at (1.10,-2.25) {step 4, first stage};
\draw[black!45,very thin,step=0.55cm,shift={(4.47,0)}] (0,0) grid (1.65,-2.20);
\draw (4.47,0) rectangle (6.12,-2.20);
\node[left,font=\scriptsize] at (4.47,-0.28) {$A'_1$};
\node[left,font=\scriptsize] at (4.47,-0.83) {$A'_2$};
\node[left,font=\scriptsize] at (4.47,-1.38) {$A'_3$};
\node[left,font=\scriptsize] at (4.47,-1.93) {$A'_4$};
\node[above,font=\scriptsize] at (4.75,0) {$B'_1$};
\node[above,font=\scriptsize] at (5.29,0) {$B'_2$};
\node[above,font=\scriptsize] at (5.84,0) {$B'_3$};
\node[font=\footnotesize] at (4.75,-0.28) {$+$};
\node[font=\footnotesize] at (5.29,-0.28) {$+$};
\node[font=\footnotesize] at (5.84,-0.28) {$+$};
\node[font=\footnotesize] at (4.75,-0.83) {$+$};
\node[font=\footnotesize] at (5.29,-0.83) {$+$};
\node[font=\footnotesize] at (5.84,-0.83) {$+$};
\node[font=\footnotesize] at (4.75,-1.38) {$+$};
\node[font=\footnotesize] at (5.29,-1.38) {$+$};
\node[font=\footnotesize] at (5.84,-1.38) {$+$};
\node[below,font=\small] at (5.29,-2.25) {step 4, second stage};
\draw[black!45,very thin,step=0.55cm,shift={(8.67,0)}] (0,0) grid (1.65,-2.20);
\draw (8.67,0) rectangle (10.32,-2.20);
\node[left,font=\scriptsize] at (8.67,-0.28) {$A_1$};
\node[left,font=\scriptsize] at (8.67,-0.83) {$A_2$};
\node[left,font=\scriptsize] at (8.67,-1.38) {$A_3$};
\node[left,font=\scriptsize] at (8.67,-1.93) {$A_4$};
\node[above,font=\scriptsize] at (8.95,0) {$B_1$};
\node[above,font=\scriptsize] at (9.49,0) {$B_2$};
\node[above,font=\scriptsize] at (10.04,0) {$B_3$};
\node[font=\footnotesize] at (8.95,-0.28) {$+$};
\node[font=\footnotesize] at (9.49,-0.28) {$+$};
\node[font=\footnotesize] at (10.04,-0.28) {$+$};
\node[font=\footnotesize] at (8.95,-0.83) {$+$};
\node[font=\footnotesize] at (9.49,-0.83) {$+$};
\node[font=\footnotesize] at (10.04,-0.83) {$+$};
\node[font=\footnotesize] at (8.95,-1.38) {$+$};
\node[font=\footnotesize] at (9.49,-1.38) {$+$};
\node[font=\footnotesize] at (10.04,-1.38) {$+$};
\node[font=\footnotesize] at (8.95,-1.93) {$+$};
\node[font=\footnotesize] at (9.49,-1.93) {$+$};
\node[font=\footnotesize] at (10.04,-1.93) {$+$};
\node[below,font=\small] at (9.49,-2.25) {step 6};
\end{scope}
\end{tikzpicture}
\caption{The differences between the two chains in
Table~\ref{rw:tab:char2-route}, for $n=4$, with the conventions of
Figure~\ref{rw:fig:interleave}: the sign $+$ stands for a root (row)
minus (column) and the sign $-$ for its opposite. In step~3 and in the
first stage of step~4 the signs are those of the weights for the
grading of step~3. A shaded cell marks two members of the chains which
have the same weight for that grading: these are the blocks
$(A_i,B_{i+1})$ in which $g_{\rm pair}$ acts in step~4, and after the
change of basis the pairs $(A'_{i+1},B'_i)$. In step~6 the
chains have been renamed, and the terminal rows of the $B_j$ are
restricted to $L_{c_0}$.}
\label{rw:fig:char2-cross}
\end{figure}

\step{1}{the starting coefficient} By
Lemma~\ref{fl:lem:char2-row-iteration} with $r=n-1$ and
$\beta=1$, the coefficient
$(U_{{\rm chain},n-1},\psi(\lambda_{n-1}+c_{m-1}))$ is nonzero on
$\mathcal V$. Rename the coordinate weights
\[
 A_i=e_i\ (i<n),\qquad B_j=e_{n-1+j}\ (j\le n),\qquad
 \epsilon_{\rm last}=e_m,
\]
so that $B_n=e_{m-1}$. After the row separation of
Lemma~\ref{fl:lem:uniform-row-separation}, the character has
coefficient one on the adjacent roots of the two chains
$A_1,\ldots,A_{n-1}$ and $B_1,\ldots,B_n$, and on
$A_{n-1}-\epsilon_{\rm last}$, $B_n+\epsilon_{\rm last}$ and $B_n$.
The group is generated by the positive root groups other than
those of $\epsilon_{\rm last}$ and of $A_{n-1}-B_j$.

\step{2}{interleaving the two chains} The chains have lengths
$r=n-1$ and $b=n=r+1$, so
Lemma~\ref{fl:lem:uniform-interleave} applies with $d=-1$. The
exchanges it performs are
\[
 U_{A_i-B_j}\longleftrightarrow U_{B_j-A_{i+1}},
 \qquad i=n-2,\ldots,1,\quad j=1,\ldots,i+1.
\]
Its auxiliary group is here the unipotent radical of the parabolic
subgroup with Levi
$\operatorname{GL}_{m-1}\times\operatorname{SO}(V_{\rm term})$. We
verify the hypothesis on this group. Conjugation by a root group
$U_{A_i-B_j}$ in the list changes only the row of $A_i$, with
$i<n-1$, and conjugation by its partner $U_{B_j-A_{i+1}}$ changes
only the row of $B_j$, with $j\le i+1<n$. Neither is one of the two
rows, those of $A_{n-1}$ and $B_n$, on which the character of the
auxiliary group is nontrivial, so that character is preserved.
After the exchanges, the cross roots in the group are
\[
 A_i-B_j\quad(j>i+1),\qquad
 B_j-A_i\quad(i\ge2,\ j\le i).
\]
For $n=2$ there are no exchanges and this description holds from
the start.

\step{3}{a Fourier expansion and the frequency $c_0$} Introduce a
grading: $B_1$ has weight $2n$, both $A_i$ and $B_{i+1}$ have
weight $2(n-i)$, $\epsilon_{\rm last}$ has weight zero, and dual
vectors have the opposite weights. Let $U_{>0}$ be generated by
the root groups of positive weight. The positive cross weights are
those of $A_i-B_j$ with $j>i+1$ and of $B_j-A_i$ with $j\le i$.
Comparing with step 2, the group obtained there is the kernel in
$U_{>0}$ of the coordinate $\delta$ on the single root
$B_1-A_1$. Every positive weight is at least two, so $\delta$,
which has weight two, is an additive character of $U_{>0}$; the
squares of the coordinates on short roots have weight at least
four, so they do not affect it. Expanding along $\delta$, we find $c_0\in F$ such that
the coefficient on $U_{>0}$ of the character extended by
$\psi(c_0\delta)$ is nonzero on $\mathcal V$. The expansion gives
no control over $c_0$.

\step{4}{change of basis in the Levi subgroup} The Levi subgroup of
the grading has blocks $B_1$, the pairs $(A_i,B_{i+1})$, and
$V_{\rm term}$. On the part of weight two, the character is given
by the vector $(c_0,1)$ in the first row, by the trace on each
intermediate $2\times2$ block, and on the last block by the matrix
\[
 C_{\rm term}=\begin{pmatrix}1&0&0\\0&1&1\end{pmatrix},
\]
whose columns correspond to the roots with $-\epsilon_{\rm last}$,
with $+\epsilon_{\rm last}$, and to the short root. Apply the
matrix
$g_{\rm pair}=\left(\begin{smallmatrix}c_0&1\\1&0\end{smallmatrix}\right)$,
of determinant one, in each block $(A_i,B_{i+1})$. Then
\[
 g_{\rm pair}^{-1}\binom{c_0}{1}=\binom10,\qquad
 g_{\rm pair}^tC_{\rm term}
 =\begin{pmatrix}c_0&1&1\\1&0&0\end{pmatrix},
\]
and the trace characters on the intermediate blocks are unchanged.
In the new basis there is a long chain
$b_1,\,c_0a_1+b_2,\ldots,\,c_0a_{n-1}+b_n$ and a short chain
$a_1,\ldots,a_{n-1}$, with the dual basis transformed by the
inverse transpose. Call the vectors of the long chain $A'_i$,
$1\le i\le n$, and those of the short chain $B'_j$,
$1\le j\le n-1$. Their weights are $2(n-i+1)$ and $2(n-j)$. So the
root $A'_i-B'_j$ has weight $2(j-i+1)$: the positive roots between
the two chains are the $A'_i-B'_j$ with $j>i-1$ and the
$B'_j-A'_i$ with $j<i-1$. This is the situation at the end of
Lemma~\ref{fl:lem:uniform-interleave} with $d=1$. Each exchange of
that lemma involves two roots $A'_i-B'_j$ and $B'_j-A'_{i+1}$ with
$i<n$ and $j\le i-1$. Their root subgroups act on the auxiliary
radical only in the rows of $A'_i$ and of $B'_j$, which are not
the last rows $A'_n$ and $B'_{n-1}$ of the two chains; so they
preserve the character on these last rows. We apply the lemma in
the opposite direction, and get a nonzero coefficient in which the long
chain ends with the linear form $\lambda_{c_0}$ on $V_{\rm term}$
and the short chain ends with
\[
 \kappa_{\rm W}(zu+xe+yf)=y.
\]
The Levi subgroup acts linearly on the part of weight two,
including the short root coordinate, so these are identities
between characters and not only between their differentials.

\step{5}{vector groups in the terminal space} To compare this
coefficient with a descent followed by a Whittaker coefficient we
need the following subgroups. For a hyperbolic index $i$ and
$v\in V_{\rm term}$ define $r_i(v)$ by
\[
 r_i(v)f_i=f_i+v+Q(v)e_i,\qquad
 r_i(v)w=w+B(w,v)e_i\ \ (w\in V_{\rm term}),\qquad
 r_i(v)e_i=e_i,
\]
and by the identity on the other basis vectors. Since
$Q(v+w)=Q(v)+Q(w)+B(v,w)$, the map $v\mapsto r_i(v)$ is a
homomorphism, and one checks on the basis that
\begin{align}
 [r_i(v),r_j(w)]&=x_{e_i+e_j}(B(v,w)),
 \label{rw:eq:terminal-commutator}\\
 x_{e_i-e_j}(s)\,r_j(v)\,x_{e_i-e_j}(s)^{-1}
   &=r_j(v)\,r_i(sv)\,x_{e_i+e_j}(sQ(v)).
 \label{rw:eq:terminal-conjugation}
\end{align}
The plane $L_{c_0}=\ker\lambda_{c_0}\subset V_{\rm term}$ has
equation $z=x+c_0y$, so $Q$ restricts to $x^2+xy+c_0^2y^2$ on it.
The vector $e+u$ lies in $L_{c_0}$, has $Q(e+u)=1$, and satisfies
$B(e+u,v)=y$ for $v=zu+xe+yf$; that is, it represents
$\kappa_{\rm W}|_{L_{c_0}}$. Consequently the adjacent roots of the
short chain, together with $\kappa_{\rm W}$ on its last row, define
a generic character of the maximal unipotent subgroup of the
quasi-split group $\operatorname{GSpin}(\ker\lambda_{c_0})$,
whether or not $L_{c_0}$ is isotropic.

\step{6}{descent followed by a Whittaker coefficient} Rename the
long and short chains $A_1,\ldots,A_n$ and $B_1,\ldots,B_{n-1}$.
Taking the descent with terminal covector $\lambda_{c_0}$ along
the long chain and then the Whittaker coefficient along the short
chain is a Fourier coefficient on the group $R$ generated by all
root groups $U_{e_i+e_j}$ among the chain indices, the positive
differences within each chain, all $U_{A_i-B_j}$, and the terminal
rows $r_{A_i}(V_{\rm term})$ and $r_{B_j}(L_{c_0})$. Its character
is nontrivial on terminal rows only for $A_n$ and $B_{n-1}$, where
it is $\lambda_{c_0}$ and $\kappa_{\rm W}$. We pass from $R$ to the
group of step 4 by the exchanges, for $j=1,\ldots,n-1$,
\[
 X_j=U_{A_n-B_j},\qquad Y_j=r_{B_j}(Fu)=U_{B_j},
\]
and verify the hypotheses of Lemma~\ref{fl:lem:odd-exchange}.

When $X_j$ is removed, the remaining generators still generate a
group with these root subgroups. Among the differences, $A_n-B_j$
could reappear as a commutator only from $A_n-B_i$ and $B_i-B_j$
with $i<j$, and $A_n-B_i$ has been removed at an earlier step.
Commutators with the terminal rows give terminal rows and sums,
never a difference. The group $X_j$ normalizes what remains, and
preserves the character. Indeed, conjugating by $X_j$ a difference
$A_i-A_n$ or $B_j-B_k$ which is present produces the root
$A_i-B_j$ with $i<n$, or $A_n-B_k$ with $k>j$; both are present
and carry the trivial character. Conjugating a sum produces sums.
And by \eqref{rw:eq:terminal-conjugation} the action of $X_j$ on
the terminal rows adds to the row of $A_n$ a vector of the row of
$B_j$; this row is still $L_{c_0}$, since it is enlarged only
after the exchange, and $\lambda_{c_0}$ vanishes on $L_{c_0}$.

The group $Y_j$ commutes with all the terminal rows, by
\eqref{rw:eq:terminal-commutator} and because $B(u,\cdot)=0$. Its
commutators with differences come from $B_i-B_j$ with $i<j$ and
from $A_i-B_j$ with $i<n$. They lie in the rows of the $B_i$ with
$i<j$, which have already been enlarged, and in the rows of the
$A_i$ with $i<n$, on all of which the character is trivial; the
sums which appear carry the trivial character as well. Moreover
$Y_j$ meets the common subgroup trivially, because
$Fu\cap L_{c_0}=0$.
Finally, by \eqref{rw:eq:terminal-conjugation} with $v=au$,
\[
 [X_j(s),Y_j(a)]=r_{A_n}(sa\,u)\,x_{A_n+B_j}(sa^2),
\]
on which the character is $\psi(\lambda_{c_0}(sa\,u))=\psi(sa)$.
This is a perfect pairing, so the exchange applies. It replaces
the row $r_{B_j}(L_{c_0})$ by $r_{B_j}(V_{\rm term})$ and removes
$X_j$. Since $\kappa_{\rm W}(u)=0$, the character on the last row
of the short chain is unchanged.

After all $n-1$ exchanges we have the group and character of step
4. Hence the coefficient on $R$ is nonzero on $\mathcal V$. Since
all the groups involved have compact quotients, Fubini's theorem
identifies this coefficient with the Whittaker coefficient of the
descent of a function in $\mathcal V$, which is therefore nonzero.

\step{7}{central character and Arf invariant} Unipotent elements
lift uniquely to $\operatorname{GSpin}$. The rational elements of
Levi subgroups and the Weyl elements used above lift because
$H^1(F,\mathbb G_m)=0$, and two lifts differ by a rational point
of the centre, which acts trivially on automorphic functions. So
the construction
preserves the character through which the connected centre acts.
Finally the Arf invariant of
$x^2+xy+c_0^2y^2$ is the class of $c_0^2$, and
$c_0^2=c_0+(c_0^2+c_0)$ has the same class as $c_0$.
\end{proof}

\begin{corollary}[The descent is to the split group]
\label{fl:cor:char2-descent-split}
In Proposition~\ref{fl:prop:char2-direct-generic}, suppose that
$\mathcal V$ is an irreducible automorphic representation whose
local components at almost all places are subquotients of the
representation induced from $\operatorname{GL}_2^n$ considered in
Proposition~\ref{fl:prop:uniform-b-jacquet}. Then $c_0=s^2+s$ for
some $s\in F$, and the generic descent is a nonzero generic
automorphic function on split $\operatorname{GSpin}_{2n}$ over $F$.
\end{corollary}
\begin{proof}
Suppose that $c_0$ is not of the form $s^2+s$. Then $z^2+z=c_0$
defines a separable quadratic extension of $F$, and by Chebotarev's
theorem there is a place $v$, among the places where the local
component is as in the statement, that does not split in it. At
such a place the plane $L_{c_0}$ is anisotropic, and the twisted
Jacquet module of
Proposition~\ref{fl:prop:uniform-b-jacquet} is zero. But the
nonzero global descent coefficient gives a nonzero functional on
that Jacquet module. Indeed, translate a vector with nonzero
descent on the right so that the integral which defines the
descent is not zero at the identity, write it as a sum of pure
tensors, one of which has a nonzero integral, and fix the
components of this tensor at the places other than $v$. A change
of variable in the integral shows that the functional obtained on
the component at $v$ has the required equivariance. This
contradiction shows that $c_0=s^2+s$.

For such $c_0$, the vectors
\[
 e_{\rm spl}=su+s^2e+f,\qquad
 f_{\rm spl}=(s+1)u+(s^2+1)e+f
\]
lie in $L_{c_0}$, satisfy
$Q(e_{\rm spl})=Q(f_{\rm spl})=0$ and
$B(e_{\rm spl},f_{\rm spl})=1$, and $\kappa_{\rm W}$ takes the
value one on each. So $L_{c_0}$ is a hyperbolic plane over $F$.
The isometry that fixes $u$ and carries this pair to the standard
hyperbolic pair identifies the target of the descent with the
split group, and the generic character with a generic character of
its standard maximal unipotent subgroup.
\end{proof}

\begin{remark}[Two different uses of frequencies]
\label{rw:rem:two-frequencies}
The proof uses Fourier expansion in two ways. In row iteration the frequency on a short root group can be
prescribed, by Lemma~\ref{fl:lem:char2-cartier}. In step 3 of
Proposition~\ref{fl:prop:char2-direct-generic} the expansion only
provides some frequency $c_0$, and no rational conjugation is
available to change its class modulo $\{s^2+s\}$: such a
conjugation would amount to the surjectivity of $s\mapsto s^2+s$ on
$F$. That the class of $c_0$ is trivial is proved by the local
argument of Corollary~\ref{fl:cor:char2-descent-split}.
\end{remark}

\section{Realization for orthogonal and spin groups}
\label{rw:sec:orthogonal-realization}

We return to arbitrary positive characteristic and collect the
results of
Sections~\ref{fl:sec:common-descent}--\ref{fl:sec:char2-d}. The
Eisenstein residue and the global Fourier coefficients have
produced a nonzero generic descent. Two things remain: the descent
must be cuspidal, and its excursion parameter, not only its
unramified Hecke eigenvalues, must be $\sigma$. Both follow from
ellipticity through
Proposition~\ref{fl:prop:prelim-full-parameter}.

Recall the situation of Section~\ref{fl:sec:even-residual}. The
parameter $\sigma$ takes values in $\operatorname{GSp}_{2n}(k)$ or
$\operatorname{GSO}_{2n}(k)$; it is continuous, finitely ramified,
semisimple, elliptic modulo scalars and strongly pure, and its
multiplier $\chi$ has finite order. The residual representation
attached to $\sigma$ lives on $\operatorname{GSpin}_{4n}$ or
$\operatorname{GSpin}_{4n+1}$, and its descent is a space of
functions on split $\operatorname{GSpin}_{2n+1}$ or
$\operatorname{GSpin}_{2n}$, respectively.

\begin{lemma}[The descent is cuspidal]
\label{fl:lem:orthogonal-descent-cuspidality}
Every function in the descent of the residual representation of
Section~\ref{fl:sec:even-residual} to the split group, and every
right translate of such a function, is cuspidal.
\end{lemma}
\begin{proof}
Let $h$ be a function in the descent; it is complex valued, and we
consider $\iota^{-1}h$. Let $u_v$ be an element of the descent
radical at a place $v$. Right translation by $u_v$ multiplies the
descent integral by $\psi_{{\rm desc},v}(u_v)$: at a point of the
target group one conjugates $u_v$ by this point and changes the
variable of integration. So, when the components at the places
other than $v$ are fixed, the descent factors through the twisted
Jacquet module at $v$, and the resulting map is equivariant for
the target group at $v$. At a place where $h$ is spherical and
the residual representation is unramified, the local component of
the latter is a subquotient of the induced representation of
Proposition~\ref{fl:prop:uniform-b-jacquet}. The twisted Jacquet
functor and the functor of invariants under a hyperspecial
subgroup are exact. It follows that
$\iota^{-1}h$ satisfies the Hecke equations of $\sigma$ for the
standard representation and for the multiplier, possibly in
generalized form. This holds also when some of the inducing
characters coincide, and for both summands in the second case of
the proposition. Since $\sigma$ is elliptic,
Proposition~\ref{fl:prop:prelim-full-parameter} shows that
$\iota^{-1}h$ is cuspidal. A constant term at a fixed argument is
a finite sum, so $h$ is cuspidal as well. A right translate of $h$
is spherical outside a larger finite set of places, and the same
argument applies to it.
\end{proof}

\begin{theorem}[Orthogonal realization with multiplier]
\label{fl:thm:orthogonal-realization}
Let $G$ be split $\operatorname{GSpin}_{2n+1}$ with $n\ge1$, or
split $\operatorname{GSpin}_{2n}$ with $n\ge2$, over a global
function field $F$ of any characteristic. Let $\sigma$ be a
continuous, finitely ramified, semisimple parameter with values in
the dual group $\operatorname{GSp}_{2n}(k)$ or
$\operatorname{GSO}_{2n}(k)$, elliptic modulo scalars and strongly
pure, whose multiplier $\chi$ has finite order. Then the
excursion summand of $\nu_\sigma$ in the space of cusp forms on
$G$ contains a generic irreducible cuspidal automorphic
representation. Its connected central character is
$\operatorname{CFT}(\chi)$.
\end{theorem}
\begin{proof}
\step{1}{a nonzero generic descent} For
$\operatorname{GSpin}_3=\operatorname{GL}_2$ the theorem is
Input~\ref{rw:in:llafforgue}. Otherwise take the residual
representation of Section~\ref{fl:sec:even-residual}, which has a
nonzero Siegel--Whittaker coefficient by
Proposition~\ref{fl:lem:residual-analytic}. For the odd target,
Proposition~\ref{fl:prop:uniform-b-nonzero} gives a nonzero generic
descent of length $n-1$. For the even target, a nonzero generic
descent of length $n$ to the split group over $F$ is given by
Proposition~\ref{fl:prop:even-generic-nonzero} in odd
characteristic, and by
Proposition~\ref{fl:prop:char2-direct-generic} and
Corollary~\ref{fl:cor:char2-descent-split} in characteristic two.
In all cases the connected centre acts through
$\omega_\sigma=\operatorname{CFT}(\chi)$.

\step{2}{cuspidality and the parameter} By
Lemma~\ref{fl:lem:orthogonal-descent-cuspidality} the descent is
cuspidal. Take a function in it with nonzero Whittaker coefficient
and transport it to $k$ by $\iota^{-1}$;
Lemma~\ref{fl:lem:prelim-coeff} shows that it is defined over a
finite extension of $\mathbb Q_\ell$, at a fixed level and for a
fixed central lattice. It satisfies the standard and multiplier
Hecke equations of $\sigma$, so
Proposition~\ref{fl:prop:prelim-full-parameter} provides a function
in the excursion summand of $\nu_\sigma$ whose Whittaker
coefficient is still nonzero. In the even case that proposition
may first require replacing $\sigma$ by its conjugate under the
outer automorphism; applying the corresponding rational outer
automorphism of $G$ to the function removes this ambiguity.

\step{3}{an irreducible representation} Transport the function
back to $\mathbb C$. By
Lemma~\xref{I}{fl:lem:unitary-admissible-semisimplicity} the
representation it generates is a finite sum of irreducible
cuspidal representations, and the Whittaker functional is nonzero
on one of them. Excursion operators are given by finite sums at
each fixed level, so they commute with the transport of
coefficients; and right translations preserve excursion summands.
This representation therefore lies in the excursion summand of
$\nu_\sigma$.
\end{proof}

\begin{theorem}[Spin groups]
\label{fl:thm:odd-orthogonal-spin-realization}
Let $G$ be split $\operatorname{Spin}_{2n+1}$ with $n\ge1$ or split
$\operatorname{Spin}_{2n}$ with $n\ge2$, in any characteristic, and
let $\sigma$ be a continuous, finitely ramified, semisimple,
elliptic and strongly pure parameter with values in
$\operatorname{PSp}_{2n}(k)$ or $\operatorname{PSO}_{2n}(k)$,
respectively. Then the excursion summand of $\nu_\sigma$ in the
space of cusp forms on $G$ is nonzero.
\end{theorem}
\begin{proof}
By Lemma~\ref{fl:lem:central-torus-lift}, $\sigma$ lifts to a
parameter with values in $\operatorname{GSp}_{2n}(k)$ or
$\operatorname{GSO}_{2n}(k)$ with multiplier of finite order, and
the lift is again semisimple, elliptic modulo scalars and strongly
pure. Theorem~\ref{fl:thm:orthogonal-realization} realizes the lift
on $\operatorname{GSpin}$. Take a nonzero function in that
realization, translate it on the right so that its value at the
identity is not zero, and restrict it to $\operatorname{Spin}$. The
restriction is cuspidal, because the two groups have the same
unipotent radicals of parabolic subgroups. By
Lemma~\xref{I}{fl:lem:arithmetic-central-pullback} and the invariance
of excursion operators under right translation
\cite[Remark 12.4]{VLa18}, the restriction lies in the excursion summand of the image of the lift in the dual group of
$\operatorname{Spin}$, which is $\sigma$. The cases $D_2$ and $D_3$
are included.
\end{proof}

\begin{corollary}[Special orthogonal groups]
\label{fl:cor:char2-odd-orthogonal-realization}
Let $H$ be split $\operatorname{SO}_{2n+1}$ with $n\ge1$ or split
$\operatorname{SO}_{2n}$ with $n\ge2$, in any characteristic, and
let $\sigma$ be a continuous, finitely ramified, semisimple
elliptic parameter with values in $\operatorname{Sp}_{2n}(k)$ or
$\operatorname{SO}_{2n}(k)$, respectively, whose standard
representation is pure of weight zero for every embedding of the
coefficients into $\mathbb C$. Then the excursion summand of
$\nu_\sigma$ in the space of cusp forms on $H$ contains a generic
irreducible cuspidal automorphic representation.
\end{corollary}
\begin{proof}
Regard $\sigma$ as a parameter with values in
$\operatorname{GSp}_{2n}(k)$ or $\operatorname{GSO}_{2n}(k)$ with
trivial multiplier. The irreducible summands of its standard
representation have determinants of finite order, and the purity
theorem of Section~\xref{I}{fl:sec:arithmetic-purity} gives the
hypotheses of the residual construction.
Theorem~\ref{fl:thm:orthogonal-realization} gives a generic
cuspidal representation of $\operatorname{GSpin}$ with trivial
connected central character. Its functions are invariant under the
central torus $\mathbb G_m$, which is smooth and split in every
characteristic, including two, and so they descend to the quotient
$H$. Lemma~\xref{I}{fl:lem:cuspidal-central-quotient} identifies the
excursion summand containing the descended representation as
that of $\nu_\sigma$, and the Whittaker coefficient is unchanged.
\end{proof}

\section{Quadratic theta lifting and all spherical Hecke moments}
\label{fl:sec:odd-theta}

To pass from the even orthogonal group $\operatorname{SO}_{2m}$ to
the symplectic group $\operatorname{Sp}_{2m}$ we use the theta
lift for the dual pair of equal rank. On parameters it adds a
trivial line to the standard representation. Two things have to be
proved about the lift of a generic cusp form: that it is nonzero,
and that its Whittaker coefficient $\Lambda$ satisfies the
expected Hecke equations at all unramified places, that is,
$\Lambda(T\Theta)=\eta(T)\Lambda(\Theta)$ for the spherical Hecke
operators $T$. We obtain both from one computation, that of the
twisted Jacquet module of the Weil representation along the maximal
unipotent subgroup of the symplectic group
(Lemma~\ref{fl:lem:theta-jacquet-module}): it is the space of
compactly supported Whittaker functions on the orthogonal group.
Globally this gives a formula for the Whittaker coefficient of the
lift as an integral of the Whittaker function of the cusp form
against a test function at our disposal
(Proposition~\ref{fl:prop:odd-theta-Whittaker}), from which
nonvanishing is read off. At unramified places the test function
attached to a Hecke operator applied to the spherical vector is
computed explicitly
(Proposition~\ref{rw:prop:theta-spherical}); it is governed by the
branching rule from $\operatorname{SO}_{2m+1}$ to
$\operatorname{SO}_{2m}$, and this gives these equations. A
generalized Hecke eigenfunction with a nonzero Whittaker
coefficient is then extracted by
Lemma~\xref{I}{fl:lem:hecke-moment-extraction}
(Corollary~\ref{fl:cor:odd-theta-moment}). The
Weil representation is written in a model that uses the quadratic
form and not only its bilinear form, so that the argument applies
in characteristic two.

\subsection{A model of the Weil representation in every characteristic}

Let $V=V_+\oplus V_+^\vee$ with $\dim V_+=m\ge2$,
\[
 Q(x,\xi)=\xi(x),\qquad
 B((x,\xi),(x',\xi'))=\xi(x')+\xi'(x),
\]
and put $G_0=\operatorname{SO}(V)$ and $G_1=\operatorname{Sp}_{2m}$.
Over a local field, $G_1$ acts by right multiplication on
$\operatorname{Mat}_{m,2m}=V_+\otimes F^{2m}$, hence on its
Schwartz space. Writing a matrix as $(\mathbf x,\mathbf y)$ with
two blocks of size $m\times m$, we transport this action by the
partial Fourier transform
\[
 (\mathcal F\Phi)(\mathbf x,\boldsymbol\xi)
   =\int\Phi(\mathbf x,\mathbf y)
     \psi(-\operatorname{tr}(\mathbf y^t\boldsymbol\xi))\,d\mathbf y
\]
to a representation $\mathscr W_\psi$ of $G_1$ on
$\mathcal S(V^m)$, where $z=(z_1,\ldots,z_m)$ and
$z_i=(x_i,\xi_i)\in V$. Let
$m(A)=\operatorname{diag}(A,A^{-t})$,
$n(C)=\left(\begin{smallmatrix}1&C\\0&1\end{smallmatrix}\right)$
with $C=C^t$, and
$w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Then
\begin{align}
 \mathscr W_\psi(m(A))\phi(z)&=|\det A|^m\phi(zA),
   \label{fl:eq:quadratic-levi}\\
 \mathscr W_\psi(n(C))\phi(z)&=
 \psi\left(\sum_iC_{ii}Q(z_i)+\sum_{i<j}C_{ij}B(z_i,z_j)\right)\phi(z),
   \label{fl:eq:quadratic-unipotent}\\
 \mathscr W_\psi(w)\phi(z)&=\int\phi(z')
                    \psi\left(\sum_i B(z_i,z_i')\right)\,dz'.
   \label{fl:eq:quadratic-fourier}
\end{align}
The first follows from the substitution $\mathbf y\mapsto
\mathbf yA^{-t}$ in the Fourier transform. For the second,
substitute $\mathbf y+\mathbf xC$ for $\mathbf y$; the phase that
remains is $\psi(\operatorname{tr}(C^t\mathbf x^t\boldsymbol\xi))$,
and its diagonal and off-diagonal terms are the two sums
displayed. The third is the Fourier transform in all variables.
Since these operators come from an action of $G_1$ by pullback,
they define a representation of $G_1$ itself; no metaplectic cover
occurs, and no quadratic phase is divided by two. The group
$O(V)$ acts by $r(h)\phi(z)=\phi(h^{-1}z)$, and the two actions
commute.

\emph{Whittaker data.} Fix a hyperbolic basis $e_i,f_i$ of $V$
with $e_i\in V_+$. Let $U_1$ be the maximal unipotent subgroup of
$G_1$ consisting of the $m(u)n(C)$ with $u$ upper unipotent, and
for $c\in F^\times$ let
\[
 \chi_{1,c}(m(u)n(C))=\psi\left(\sum_{i<m}u_{i,i+1}+cC_{mm}\right).
\]
On the orthogonal side let $U_0$ be the maximal unipotent subgroup
of $G_0$ fixing the flag of the $e_i$, and
\[
 \mathbf v_c=(e_1,\ldots,e_{m-1},e_m+cf_m)\in V^m .
\]
The span of $\mathbf v_c$ is stable under $U_0$, which gives a
homomorphism $\operatorname{frame}_c$ from $U_0$ onto the group
$U_{\operatorname{GL}_m}$ of upper unipotent matrices, defined by
$n\mathbf v_c=\mathbf v_c\operatorname{frame}_c(n)$. Let
$\psi_{\rm GL}(u)=\psi(\sum_iu_{i,i+1})$ and
$\chi_{0,c}=\psi_{\rm GL}\circ\operatorname{frame}_c$. This is a
nondegenerate character of $U_0$, with coefficients
$1,\ldots,1,c$ on the simple roots, and every nondegenerate
character of $U_0$ is conjugate under the torus to one of these:
the first $m-1$ coefficients can be normalized to $1$, and the
ratio of the last two is then $c$.

\begin{lemma}[The Whittaker quotient of the Weil representation]
\label{fl:lem:theta-jacquet-module}
Over a nonarchimedean local field of any characteristic, the map
$\phi\mapsto\mathcal J_\phi$,
\begin{equation}\label{fl:eq:quadratic-whittaker-transform}
 \mathcal J_\phi(h)=\int_{U_{\operatorname{GL}_m}}
                 \phi(h^{-1}\mathbf v_cu)\psi_{\rm GL}(u)^{-1}\,du,
\end{equation}
induces an isomorphism of representations of $G_0$
\[
 J_{U_1,\chi_{1,c}}(\mathscr W_\psi)
       \simeq\operatorname{c\!-\!Ind}_{U_0}^{G_0}\chi_{0,c}^{-1}.
\]
In particular every smooth function on $G_0$ that transforms by
$\chi_{0,c}^{-1}$ on the left under $U_0$ and has compact support
modulo $U_0$ is of the form $\mathcal J_\phi$.
\end{lemma}
\begin{proof}
We take coinvariants in two stages, first along the subgroup of
the $n(C)$ and then along that of the $m(u)$. By
\eqref{fl:eq:quadratic-unipotent} the first stage restricts
functions to a fibre of the map which sends $z$ to the values
$Q(z_i)$ and $B(z_i,z_j)$; the second, by
\eqref{fl:eq:quadratic-levi}, is an integral over
$U_{\operatorname{GL}_m}$ acting on the right. The points of the
fibre where $z$ has rank less than $m$ do not contribute, and the
others form one orbit of $G_0$.

\step{1}{the fibre} The coinvariants for the characters
$C\mapsto\psi(cC_{mm})$ of the group of symmetric matrices are the
restrictions of Schwartz functions to the closed set
\[
 \mathcal Q_c=\{z:Q(z_i)=0\ (i<m),\ Q(z_m)=c,
                                      \ B(z_i,z_j)=0\ (i<j)\};
\]
a function vanishing on $\mathcal Q_c$ is killed by averaging
against the character, and restriction is surjective. In
characteristic two the conditions on the $Q(z_i)$ are independent
of those on the $B(z_i,z_j)$. At a point where $z$ has
rank $m$ the differentials of the equations are independent: in
terms of $\beta_{ij}=B(z_i,dz_j)$, which are independent linear
forms, they are $\beta_{ii}$ and $\beta_{ij}+\beta_{ji}$. So this
part of $\mathcal Q_c$ is smooth in every characteristic.

\step{2}{frames of rank less than $m$} Stratify the rest of
$\mathcal Q_c$ by the first index $j$ such that $z_j$ lies in the
span of $z_1,\ldots,z_{j-1}$; here $j<m$, because $Q(z_m)=c\ne0$
while the span of the others is isotropic. Acting by an element of
$U_{\operatorname{GL}_m}$, which preserves $\psi_{\rm GL}$ up to
conjugation within the stratum, we may assume $z_j=0$. Then the
root subgroup $u_{j,j+1}(a)$ fixes $z$ while $\psi_{\rm GL}$ is
nontrivial on it, so the fibre of the coinvariants at $z$ is
zero. This is the statement at one point; it extends to the stratum as
follows. Fix a compact subset of the stratum. On a neighbourhood
of one of its points where a given minor of
$(z_1,\ldots,z_{j-1})$ is invertible, the coefficients which
express $z_j$ in terms of $z_1,\ldots,z_{j-1}$ are continuous
functions, and so is the element of $U_{\operatorname{GL}_m}$
which they define. Conjugating by it a fixed element of
$u_{j,j+1}$ on which the character is not trivial, we get an
element of the stabilizer of the frame which depends continuously
on the frame and on which the character is not trivial. Cover the
compact subset by finitely many such neighbourhoods with compact
closure. All the elements obtained lie in one compact open
subgroup of $U_{\operatorname{GL}_m}$, and the average over this
subgroup against the character kills every function supported in
the compact subset: each orbit of the subgroup which meets the
support has in its stabilizer an element of the subgroup on which
the character is not trivial. Since coinvariants are exact, the
strata can be removed one after the other, in the order given by
the closed conditions that the first $j$ columns are dependent.

\step{3}{frames of rank $m$} These form one orbit of $G_0$. Indeed
the first $m-1$ vectors span an isotropic subspace and can be
moved to $e_1,\ldots,e_{m-1}$; then $z_m$ is, modulo their span,
of the form $xe_m+yf_m$ with $xy=c$, the torus makes $x=1$, and
the unipotent radical of the stabilizer of the span removes the
other coordinates. This uses the full orthogonal group; but the
reflection in $e_m-cf_m$ fixes $\mathbf v_c$ and has determinant
$-1$, or Dickson invariant one in characteristic two, so $G_0$ is
transitive as well. The stabilizer of $\mathbf v_c$ is
$S_c=\ker\operatorname{frame}_c$. Writing an element of $U_0$ as
\[
 n=\operatorname{diag}(u,u^{-t})
                 \begin{pmatrix}1&T\\0&1\end{pmatrix},
 \qquad T^t=-T,\quad T_{ii}=0,
\]
one finds $\operatorname{frame}_c(n)=u(1+c(Te_m)e_m^t)$, so that
$S_c$ is defined by $u=1-c(Te_m)e_m^t$; it is isomorphic to an
affine space, in every characteristic. Since the orbit and the
stabilizer are smooth, the orbit is $S_c\backslash G_0$.

\step{4}{the integral} On functions on $S_c\backslash G_0$ the
remaining coinvariants, for $U_{\operatorname{GL}_m}=U_0/S_c$ and
the character $\psi_{\rm GL}$, are given by the integral
\eqref{fl:eq:quadratic-whittaker-transform}, which converges
because $u\mapsto h^{-1}\mathbf v_cu$ is a closed embedding. Its
image consists of all functions with compact support modulo
$U_0$, and its kernel is spanned by the differences
$\phi(\cdot u)-\psi_{\rm GL}(u)\phi$, as one sees with local
sections of $G_0\to U_0\backslash G_0$. A Schwartz function whose
support meets the strata of step~2 is, by that step, congruent
modulo the relations to one with compact support in the orbit of
frames of rank $m$, and the integral vanishes on the relations.
Finally $\mathcal J_{r(h_0)\phi}(h)=\mathcal J_\phi(hh_0)$.
\end{proof}

\subsection{The spherical vector}

Let $v$ be a place where the residue characteristic is arbitrary,
$\psi$ has conductor $\mathcal O_v$ and $c\in\mathcal O_v^\times$.
Let $K_0$ and $K_1$ be the hyperspecial subgroups of $G_0$ and
$G_1$ defined by the lattice spanned by the basis, and
$\phi^0=1_{V(\mathcal O_v)^m}$. By
\eqref{fl:eq:quadratic-levi}--\eqref{fl:eq:quadratic-fourier} it is
fixed by $K_1$, and it is fixed by $K_0$. For $J=G_0,G_1$ and a
dominant weight $\gamma$ of the dual group let $T^J_\gamma$ be the
Hecke operator corresponding under the normalized Satake
isomorphism to the character of the irreducible representation of
highest weight $\gamma$, and $t_\gamma$ the corresponding element
of the torus:
\[
 t_\lambda=\operatorname{diag}(\varpi^{\lambda_i},\varpi^{-\lambda_i})
      \in G_0,\qquad
 t_\mu=m(\operatorname{diag}(\varpi^{\mu_i}))\in G_1 .
\]

\begin{lemma}[Whittaker functionals and Hecke operators]
\label{rw:lem:whittaker-hecke}
Let $J$ be $G_0$ or $G_1$, let $\Lambda$ be a Whittaker functional
on a smooth representation of $J$, for a character of conductor
$\mathcal O_v$ on each simple root, and let $v_0$ be a vector fixed
by the hyperspecial subgroup. Then
\begin{equation}\label{fl:eq:universal-whittaker-hecke}
 \Lambda(T_\gamma^Jv_0)=\delta_{B_J}(t_\gamma)^{-1/2}
                                             \Lambda(t_\gamma v_0).
\end{equation}
\end{lemma}
\begin{proof}
No irreducibility is assumed, so this is a statement about the
module of compactly supported Whittaker functions invariant under
the hyperspecial subgroup, of which the function
$g\mapsto\Lambda(gv_0)$ is a linear functional. Precisely, pair
compactly supported functions which transform by $\psi^{-1}$ under
the maximal unipotent subgroup $U$ with Whittaker functions, which
transform by $\psi$, by integration over $U\backslash J$; this
pairing is bilinear, with no complex conjugation. The compact
module has a basis $b_\gamma$ indexed by the dominant $\gamma$:
$b_\gamma$ is supported on $Ut_\gamma K$ and normalized by
$b_\gamma(t_\gamma)=\delta_{B_J}(t_\gamma)$, so that
$\langle b_\gamma,W\rangle=W(t_\gamma)$ for every Whittaker
function $W$ invariant under $K$. For a Hecke operator $T$ let
$T^*(g)=T(g^{-1})$; then $\langle T^*b,W\rangle=\langle b,TW\rangle$.
With $W(g)=\Lambda(gv_0)$ the two sides of
\eqref{fl:eq:universal-whittaker-hecke} are
$\langle b_0,T_\gamma^JW\rangle
=\langle(T_\gamma^J)^*b_0,W\rangle$ and
$\delta_{B_J}(t_\gamma)^{-1/2}\langle b_\gamma,W\rangle$. So the
lemma follows from the identity
\[
 (T_\gamma^J)^*b_0=\delta_{B_J}(t_\gamma)^{-1/2}b_\gamma
\]
in the compact module; the transpose matters when
$-w_0\gamma\ne\gamma$. To verify the identity, pair both sides
with the Whittaker functions $W_t$ of the unramified principal
series, normalized by $W_t(1)=1$, for $t$ in a Zariski-dense set of
unramified parameters. By the formula of Casselman and
Shalika \cite[Theorem 5.4]{CS80},
$W_t(t_\gamma)=\delta_{B_J}(t_\gamma)^{1/2}\chi_\gamma(t)$, where
$\chi_\gamma$ is the character of highest weight $\gamma$; and
$T_\gamma^JW_t=\chi_\gamma(t)W_t$. So both sides pair with $W_t$ to
$\chi_\gamma(t)$. An element of the compact module is a finite
combination of the $b_\lambda$, and its pairing with $W_t$ is the
corresponding combination of the functions
$\delta_{B_J}(t_\lambda)^{1/2}\chi_\lambda(t)$ of $t$. These are
regular functions which are linearly independent, also on a
Zariski-dense set; so an element which pairs to zero with all these
$W_t$ is zero.
\end{proof}

A weight $\lambda=(\lambda_1,\ldots,\lambda_m)$ of
$\operatorname{SO}_{2m}$ is said to interlace a dominant weight
$\mu$ of $\operatorname{SO}_{2m+1}$, written $\lambda\prec\mu$, if
\begin{equation}\label{fl:eq:quadratic-interlacing}
 \mu_i\ge\lambda_i\ge\mu_{i+1}\ (i<m),\qquad
 \mu_m\ge|\lambda_m|.
\end{equation}
Such $\lambda$ are dominant. Put
$d_0(\lambda)=\sum_i(m-i)\lambda_i$ and
$d_1(\mu)=\sum_i(m-i+1)\mu_i$, so that
$\delta_{B_0}(t_\lambda)^{1/2}=q_v^{-d_0(\lambda)}$ and
$\delta_{B_1}(t_\mu)^{1/2}=q_v^{-d_1(\mu)}$.

\begin{proposition}[Hecke operators on the spherical vector]
\label{rw:prop:theta-spherical}
For dominant $\mu$ and $\lambda$,
\begin{equation}\label{fl:eq:quadratic-lattice-value}
 \mathcal J_{\mathscr W_\psi(t_\mu)\phi^0}(t_\lambda)
 =\begin{cases}q_v^{-d_0(\lambda)-d_1(\mu)},&\lambda\prec\mu,\\
                 0,&\text{otherwise}.
   \end{cases}
\end{equation}
Consequently, if $W_\lambda^0$ denotes the function in
$\operatorname{c\!-\!Ind}_{U_0}^{G_0}\chi_{0,c}^{-1}$ supported on
$U_0t_\lambda K_0$ with value $q_v^{-d_0(\lambda)}$ at
$t_\lambda$, then
\[
 \mathcal J_{\mathscr W_\psi(T_\mu^{G_1})\phi^0}
                  =\sum_{\lambda\prec\mu}W_\lambda^0,
\]
and, if $\Lambda$ is a Whittaker functional for $\chi_{0,c}$ on a
smooth representation of $G_0$ and $v_0$ is a vector fixed by
$K_0$,
\[
 \int_{U_0\backslash G_0}\Lambda(hv_0)\,
 \mathcal J_{\mathscr W_\psi(T_\mu^{G_1})\phi^0}(h)\,dh
 =\sum_{\lambda\prec\mu}\Lambda(T_\lambda^{G_0}v_0).
\]
The operator $\sum_{\lambda\prec\mu}T_\lambda^{G_0}$ corresponds
under the Satake isomorphism to the restriction of the character
of highest weight $\mu$ of $\operatorname{SO}_{2m+1}$ along
$s\mapsto\operatorname{diag}(s,1)$.
\end{proposition}
\begin{proof}
By \eqref{fl:eq:quadratic-levi},
$\mathscr W_\psi(t_\mu)\phi^0$ is $q_v^{-m\sum\mu_j}$ times the
characteristic function of the $z$ with
$z_j\in\varpi^{-\mu_j}V(\mathcal O_v)$. In the integral
\eqref{fl:eq:quadratic-whittaker-transform} at $h=t_\lambda$ the
variable is the upper unipotent matrix $u$, and the $j$th column
of $t_\lambda^{-1}\mathbf v_cu$ has coordinates
$\varpi^{-\lambda_i}u_{ij}$ on $e_i$, $i\le j$, with in addition
the coordinate $c\varpi^{\lambda_m}$ on $f_m$ for $j=m$. The
integrand is therefore nonzero only if $\lambda_j\le\mu_j$ for
all $j$, from the diagonal entries $u_{jj}=1$, and
$\lambda_m\ge-\mu_m$, from the coordinate on $f_m$; and then the
domain of integration is
$u_{ij}\in\varpi^{\lambda_i-\mu_j}\mathcal O_v$ for $i<j$. The
integral over the variable $u_{i,i+1}$
against $\psi$ is the volume $q_v^{\mu_{i+1}-\lambda_i}$ of its
domain if this domain is contained in $\mathcal O_v$, that is if
$\lambda_i\ge\mu_{i+1}$, and zero otherwise; the other variables
contribute the volumes $q_v^{\mu_j-\lambda_i}$. This gives the
conditions \eqref{fl:eq:quadratic-interlacing}, and the product of
the volumes and of the factor $q_v^{-m\sum\mu_j}$ is
$q_v^{-d_0(\lambda)-d_1(\mu)}$.

The function $\mathcal J_{\mathscr W_\psi(t_\mu)\phi^0}$ is
invariant under $K_0$ on the right, so by the Iwasawa
decomposition it is determined by its values at the $t_\lambda$,
which vanish unless $\lambda$ is dominant because of the
character $\chi_{0,c}$. Applying
Lemma~\ref{rw:lem:whittaker-hecke} for $G_1$ to the functionals
$\phi\mapsto\mathcal J_\phi(h)$, which are Whittaker functionals
on $\mathscr W_\psi$ by
Lemma~\ref{fl:lem:theta-jacquet-module}, we get
$\mathcal J_{\mathscr W_\psi(T_\mu^{G_1})\phi^0}
=q_v^{d_1(\mu)}\mathcal J_{\mathscr W_\psi(t_\mu)\phi^0}$, which is
the sum of the $W_\lambda^0$. The integral of $\Lambda(hv_0)$
against $W_\lambda^0$ is, by the Iwasawa decomposition,
$\delta_{B_0}(t_\lambda)^{-1/2}\Lambda(t_\lambda v_0)$, and this is
$\Lambda(T_\lambda^{G_0}v_0)$ by
Lemma~\ref{rw:lem:whittaker-hecke} for $G_0$. The last assertion
is the branching rule
\[
 \operatorname{tr}_{B_m,\mu}(\operatorname{diag}(s,1))
               =\sum_{\lambda\prec\mu}\operatorname{tr}_{D_m,\lambda}(s)
 \quad\text{\cite[\S4.1, (4.4)]{Molev06}},
\]
in which each $\lambda$ occurs with multiplicity one.
\end{proof}

\begin{remark}
For $m=2$ and $\mu=(1,0)$ the interlacing weights are
$\lambda=(0,0)$ and $(1,0)$, with values $q_v^{-2}$ and
$q_v^{-3}$ in \eqref{fl:eq:quadratic-lattice-value}; multiplied by
$q_v^{d_1(\mu)}=q_v^2$ they are $1$ and $q_v^{-1}$, the values of
$W^0_\lambda$. The branching rule is
$\operatorname{Std}_{\operatorname{SO}_5}|_{\operatorname{SO}_4}
=\operatorname{Std}_{\operatorname{SO}_4}\oplus1$: the lift adds a
trivial line to the standard parameter.
\end{remark}

\subsection{The global lift}

Let $f$ be a cusp form on $G_0(\mathbb A)$ in a generic cuspidal
representation, with Satake parameters $s_v^0$ at the unramified
places, and choose $c\in F^\times$ such that its Whittaker
coefficient $\operatorname{Wh}_{0,c}f$ for $\chi_{0,c}$ is not
zero. For a Schwartz function $\phi$ on $V(\mathbb A)^m$ define
\[
 \theta(h,g;\phi)=\sum_{z\in V(F)^m}(r(h)\mathscr W_\psi(g)\phi)(z),
 \qquad
 \Theta(f,\phi)(g)=\int_{[G_0]}f(h)\theta(h,g;\phi)\,dh.
\]
The theta function is invariant under $G_0(F)\times G_1(F)$: for
the three kinds of generators of $G_1(F)$ this follows from the
product formula, from $\psi(F)=1$, and from the Poisson summation
formula \cite[\S\S29--30,40--41]{Weil64}. The support of a
cusp form of given level is compact modulo the centre
\cite[Chapter I, Proposition~5.3]{Morris1982}, and here the centre
is finite, so that its group of adelic points is compact. Choose a
compact subset of $G_0(\mathbb A)$ which maps onto this support.
For $h$ in this subset and $g$ in a compact set, the supports of
the functions $r(h)\mathscr W_\psi(g)\phi$ lie in one compact
subset of $V(\mathbb A)^m$, which contains only finitely many
points of $V(F)^m$. So the integral defining the lift, its
integrals over compact unipotent quotients and the unfolding below
are finite sums. With Schwartz functions taking algebraic values
they make sense over $k$ as well, after
Lemma~\ref{fl:lem:prelim-coeff}.

\begin{proposition}[Whittaker coefficient of the theta lift]
\label{fl:prop:odd-theta-Whittaker}
The Whittaker coefficient of the lift for $\chi_{1,c}$ is
\begin{equation}\label{fl:eq:quadratic-global-unfolding}
 \operatorname{Wh}_{1,c}\Theta(f,\phi)(g)
   =\int_{U_0(\mathbb A)\backslash G_0(\mathbb A)}
       \operatorname{Wh}_{0,c}f(h)\,
                 \mathcal J_{\mathscr W_\psi(g)\phi}(h)\,dh.
\end{equation}
Moreover there is $\phi$, equal to $\phi_v^0$ outside finitely many
places, such that $v=\Theta(f,\phi)$ and the functional
$\Lambda=\operatorname{Wh}_{1,c}(-)(1)$ satisfy
\[
 \Lambda(Tv)=\eta(T)\Lambda(v),\qquad \Lambda(v)\ne0
\]
for every $T$ in the tensor product of the spherical Hecke algebras
at the places outside a finite set. This set contains the places
$v$ where $f$ is not spherical, where the conductor of $\psi$ is
not $\mathcal O_v$, or where $c$ is not a unit; and $\eta$ is the
character whose
standard parameter at $v$ is $\operatorname{Std}(s_v^0)\oplus1$.
\end{proposition}
\begin{proof}
\step{1}{unfolding} The global computation is parallel to the
proof of Lemma~\ref{fl:lem:theta-jacquet-module}. Integrating
against the character of the $n(C)$ restricts the sum over
$V(F)^m$ to $\mathcal Q_c(F)$. In an orbit of
$U_{\operatorname{GL}_m}(F)$ consisting of frames of rank less
than $m$, choose the frame in which the first dependent column is
zero, $z_j=0$, as in Lemma~\ref{fl:lem:theta-jacquet-module}.
Unfolding the sum over this orbit leaves an integral over the
quotient by the stabilizer of the frame. The stabilizer contains
$u_{j,j+1}$, on which the character is not trivial, so the
integral over $u_{j,j+1}(F)\backslash u_{j,j+1}(\mathbb A)$
vanishes. The points of rank
$m$ form the orbit $S_c(F)\backslash G_0(F)$, and unfolding the
sum against the integral over $[G_0]$, then combining the integral
over $[S_c]$ with the integral over $[U_{\operatorname{GL}_m}]$
into an integral of $f$ over $[U_0]$, gives
\eqref{fl:eq:quadratic-global-unfolding}.

\step{2}{Hecke operators} Let $v$ be a place which is not in the
finite set of the statement, and let
$\phi=\phi^0_v\otimes\phi^v$. We apply
Proposition~\ref{rw:prop:theta-spherical} to the representation of
$G_0(F_v)$ generated by $f$ and to its Whittaker functional
$f'\mapsto\operatorname{Wh}_{0,c}f'(h^v)$. With
\eqref{fl:eq:quadratic-global-unfolding} we get
\[
 \Lambda\bigl(T_\mu^{G_1}\Theta(f,\phi)\bigr)
 =\sum_{\lambda\prec\mu}\Lambda\bigl(\Theta(T_\lambda^{G_0}f,\phi)\bigr)
 =\eta(T^{G_1}_\mu)\Lambda\bigl(\Theta(f,\phi)\bigr),
\]
since $f$ is an eigenvector of the operators $T_\lambda^{G_0}$ and
the sum of the eigenvalues is the character of highest weight
$\mu$ at $\operatorname{diag}(s_v^0,1)$. The components at the
other places were arbitrary, so the argument can be repeated at
other unramified places, and products of operators at one place
are linear combinations of the $T^{G_1}_\mu$.

\step{3}{nonvanishing} Translate $f$ so that
$\operatorname{Wh}_{0,c}f(1)\ne0$, and let $K=\prod_vK_v$ be a
compact open subgroup of $G_0(\mathbb A)$ fixing $f$, hyperspecial
at almost all places, such that $\chi_{0,c}$ is trivial on
$U_0(\mathbb A)\cap K$. By
Lemma~\ref{fl:lem:theta-jacquet-module} at the remaining places,
and with $\phi_v^0$ at the others, there is $\phi$ such that
$\mathcal J_\phi$ is the function supported on $U_0(\mathbb A)K$
which is $\chi_{0,c}^{-1}$ on $U_0(\mathbb A)$. Then the right
side of \eqref{fl:eq:quadratic-global-unfolding} at $g=1$ is
$\operatorname{Wh}_{0,c}f(1)$ times the volume of
$(U_0(\mathbb A)\cap K)\backslash K$.
\end{proof}

The proposition gives the values of one functional $\Lambda$ on
the vectors $Tv$. A generalized eigenfunction is obtained from it
as follows. The functional
$\Lambda$ at the fixed level is a pairing with a function of
compact support. The identities $\Lambda(Tv)=\eta(T)\Lambda(v)$
with $\Lambda(v)\ne0$ show that this pairing does not vanish after
localization at the maximal ideal of the transposed character: an
operator $T$ that is invertible there cannot kill it, because
$\Lambda(Tv)=\eta(T)\Lambda(v)\ne0$.
Lemma~\xref{I}{fl:lem:hecke-moment-extraction} then gives a finite
quotient of the Hecke module, killed by a power of that maximal
ideal, in which the pairing is nonzero, and a functional on that
quotient which is nonzero on it is the required function.

\begin{corollary}[A generic function with the lifted Hecke character]
\label{fl:cor:odd-theta-moment}
There is an automorphic function of finite level on
$G_1(\mathbb A)$ on which the spherical Hecke algebras at the
unramified places act through $\eta$, as a generalized character,
and whose principal Whittaker coefficient is nonzero.
\end{corollary}

\section{Generic cuspidal support and symplectic realization}
\label{fl:sec:classical-double-line}

This section proves the realization theorem for symplectic groups
(Theorem~\ref{fl:thm:symplectic-realization}). Let $\sigma$ be an
elliptic parameter with values in $\operatorname{SO}_{2n+1}$ and
$\varrho=\operatorname{Std}\sigma$. By
Proposition~\ref{fl:prop:prelim-block} the space of invariants of
$\varrho$ has dimension zero or one. If it has dimension one,
$\varrho\ominus1$ is an elliptic even orthogonal parameter of dimension
$2n$, and the theta lift of
Section~\ref{fl:sec:odd-theta} of a generic cusp form with that
parameter has standard parameter $\varrho$ on
$\operatorname{Sp}_{2n}$. If it has dimension zero, we must start
from $\varrho\oplus1$ on $\operatorname{SO}_{2n+2}$, and the lift, on
$\operatorname{Sp}_{2n+2}$, has standard parameter
$\varrho\oplus1^{\oplus2}$. The lift is then not cuspidal, and its
cuspidal support is a representation of
$\operatorname{GL}_1\times\operatorname{Sp}_{2n}$ whose second
factor has parameter $\varrho$. To make this precise we need a version
of cuspidal support which applies to a generalized Hecke
eigenfunction and which keeps track of the Whittaker coefficient
(Proposition~\ref{fl:lem:generic-cuspidal-support}); this lemma is the
main work of the section.

\subsection{Cuspidal support of a generic function}

\begin{lemma}[No doubled line in a cuspidal representation]
\label{fl:lem:generic-double-line-obstruction}
Let $\pi$ be an irreducible cuspidal automorphic representation of
split $\operatorname{Sp}_{2s}$, $s\ge1$, and let $\tau$ be a
continuous semisimple representation of $\Gamma_F$ of dimension
$2s+1$, unramified at almost all places. Suppose that the
eigenvalues of Frobenius on $\tau$ at the unramified places are
algebraic numbers all of whose complex absolute values are one,
and that at almost all places the characteristic polynomial of
Frobenius on $\tau$ is that of the standard Satake parameter of
$\pi$. Then the space of invariants of $\Gamma_F$ in $\tau$ has
dimension at most one.
\end{lemma}
\begin{proof}
We use one Eisenstein series of rank one. Let
$H=\operatorname{Sp}_{2s+2}$, and let $P=MU$ be the stabilizer of
an isotropic line, with $M=\mathbb G_m\times\operatorname{Sp}_{2s}$.
The roots of $U$ are $e_1\pm e_j$, for $2\le j\le s+1$, and $2e_1$.
Let $w_0$ represent the element of the Weyl group which changes
the sign of $e_1$; it normalizes $M$ and maps $U$ to the opposite
unipotent radical. For $z\in\mathbb C$ let $I(z)$ be the space
induced from $|\cdot|^z\otimes\pi$, with the normalization by
$\delta_P^{1/2}$, and
\[
 M(z):I(z)\longrightarrow I(-z),\qquad
 (M(z)\Phi)(g)=\int_{U(\mathbb A)}\Phi(w_0^{-1}ug)\,du ,
\]
the intertwining operator. The integral converges when $\Re z$ is
large, and on the sections of a given level $M(z)$ is a rational
function of $q^{-z}$.

\step{1}{the poles are simple} The parabolic subgroup $P$ is
maximal, and the inducing representation is cuspidal and unitary:
the centre of $\operatorname{Sp}_{2s}$ is finite, so its cusp forms
are square integrable. So a pole of $M(z)$ at a real point $z>0$
is simple
\cite[Chapter~III, Theorem~5.2(i)]{Morris1982}.

\step{2}{the unramified places} Write $\pi=\bigotimes'_v\pi_v$,
and let $S$ be a finite set of places outside of which $\pi$ and
$\tau$ are unramified and the characteristic polynomials agree.
For $\Re z$ large and a pure tensor $\Phi=\bigotimes_v\Phi_v$, the
operator $M(z)$ is the product of the local operators $A_v(z)$
defined by the same integral over $U(F_v)$. Let $v\notin S$, and
let $t_v$ be the Satake parameter of $\pi_v$, an element of
$\operatorname{SO}_{2s+1}$. The representation $\pi_v$ is a
subrepresentation of an unramified principal series of
$\operatorname{Sp}_{2s}$, so $I_v(z)$ is a subrepresentation of an
unramified principal series of $H$, on which $A_v(z)$ is the
intertwining operator of the Weyl element $w_0$. The coroots of
the roots of $U$ are $e_1\pm e_j$ and $e_1$: on them the character
of the torus which defines this principal series takes the values
$q_v^{-z}a$, where $a$ runs over the
eigenvalues of $t_v$ in the standard representation. So the
formula of Gindikin and Karpelevich
\cite[Theorem~3.1]{Casselman80} gives, for the spherical vector
$\Phi_v^0$ of $I_v(z)$ whose value at the identity is the
spherical vector $\xi_v^0$ of $\pi_v$,
\[
 A_v(z)\Phi^0_v
 =\frac{\det(1-q_v^{-1-z}t_v)}{\det(1-q_v^{-z}t_v)}\,\Phi^{0}_{v,-}
 =\frac{L_v(z,\tau)}{L_v(1+z,\tau)}\,\Phi^{0}_{v,-},
\]
where $\Phi^0_{v,-}$ is the spherical vector of $I_v(-z)$ with the
same value at the identity. The formula holds for regular characters
in the region where the integral converges absolutely; both sides
are holomorphic in the character there, so it holds for the
characters above, whose entries along the Levi subgroup may
coincide, and then for all $z$ by meromorphic continuation.

\step{3}{the other places} Let $v\in S$. Choose a nonzero vector
$\xi_v$ of $\pi_v$ and a compact open subgroup $U_v$ of $U(F_v)$,
and let $\Phi_{v,z}\in I_v(z)$ be the section which is supported
in the open subset $P(F_v)w_0^{-1}U_v$ and is given there by
\[
 \Phi_{v,z}(p\,w_0^{-1}u)=\delta_P^{1/2}(p)\,|a|^z\,\pi_v(m)\xi_v
 \qquad(u\in U_v),
\]
where $(a,m)$ is the image of $p$ in $M(F_v)$. The map
$P\times U\to Pw_0^{-1}U$ is bijective, so this is well defined; it
is a smooth vector, and its restriction to a maximal compact
subgroup depends holomorphically on $z$. For every $z$,
\[
 (A_v(z)\Phi_{v,z})(1)=\int_{U(F_v)}\Phi_{v,z}(w_0^{-1}u)\,du
 =\operatorname{vol}(U_v)\,\xi_v ,
\]
an integral over a compact set.

\step{4}{conclusion} Take $\Phi_z$ with the components of step~3
at the places of $S$ and the spherical vectors elsewhere. It is a
holomorphic family of sections of a fixed level, and by steps~2
and~3, first for $\Re z$ large and then for all $z$ by
continuation,
\[
 (M(z)\Phi_z)(1)=\frac{L^S(z,\tau)}{L^S(1+z,\tau)}
 \prod_{v\in S}\operatorname{vol}(U_v)\cdot\xi ,
\]
where $\xi$ is the nonzero vector of $\pi$ with components $\xi_v$
at the places of $S$ and $\xi_v^0$ elsewhere. The
representation $\tau$ defines a semisimple lisse sheaf on the
complement of $S$, pure of weight zero. By
Lemma~\ref{fl:lem:prelim-pole} the function $L^S(z,\tau)$ has a
pole at $z=1$ of order $\dim\tau^{\Gamma_F}$, and
$L^S(2,\tau)$ is finite and not zero. So $M(z)$ has a pole at
$z=1$ of order at least $\dim\tau^{\Gamma_F}$, and by step~1 this
dimension is at most one.
\end{proof}

For generic $\pi$ the functorial transfer to general linear groups
\cite[Theorem~7.2]{Lomeli19}, which is proved under Kim's
Assumption~A \cite[\S4]{DelCastilloLomeli2024}, gives more: $\tau$
is multiplicity free.

The function produced by Corollary~\ref{fl:cor:odd-theta-moment}
is a generalized Hecke eigenfunction with a nonzero Whittaker
coefficient, and it need not be cuspidal. For a Levi subgroup $M$,
write $\mathsf D_M$ for the image of the adelic degree map in
$\operatorname{Hom}(X_F^*(M),\mathbb Z)$.

\begin{proposition}[Generic cuspidal support]
\label{fl:lem:generic-cuspidal-support}
Let $J$ be split connected reductive, and let $h$ be a function of
finite level on $J(F)\backslash J(\mathbb A)$ on which the
spherical Hecke algebras at the unramified places act through a
generalized character $\eta$, and whose principal Whittaker
coefficient is nonzero.
\begin{enumerate}
\item There are a standard Levi subgroup $M$, possibly equal to
$J$, a generic irreducible cuspidal representation $\pi$ of
$M(\mathbb A)$ whose central character has finite order on the
connected centre, and a character $\chi:\mathsf D_M\to k^\times$,
such that the Hecke character of $\pi\otimes(\chi\circ\deg)$
corresponds to $\eta$ under the normalized Satake restriction from
$J$ to $M$.
\item If at one unramified place the eigenvalues given by $\eta$ in
a faithful representation of the dual group are $\ell$-adic units,
then $\chi$ takes values in the units of a finite extension of
$\mathbb Q_\ell$, and $\pi\otimes(\chi\circ\deg)$ has a continuous
parameter.
\end{enumerate}
\end{proposition}
\begin{proof}
The space of functions with compact support is spanned by
pseudo-Eisenstein series built from cuspidal data. We separate
those built from generic cuspidal representations from the others,
show by pairing with a Poincar\'e series that $\eta$ occurs in the
first part, and then specialize the degree variables. The step
which needs care is the third. The image of the Hecke algebra in
the endomorphisms of the functions with compact support does not
act on the module from which the generic part is induced, so the
specialization is made with the abstract Hecke algebra, and with
translations by a central lattice which do not belong to it and
only commute with it.

\step{1}{pseudo-Eisenstein series} Fix the level $K$ and an
unramified place $u$, and let
$\mathcal C=C_c(J(F)\backslash J(\mathbb A)/K,k)$. It is a finitely
generated module over the spherical Hecke algebra $\mathscr H_u$
(Proposition~\xref{I}{fl:prop:classical-one-place-finiteness}). By
\cite[\S9.2, (9.3)]{G2BernsteinLapid24}, $\mathcal C$ is the sum,
over the standard Levi subgroups $M$, of the images of the
pseudo-Eisenstein maps, which send a compactly supported cuspidal
function on $M$, placed on finitely many pieces of the Iwasawa
decomposition, to the sum of its translates under
$P(F)\backslash J(F)$. With the normalization by the half modulus
these maps are compatible with the Satake restriction. The
statement holds over $k$ by transport under $\iota$, because at a
fixed level the sums and the integrals which define constant terms
are finite. The level on the Levi subgroup depends on the piece of
the Iwasawa decomposition: we choose a representative
$g_a\in J(\mathbb A)$ of each double coset in
$P(\mathbb A)\backslash J(\mathbb A)/K$, and let $K_{M,a}$ be the image in
$M(\mathbb A)$ of $P(\mathbb A)\cap g_aKg_a^{-1}$. The
representatives can be chosen with component one at the unramified
places, and there the local Satake restriction acts on each piece.

A compactly supported cuspidal function on $M$ of given level is
a finite sum of functions supported in one degree
$d\in\mathsf D_M$. Such a function is the restriction to degree
$d$ of a cusp form which is periodic under a central lattice
$\Xi$ whose degrees are large enough for the translates of the
support to be disjoint. Periodic cusp forms of fixed level form a
finite-dimensional space
\cite[\S9.2, proof after (9.3)]{G2BernsteinLapid24}, and the
representation which it generates is a finite sum of irreducible
cuspidal representations by
Lemma~\xref{I}{fl:lem:unitary-admissible-semisimplicity}; their
central characters have finite order on the connected centre,
because the connected centre modulo $\Xi$ and the level subgroup
is finite. So the cuspidal functions with compact support are
spanned by the functions $1_{\deg=d}\varphi$, with $\varphi$ in an
irreducible cuspidal representation $\pi$ of this kind. Let
$\mathcal C^{\rm gen}$, respectively $\mathcal C^{\rm nong}$, be
the span of the pseudo-Eisenstein series of those for which $\pi$
is generic, respectively not generic. Then
\[
 \mathcal C=\mathcal C^{\rm gen}+\mathcal C^{\rm nong},
\]
and both are stable under the Hecke operators at all unramified
places: a Hecke operator of $M$ of a given degree shifts $d$, and
the pseudo-Eisenstein maps are compatible with Satake restriction.

\step{2}{the character $\eta$ occurs in the generic part} Choose
$g_0$ at which the Whittaker coefficient of $h$, for the character
$\psi_B$ of the maximal unipotent subgroup $U_B$, is nonzero.
Since $h$ is invariant under $K$, the character is trivial on
$U_B(\mathbb A)\cap g_0Kg_0^{-1}$, and
$\phi(ng_0k)=\psi_B(n)^{-1}$ is a well defined function on
$U_B(\mathbb A)g_0K$. Its Poincar\'e series
$P_0=\sum_{\gamma\in U_B(F)\backslash J(F)}\phi(\gamma\,\cdot)$ has
compact support on $J(F)\backslash J(\mathbb A)$, because the
support of $\phi$ is compact modulo $U_B(\mathbb A)$ and $[U_B]$
is compact. Unfolding gives
\[
 \langle h,P_0\rangle\ne0,\qquad
 \langle E,P_0\rangle=0\quad\text{for }E\in\mathcal C^{\rm nong}.
\]
For the second, unfold along the Bruhat decomposition, with
representatives $w$ of minimal length in their classes modulo the
Weyl group of $M$. If the cell of $w$ is not the open one, there is
a simple root $\alpha$ such that $w\alpha$ is a root of the
unipotent radical $N$ of the parabolic subgroup. The section is
invariant on the left under $N(\mathbb A)$, so its translate by
$w$ is invariant under the root group of $\alpha$, on which
$\psi_B$ is not trivial; the contribution of the cell is zero. The
open cell contributes the Whittaker coefficient on $M$ of the
function from which the section is induced. This function is a
function in the nongeneric representation, restricted to one
degree; the restriction does not affect integrals over unipotent
groups, so the coefficient is zero.

Let $A$ be the image of the Hecke algebra of all unramified
places in $\operatorname{End}_{\mathscr H_u}(\mathcal C)$. It is a
finitely generated module over the noetherian ring $\mathscr H_u$,
being a submodule of a finite sum of copies of $\mathcal C$. An
operator which vanishes on $\mathcal C$ vanishes on all functions
of level $K$, so $\eta$ is a character of $A$. We claim that
\[
 \operatorname{Ann}_A(\mathcal C^{\rm gen})\subset\ker\eta .
\]
Let $\mathsf T$ annihilate $\mathcal C^{\rm gen}$. Its transpose
$\mathsf T^\star$ satisfies
$\langle E,\mathsf T^\star P_0\rangle=\langle\mathsf TE,P_0\rangle=0$
for $E$ in $\mathcal C^{\rm gen}$ and also for $E$ in
$\mathcal C^{\rm nong}$, which is stable under $\mathsf T$. Hence
$\mathsf T^\star P_0=0$ and $\langle\mathsf Th',P_0\rangle=0$ for
every function $h'$ of level $K$. If $\eta(\mathsf T)\ne0$, then
$\mathsf T$ is invertible on the generalized eigenspace of $h$:
with $(\mathsf T-\eta(\mathsf T))^ah=0$ and
\[
 h_0=\eta(\mathsf T)^{-1}\sum_{j=0}^{a-1}
          \bigl(-\eta(\mathsf T)^{-1}(\mathsf T-\eta(\mathsf T))\bigr)^jh
\]
we have $\mathsf Th_0=h$, and $\langle h,P_0\rangle=0$, a
contradiction. This proves the claim. Since
$\mathcal C^{\rm gen}$ is a finitely generated $A$-module whose
annihilator is contained in the maximal ideal $\ker\eta$,
Nakayama's lemma gives
$\mathcal C^{\rm gen}\otimes_Ak_\eta\ne0$.

\step{3}{specializing the degree} Finitely many generic $\pi$
suffice to generate $\mathcal C^{\rm gen}$ over $\mathscr H_u$.
For each of them choose a central lattice $\Xi$, generated by
elements at the place $u$, which acts trivially on $\pi$
\cite[\S6.2]{G2BernsteinLapid24}, and let
$\Lambda=\deg\Xi\subset\mathsf D_M$, a sublattice of finite index,
and $R=k[\Lambda]$. On each of the finitely many pieces of the
Iwasawa decomposition consider the functions $1_{\deg=d}\varphi$
with $\varphi\in\pi^{K_{M,a}}$.
Together they span
\[
 \mathcal D_\pi=\bigoplus_{\bar d\in\mathsf D_M/\Lambda}
                       R\otimes_kV^{\rm cut}_{\bar d},
\]
where $V^{\rm cut}_{\bar d}$ is the direct sum, over these pieces, of
the spaces of restrictions to one degree of the class $\bar d$.
The lattice $\Lambda$ acts through the translations by $\Xi$. So $\mathcal D_\pi$ is a free
$R$-module of finite rank.

Two algebras act on $\mathcal D_\pi$.
Let $\mathscr H^{\rm ur}$ be the Hecke algebra of $J$ at all
unramified places, as an abstract algebra. It acts on $\mathcal C$,
through its image $A$, and on $\mathcal D_\pi$, through the Satake
restriction to $M$; $\mathcal D_\pi$ is stable because a Hecke
operator of $M$ is a sum of operators which shift the degree and
map each $\pi^{K_{M,a}}$ into itself. The pseudo-Eisenstein map
$\mathcal D_\pi\to\mathcal C^{\rm gen}$ is equivariant for
$\mathscr H^{\rm ur}$. The image $A$ itself need not act on
$\mathcal D_\pi$, since this map need not be injective; so we work
with $\mathscr H^{\rm ur}$ and with the ideal
$\mathfrak m_\eta\subset\mathscr H^{\rm ur}$, the kernel of the
character defined by $\eta$. The translations by $\Xi$ are not
elements of $\mathscr H^{\rm ur}$: already for a group of
semisimple rank one, the Satake algebra of the torus is
$k[z,z^{-1}]$, that of the group is $k[z+z^{-1}]$, and translation
is multiplication by $z$. But they commute with the action of
$\mathscr H^{\rm ur}$ on $\mathcal D_\pi$, because $\Xi$ is central
in $M$. Commutation is all that is needed.

By step~2, $\mathcal C^{\rm gen}/\mathfrak m_\eta\mathcal C^{\rm gen}
\ne0$. The sum of the maps $\mathcal D_\pi\to\mathcal C^{\rm gen}$
over the finitely many chosen $\pi$ is surjective and equivariant,
so by right exactness
$Q=\mathcal D_\pi/\mathfrak m_\eta\mathcal D_\pi\ne0$ for one of
them. The submodule $\mathfrak m_\eta\mathcal D_\pi$ is stable
under $R$, because the two actions commute. So $Q$ is a nonzero
finitely generated $R$-module, and by Nakayama's lemma there is a
maximal ideal of $R$, that is, a character
$\zeta:\Lambda\to k^\times$, such that the fibre of $Q$ at $\zeta$
is not zero. Extend $\zeta$ to $\chi:\mathsf D_M\to k^\times$.

The fibre of $\mathcal D_\pi$ at $\zeta$ is described by the
identity
\[
 \sum_{\nu\in\Lambda}\zeta(\nu)^{-1}T_\nu(1_{\deg=d}\varphi)
 =\chi(d)^{-1}1_{\deg\equiv d\bmod\Lambda}\,(\varphi\otimes\chi),
\]
where $a_\nu$ is an element of $\Xi$ of degree $\nu$ and
$T_\nu f(x)=f(xa_\nu)$.
At each point only one term of the sum is not zero. So the fibre
is identified with its image: restricted to one chosen degree in
each class, passing to the quotient by $\Xi$ gives back the corresponding space
of restrictions.
Since
\[
 1_{\deg\equiv d\bmod\Lambda}
   =\frac1{|\mathsf D_M/\Lambda|}
          \sum_{\varepsilon\in(\mathsf D_M/\Lambda)^\vee}
                          \varepsilon(\deg-d),
\]
the fibre is contained in the sum of the cuspidal representations
$\pi\otimes\chi\varepsilon$. They are generic, since twisting by a
character of the degree does not affect unipotent integrals, and
$\mathscr H^{\rm ur}$ acts on their spherical vectors by
characters. As the fibre of $Q$ at $\zeta$ is a nonzero quotient of
this sum on which $\mathscr H^{\rm ur}$ acts through $\eta$, one of
these characters is $\eta$. Replacing $\chi$ by $\chi\varepsilon$ gives
(1).

\step{4}{continuity} Assume the hypothesis of (2). All the data
are defined over a finite extension of $\mathbb Q_\ell$. The
cuspidal representation $\pi$ has a continuous parameter, namely
that of a nonzero excursion summand, and its eigenvalues at $u$ in
a faithful representation $r$ of the dual group of $J$ are units.
On the weight space of a weight $w_i$ of the connected centre of
the dual group of $M$ in $r$, the twist by $\chi$ multiplies the
eigenvalues by the value of $w_i$ on the element of that centre
corresponding to $\chi$, with coordinates $z_j$. By hypothesis
the products are units, so
\[
 \sum_j(w_i)_j\operatorname{val}_\ell(z_j)=0\quad\text{for every }i.
\]
Since $r$ is faithful the $w_i$ span the rational character space
of the centre, and all the $z_j$ are units; this is not affected
by the extraction of a root needed to pass from the degree of $u$
to degree one. A unit of a finite extension of $\mathbb Q_\ell$
generates a subgroup with compact closure, so the character of
$\mathbb Z$ it defines extends continuously to
$\widehat{\mathbb Z}$. This gives (2).
\end{proof}

\begin{remark}
The usual cuspidal support would produce a Levi subgroup and a
cuspidal representation but could lose genericity. Here the
Poincar\'e series $P_0$ of step~2 forces $\eta$ to occur in the
generic part before the degree variables are specialized. The
hypothesis on units is used only in step~4, to make the character
of the degree continuous.
\end{remark}

\subsection{Removing the two trivial lines}

\begin{proposition}[Removing the two trivial lines]
\label{fl:prop:classical-doubled-line-extraction}
Let $\sigma:\Gamma_F\to\operatorname{SO}_{2r+1}(k)$ be continuous,
finitely ramified, semisimple, elliptic and strongly pure, and assume
that $\varrho=\operatorname{Std}\sigma$ has no nonzero invariant
vector, that is, $\varrho^{\Gamma_F}=0$. (A line on which $\Gamma_F$
acts by a nontrivial character is allowed.) Suppose there
is a function of finite level on $\operatorname{Sp}_{2r+2}$ with a
nonzero principal Whittaker coefficient on which the spherical
Hecke algebras act, as a generalized character, with standard
parameter $\varrho\oplus1^{\oplus2}$. Then the excursion summand
of $\sigma$ on $\operatorname{Sp}_{2r}$ contains a generic
irreducible cuspidal representation.
\end{proposition}
\begin{proof}
Proposition~\ref{fl:lem:generic-cuspidal-support} applies: for a
symplectic group the coefficients of the standard characteristic
polynomial generate the spherical Hecke algebra, and the Satake
parameters are unit-valued because $\sigma$ is continuous. It gives
a
Levi subgroup
$M=\prod_i\operatorname{GL}_{d_i}\times\operatorname{Sp}_{2s}$ and
a generic cuspidal representation of it with continuous
parameters $\tau_i$ of the factors $\operatorname{GL}_{d_i}$ and
$\tau_s$ of $\operatorname{Sp}_{2s}$, such that
\[
 \bigoplus_i(\tau_i\oplus\tau_i^\vee)\oplus\operatorname{Std}\tau_s
                      \simeq\varrho\oplus1^{\oplus2}
\]
by Chebotarev. The right side is pure of weight zero, because
$\sigma$ is strongly pure, and it contains the trivial
representation twice. So by
Lemma~\ref{fl:lem:generic-double-line-obstruction} it is not
$\operatorname{Std}\tau_s$ alone: the Levi subgroup is proper. By Proposition~\ref{fl:prop:prelim-block} the irreducible
constituents of $\varrho$ are nontrivial, self-dual and of
multiplicity one. A nontrivial constituent of some $\tau_i$ would
be a constituent of $\varrho$, hence self-dual, and would occur also
in $\tau_i^\vee$, with multiplicity at least two on the left. So
each $\tau_i$ is a sum of trivial representations; being the
parameter of a cuspidal representation of
$\operatorname{GL}_{d_i}$ it is irreducible, so $d_i=1$ and
$\tau_i=1$. Each such factor accounts for two trivial lines, and
there are exactly two. Hence there is one factor
$\operatorname{GL}_1$, $s=r$, and
$\operatorname{Std}\tau_s\simeq\varrho$.

The component on $\operatorname{Sp}_{2r}$ is a generic cuspidal
representation whose Hecke eigenvalues are those of $\varrho$. Every
excursion summand which meets it has a parameter with standard
representation $\varrho$, by Chebotarev, and such a parameter is
conjugate to $\sigma$ by Lemma~\ref{fl:lem:prelim-form} in odd
dimension.
\end{proof}

\begin{theorem}[Symplectic groups]
\label{fl:thm:symplectic-realization}
Every continuous, finitely ramified, semisimple, elliptic and strongly
pure parameter $\sigma:\Gamma_F\to\operatorname{SO}_{2n+1}(k)$
has a nonzero cuspidal excursion summand on split
$\operatorname{Sp}_{2n}$, in every positive characteristic. For
$n\ge3$, if its standard representation has no nonzero invariant
vector, this summand contains a globally generic irreducible
cuspidal representation.
\end{theorem}
\begin{proof}
For $n=1$ this is the case of type $A_1$
(Theorem~\ref{fl:thm:type-a-realization}), and for $n=2$ it
follows from $\operatorname{Sp}_4\simeq\operatorname{Spin}_5$ and
Theorem~\ref{fl:thm:odd-orthogonal-spin-realization}. Let
$n\ge3$, and let $n_0\in\{0,1\}$ be the dimension of the space of
invariants of $\varrho=\operatorname{Std}\sigma$. Put
\[
 \varrho_0=\begin{cases}
          \varrho\ominus1,&m=n,\quad\text{if }n_0=1,\\
          \varrho\oplus1,&m=n+1,\quad\text{if }n_0=0.
        \end{cases}
\]
This is an orthogonal representation of dimension $2m$ and
determinant one whose irreducible constituents are orthogonal and
distinct, hence an elliptic parameter for $\operatorname{SO}_{2m}$
by Proposition~\ref{fl:prop:prelim-block}. By
Corollary~\ref{fl:cor:char2-odd-orthogonal-realization} there is a
generic cuspidal representation of split $\operatorname{SO}_{2m}$
with this parameter, and by
Corollary~\ref{fl:cor:odd-theta-moment} a function on
$\operatorname{Sp}_{2m}$ with nonzero Whittaker coefficient which
is a generalized Hecke eigenfunction with standard parameter
$\varrho_0\oplus1$.

If $n_0=1$ this parameter is $\varrho$, and
Proposition~\ref{fl:prop:prelim-full-parameter} shows that the
function is cuspidal and that the summand of $\sigma$ is nonzero.
If $n_0=0$ it is $\varrho\oplus1^{\oplus2}$ on
$\operatorname{Sp}_{2n+2}$, and
Proposition~\ref{fl:prop:classical-doubled-line-extraction} gives
a generic cuspidal representation in the summand of $\sigma$ on
$\operatorname{Sp}_{2n}$.
\end{proof}

\section{The realization theorem for classical groups}
\label{fl:sec:CLA-proof}

This section assembles the results of the preceding sections into
the realization theorem for all split semisimple groups with
factors of classical type.

\begin{theorem}[Classical groups]
\label{fl:thm:classical-realization}
Let $G/F$ be split connected semisimple with simple factors of
types $A,B,C,D$, in any positive characteristic, and let
$\sigma:\Gamma_F\to\widehat G(k)$ be a semisimple elliptic
parameter in the sense of Definition~\ref{fl:def:intro-parameter}.
Then the cuspidal excursion summand of $\sigma$ is nonzero at some
finite level. This holds for every group in each isogeny class.
\end{theorem}

This is the conclusion of Theorem~\xref{I}{fl:thm:semisimple-elliptic}
for these groups, and it is Theorem~\ref{rw:thm:III-main}: a nonzero excursion summand at a finite level is
a finite-dimensional space on which the excursion operators commute
and act through the generalized character of $\sigma$, so it
contains a cusp form satisfying \eqref{fl:eq:main-full-label}. In
the statements of this paper the words continuous and finitely
ramified repeat what Definition~\ref{fl:def:intro-parameter}
requires of a parameter.

\begin{proof}
By Corollary~\xref{I}{fl:cor:simple-group-reduction} it suffices to
treat the simply connected simple groups, the passage to products
and to an arbitrary central quotient being made there. The
parameters of the simple factors are again continuous, finitely
ramified, semisimple and elliptic, hence strongly pure by
Theorem~\xref{I}{fl:thm:arithmetic-strong-purity}. For
$\operatorname{SL}_n$ the assertion is
Theorem~\ref{fl:thm:type-a-realization}; for
$\operatorname{Spin}_{2n+1}$ and $\operatorname{Spin}_{2n}$ it is
Theorem~\ref{fl:thm:odd-orthogonal-spin-realization}; for
$\operatorname{Sp}_{2n}$ it is
Theorem~\ref{fl:thm:symplectic-realization}. The isomorphisms in
low rank ($B_1=C_1=A_1$, $D_2=A_1\times A_1$, $D_3=A_3$,
$B_2=C_2$) are included in these statements.

One point in the reduction should be kept in mind. The central
subgroup by which the product of the simply connected factors is
divided need not be a product of subgroups of the factors, and it
need not be reduced when the characteristic divides its order.
The transfer of Corollary~\xref{I}{fl:cor:simple-group-reduction} is
therefore applied once, to the product and the given subgroup, and
not factor by factor.
\end{proof}

\appendix
\section{Computer checks}
\label{rw:app:computer}

Some of the computations in this paper were also carried out by
computer. No proof depends on such a computation: in each case the
argument is given in the text, and the program is a check on it.
Statements about a classical group of
arbitrary rank can be checked by a program only in the ranks
indicated, and for the other ranks the argument in the text is the
only proof.

The programs are written in Python, with the libraries SymPy and
NumPy, and are in the directory \texttt{anc} of the source of this
paper. The program
\texttt{exchange\_checker.py} is a common
library. It keeps track of a set of roots and of the roots on
which a character is not trivial, and at each exchange it tests
that the sets are closed and normalized under addition of roots,
that the character has the required support, and that the sum of
the two exchanged roots lies in this support. These are the
conditions on roots in Lemma~\ref{fl:lem:odd-exchange}; the
constants of the commutators and the Fourier pairing over the
adeles are treated in the text. The other programs compute with
matrices, for subspaces of Lie algebras or for the groups
themselves.

\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}
                    >{\raggedright\arraybackslash}p{.31\textwidth}
                    >{\raggedright\arraybackslash}p{.38\textwidth}@{}}
\toprule
Statement & What is checked & Program and range\\
\midrule
\endfirsthead
\toprule
Statement & What is checked & Program and range\\
\midrule
\endhead
\bottomrule
\endfoot
Lemmas~\ref{rw:lem:jacquet-double-coset}
and~\ref{rw:lem:jacquet-intersection} &
exactly one double coset of Weyl elements contributes, and the
intersection of unipotent groups is as stated &
\texttt{\footnotesize check\_orthogonal\_jacquet.py}; $B_2,B_4,B_6$ (also with
the criterion of characteristic two), $D_4,D_6$\\
Lemma~\ref{fl:lem:uniform-interleave} &
for the two chains, the conditions on the sets of roots and on
the supports of the characters &
\texttt{\footnotesize check\_interleave.py}, $2\le r\le7$\\
Proposition~\ref{fl:prop:uniform-b-nonzero}, steps~1, 2 and~4 &
the sequences of exchanges and the final subgroups and characters &
\texttt{\footnotesize check\_odd\_descent\_steps12.py}, $n\le4$;
\texttt{\footnotesize check\_sw\_exchange.py}, $m\le12$\\
Proposition~\ref{fl:prop:uniform-b-nonzero}, step~3 &
the hyperbolic basis, the determinant of $P_t$ and the conjugation
formula &
\texttt{\footnotesize check\_odd\_descent.py}; $n\le5$\\
Lemma~\ref{rw:lem:jacobi-embedding} &
the embedding of the Jacobi group and the commutator used in
Lemma~\ref{fl:lem:descent-vanishing-and-period} &
\texttt{\footnotesize check\_jacobi\_embedding.py}; symbolic\\
Lemma~\ref{fl:lem:even-period-to-generic}, step~2 &
the equivalence of the two Fourier coefficients, in the Lie
algebra, and the additivity of $\Lambda_c$ on the group &
\texttt{\footnotesize check\_even\_descent\_wh.py}, $n=2,3,4$,
with several rational values of $c$;
\texttt{\footnotesize check\_lambda\_c.py}, $n=2$\\
Lemma~\ref{fl:lem:descent-vanishing-and-period}, steps~2 and~3 &
the chain of exchanges and the signs in the final table &
\texttt{\footnotesize check\_even\_descent\_chain.py}; $n\le4$\\
\eqref{fl:eq:char2-root-commutator},
\eqref{rw:eq:terminal-commutator},
\eqref{rw:eq:terminal-conjugation},
Corollary~\ref{fl:cor:char2-descent-split} &
matrix identities over polynomial rings in characteristic two &
\texttt{\footnotesize check\_char2.py}; symbolic\\
Lemma~\ref{fl:lem:char2-row-iteration}, step~5;
Proposition~\ref{fl:prop:char2-direct-generic}, steps~1--3 &
the sets of roots &
\texttt{\footnotesize check\_roots.py}; $m\le9$, $n\le7$\\
\end{longtable}
\endgroup

\section*{Notation}
\addcontentsline{toc}{section}{Notation}
\markboth{Notation}{}
\label{rw:sec:notation}
The table lists notation used in more than one section, with the
place where it is introduced.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
                    >{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\toprule
Notation & Meaning and location \\
\midrule
\endfirsthead
\toprule
Notation & Meaning and location \\
\midrule
\endhead
\bottomrule
\endfoot
\(X,F,\Gamma_F\) & The original curve, its function field and its
absolute Galois group.\\
\(p,q,\ell,k\) & The geometric characteristic, size of the constant
field, coefficient prime, and \(k=\overline{\mathbb Q}_\ell\).\\
\(\deg_F,d_v\) & Arithmetic Galois degree and the degree of a closed
point \(v\); geometric Frobenius at \(v\) has degree \(-d_v\).\\
\(G,\widehat G,M,\widehat M\) & The split group, its dual, a Levi
subgroup and the corresponding dual Levi.\\
\(\sigma,\nu_\sigma\) & The prescribed parameter and its character
on excursion data, defined by \eqref{fl:eq:main-full-label}.\\
\(e=(I,f,\boldsymbol\gamma)\), \(S_e\), \(S_e^{\mathrm{fun}}\) & An
excursion datum, its excursion operator on functions with compact
support, and the transposed operator on all functions
(\cite[Definitions~\xnum{I}{fl:def:weil-excursion-datum}
and~\xnum{I}{fl:def:function-excursion-action}]{HuI}).\\
\(T_G,\Xi,\omega_\sigma\) & The connected centre with its reduced
structure, a central lattice, and the central character of
\(\sigma\) (Definition~\ref{fl:def:central-period-lattice}).\\
\(\iota\) & The fixed isomorphism \(k\simeq\mathbb C\)
(Section~\ref{fl:sec:classical-descent}).\\
\(\psi,[N],\mathcal F_{N,\zeta}\) & The additive character, the
quotient \(N(F)\backslash N(\mathbb A_F)\), and a Fourier
coefficient (Sections~\ref{fl:sec:classical-descent}
and~\ref{fl:sec:char2-d}).\\
\(\mathcal{SW}\) & The Siegel--Whittaker coefficient
(Section~\ref{fl:sec:common-descent}).\\
\(x_\alpha(t),E_{a,b}\) & A root group element and an elementary
matrix (Section~\ref{fl:sec:classical-descent}).\\
\(r_i(v)\) & The unipotent element attached to a vector \(v\) of
the terminal space (Section~\ref{fl:sec:char2-d}).\\
\(\varrho,\varrho_i,\Pi_i\) & The standard representation
\(\operatorname{Std}\sigma\) of a classical parameter, an
irreducible summand of it, and the corresponding cuspidal
representation of a general linear group (Section~\ref{fl:sec:classical-descent}).\\
\end{longtable}
\endgroup

\medskip
The following terms are introduced in this paper, or are used in a
sense fixed here.

\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}
                    >{\raggedright\arraybackslash}p{.54\textwidth}@{}}
\toprule
Term & Where it is defined \\
\midrule
\endfirsthead
\toprule
Term & Where it is defined \\
\midrule
\endhead
parameter; semisimple; elliptic &
Definition~\ref{fl:def:intro-parameter}\\
central lattice; invariant under \(\Xi\) &
Definition~\ref{fl:def:central-period-lattice}\\
excursion summand & Definition~\ref{fl:def:full-excursion-summand}\\
automorphic realization; to realize a parameter &
Section~\ref{rw:sec:III-introduction}, after \eqref{fl:eq:main-full-label}\\
descent; descent datum & Section~\ref{fl:sec:orthogonal-descent}\\
\bottomrule
\end{longtable}
\endgroup

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}
\markboth{Statement on the use of AI}{}

The mathematical arguments of the three papers of this series were
developed with GPT-6 Astra Pro. The papers were then organized and
rewritten with Claude Fable~5.2, and in the course of this several
arguments were replaced or expanded. The three papers were then
reviewed in detail, line by line, by GPT and Claude models, in
sessions which had not taken part in writing them, and the errors
found in this way were corrected.

Boyang Hu organized the work and is responsible for the manuscript.

\end{document}